\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Deciding Simultaneous Power Descent on Curves of Unbounded Genus},
  pdfauthor={Santiago Pineda Montoya}]{hyperref}
\colorlet{ink}{black}
\colorlet{sea}{black!86}
\colorlet{grayt}{black!72}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}
\newtheorem{mainresult}{Theorem}

\begin{document}
\title[Uniform descent on curves of unbounded genus]{Deciding Simultaneous Power Descent on Curves of Unbounded Genus}
\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}
\date{December 18, 2026}
\begin{abstract}
We decide whether finitely many projections of a curve over the rationals of genus at least two force a hyperbolic or Euclidean power signature on every joint local pattern. The projections are not supplied. At equality we replace unbounded degrees by unramified characters and equivariant homomorphisms to elliptic curves. For the direct cubic test we prove exact minima of two and four on hyperelliptic families and three on a trigonal family, all in unbounded genus. Over any number field we compute the eventual periods of the degrees in which a given parameter lifts to a cyclic three-point cover, allowing any finitely generated group of coefficients. We give optimal universal periods and count the directions in each degree by lattice indices. Under a fixed-degree number-field \(abc\) inequality, a single finite computation determines the union of the interior values for all independent systems of genus at least two. On a fixed punctured curve of negative Euler characteristic, simultaneous radicals of sufficiently large orders are roots of unity when they generate the field of the point over the ground field and its absolute degree stays bounded. We give the relative discriminant condition replacing generation and classify the resulting quadratic points on \(V^2=1-4Y^m\) for all sufficiently large \(m\). The height conclusions are separated from the unconditional lifting and minimality results.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}
Can a finite list of primitive integer identities determine every rational point of a curve, uniformly as the genus grows? Consider a map to the projective line. At a rational point away from the three marked fibres, clearing denominators gives a primitive relation \(A+B=C\). The three geometric multiplicities impose divisibility at almost all primes. The finite exceptions can destroy all three powers, and a candidate ratio \(A/C\) need not lift. Both difficulties occur even for elementary equations in two radicals.

Darmon and Granville \cite[Theorem 2]{DG} proved finiteness of primitive solutions of a fixed generalized Fermat equation with fixed nonzero coefficients and reciprocal exponent sum less than one. Their covering method relates such solutions to rational points on higher-genus curves. Here we start with a curve and seek an explicit set of fibres. This reverses the direction of the reduction. For instance, the point \((1,1)\) on \(2X^n+3Y^n=5\) persists in every degree. Applying a theorem for perfect powers directly to its triple \(2+3=5\) would lose the point.

Our inputs have different scopes. A classification of primitive power triples, in the form proposed by Hotta \cite[Theorem 1.4]{Hotta}, gives a list of at most sixty interior targets. An exclusion of primitive sums, also proposed by OpenAI \cite[Theorem 1.1]{OAI}, can give an empty interior. We treat these recent statements as hypotheses. When classical arguments cover a family or a particular test, its conclusion is independent of the recent statements. For signed covers we identify how little of the arithmetic is actually needed. The abelian geometry forces the largest prime powers in the three ramification orders to occur in at least two positions. This permits a reduction to two pure rational powers.

The passage from signed equations to coefficients is more delicate. We first compute the largest possible signed quotient of a given map. We then retain, for every prime of a twist, the individual choice of a marked fibre. This also permits the use of arithmetic results about lower bounds on valuations, and about equations with specific coefficients, including the recent lists of Jaswal \cite[Theorem 1.1]{Jaswal}. The concluding application to simultaneous translates exploits a restriction on differences of the target fractions. The finite census records the effects of these tests on labelled equations. No bound on genus is used in the theoretical reductions.

The distinction between finding a list of maps and checking a given list is essential. At the three Euclidean signatures, the usual ramification bound on the degree disappears. Theorem~\ref{main:complete} replaces all degrees by a finite search in divisor classes, in which each class has a computable realization test. Theorem~\ref{thm:strict} shows that even allowing every degree, one projection can fail where two suffice for the cubic test. We use the classical geometry of elliptic orbifolds and the homomorphism theorem for abelian varieties. The additional step here is to match a single character to the exact local contact predicate and decide which of its finitely many relevant twists arise on the given source. This decision concerns a specified method. A negative answer need not reflect the existence of a global point.

The problem changes when the coefficient group and the field vary. A parameter that lifts once may occur in only a finite set of degrees, in all sufficiently large degrees or in a proper union of progressions. Sections~\ref{sec:field}--\ref{sec:moving} distinguish these possibilities. We use the fixed-degree inequality in \cite{AAC5} as a stated input. Earlier work on orbifold finiteness \cite{Smeets5}, weighted defects \cite{Goel5} and explicit radical estimates \cite{CF5} supplies the context for this use of heights. Our questions concern the union over all degrees, the exact obstruction to lifting and what remains when the point generates a variable field. The companion manuscripts \cite{Tower5,Index5} treat respectively trinomial specialization over the field of an abscissa and diagonal equations with varying unit coefficients. The period theorem here allows a group of coefficients that is not saturated. The moving-field theorem permits simultaneous functions on a fixed punctured curve.

\section{Preliminaries and notation}
All curves are smooth, projective and geometrically integral over \(\mathbb Q\), unless explicitly described by an affine chart. When a plane equation is singular we use the smooth projective normalization. For a map \(t\) put \(J=\{0,1,\infty\}\), call \(t^{-1}J\) its boundary and call its complement the interior. A reduced fibre counts each geometric branch once. A primitive sum means three nonzero pairwise coprime integers summing to zero. The positive relation obtained by moving one term to the opposite side and changing the common sign if necessary is unique up to exchanging summands. An order triple is called hyperbolic if its reciprocal sum is strictly less than one.

\begin{center}\small
\begin{tabular}{@{}lp{.74\linewidth}@{}}
\toprule
Symbol & Meaning\\ \midrule
\(v_q\), \(\mathbb Q_q\) & Normalized additive valuation at a prime \(q\), and the completion.\\
\(e_{ij}, k_{ij,q}\) & Gcd of multiplicities above mark \(j\) of map \(i\), and the corresponding local contact order.\\
\(\rho, r_{ij}\) & Simultaneous pattern of residues, and the resulting power exponent.\\
\(G,N,e_j\) & Geometric deck group of a diagonal cover, its order and its three inertia orders.\\
\(W,W_0\) & Candidate characters of an arbitrary map, and characters realized by signed radicals.\\
\(\Sigma,K_j,r_j\) & Primes with nonzero twist, residual coefficients and effective exponents for one assignment.\\
\bottomrule
\end{tabular}
\end{center}
The index of a map in the general reduction is independent of the index of an equation in a single diagonal cover. We use \(\gcd(b,\varnothing)=b\) and \(\operatorname{lcm}(\varnothing)=1\) for \(b>0\).

\section{Main results}\label{sec:main}
The first result operates on the original curve \(C\). For nonconstant maps
\(t_i:C\to\mathbb P^1\) indexed by a finite nonempty set \(I\), put
\[
 Z=\bigcup_{i\in I} t_i^{-1}J,\qquad
 e_{ij}=\gcd_{P\in t_i^{-1}(j)(\overline{\mathbb Q})}
              \operatorname{ord}_P(t_i^*j),\qquad j\in J.
\]
For \(t_i=A_i/C_i,\ 1-t_i=B_i/C_i\) in primitive local coordinates,
let \(k_{ij,q}\) be the valuations of \(A_i,B_i,C_i\), in that order.
Choose \(S\) finite so that \(e_{ij}\mid k_{ij,q}\) off \(S\), as in
\eqref{eq:contact}. At each \(q\in S\) use a \emph{single} local point
off \(Z\) to take all residues \(\rho_{ij,q}=k_{ij,q}\bmod e_{ij}\).
Call a choice of one such vector at each prime a pattern \(\rho\), and put
\[
 r_{ij}(\rho)=\gcd(e_{ij},\rho_{ij,q}:q\in S).
\]
Write (B) for Beal's exclusion and (H) for the ten primitive triples
listed in Section~\ref{sec:contact}. For a positive triple \(a+b=c\)
let its orbit consist of \(-a'/c'\) for the permutations
\((a',b',c')\) of \((a,b,-c)\). Denote the union of the ten orbits by
\(\mathcal T\).

\begin{mainresult}[Simultaneous descent]\label{main:maps}
Use either or both of (B) and (H) as hypotheses. Suppose that for
each pattern at least one enabled test holds, with a fixed subset
\(I_0\subseteq I\) available for the second test. The tests are
\[
 \begin{aligned}
 \mathrm{(B)}\ &\quad\exists i\in I:\ \min_{j\in J}r_{ij}(\rho)\ge3,\\
 \mathrm{(H)}\ &\quad\exists i\in I_0:\ \sum_{j\in J}r_{ij}(\rho)^{-1}<1 .
 \end{aligned}
\]
Then factoring the indicated reduced fibres determines the points and gives
\[
 \begin{aligned}
 C(\mathbb Q)
   &= Z(\mathbb Q)\cup\bigcup_{i\in I_0}
         \{P\in C(\mathbb Q):t_i(P)\in\mathcal T\},\\
 \#C(\mathbb Q)
   &\le \#Z(\mathbb Q)+60\sum_{i\in I_0}\deg t_i
     \le 63\sum_{i\in I}\deg t_i .
 \end{aligned}
\]
\end{mainresult}
Theorem~\ref{thm:contact} proves Theorem~\ref{main:maps} and gives
the exact equations for the uncovered patterns. The distinction
between \(I\) and \(I_0\) allows the most expensive fibres to be
omitted whenever less costly maps cover the same patterns.

Next let \(Y\) be the smooth projective model of
\[
 y_i^{n_i}=d_i t^{a_i}(1-t)^{b_i},\qquad
 n_i\ge2,\quad a_i,b_i\in\mathbb Z,\quad d_i\in\mathbb Q^\times .
\]
Suppose that the columns \(\mathbf a=(a_i),\mathbf b=(b_i)\)
generate \(G=\bigoplus_i\mathbb Z/n_i\mathbb Z\).
Set \(N=|G|\) and let \(e_0,e_1,e_\infty\) be the orders of
\(\mathbf a,\mathbf b,-\mathbf a-\mathbf b\). Write \(Y^\circ\)
for the complement of the three marked fibres.

\begin{mainresult}[Signed covers]\label{main:signed}
For \(d_i=\pm1\) and \(g(Y)\ge2\) the universal assertion on the left
is equivalent to the arithmetic assertion on the right in
\[
 \bigl[\ \forall\,Y,\ Y^\circ(\mathbb Q)=\varnothing\ \bigr]
 \quad\Longleftrightarrow\quad
 \left[\begin{gathered}
 x^p+y^q\ne1\quad(x,y\in\mathbb Q^\times)\\
 \text{for distinct primes }p,q\ge5
 \end{gathered}\right].
\]
For an individual \(Y\) the emptiness holds unconditionally if
\(\gcd(N,6)>1\), if \(\gcd(e_0,e_1,e_\infty)>2\), or if \(Y\) is
geometrically hyperelliptic or trigonal. Whenever the interior is empty,
\[
 \#Y(\mathbb Q)\in
 \begin{cases}
 \{3\}&N\text{ odd},\\
 \{0,2,4\}&N\text{ even},
 \end{cases}
 \qquad
 Y(\mathbb Q)=\varnothing\iff Y(\mathbb R)=\varnothing .
\]
\end{mainresult}
The right-hand assertion is contained in OpenAI's proposed signed Catalan theorem \cite[Theorem~9.1]{OAI}. We use only the restricted assertion in the conditional direction.
The two implications are proved in Theorem~\ref{thm:kumclosed}.
Lemma~\ref{lem:kumbound} counts the branches on the normalization.
Corollaries~\ref{cor:kumsharp} and~\ref{cor:kumpencil} give the
counts and the unconditional geometric range. Theorem~\ref{thm:kumextract}
constructs the maximal signed quotient of an arbitrary map.

The next result treats twists. The assumption on the exponents is
local at all primes other than two and three, and allows a different
exponent at each of the three marks.

\begin{mainresult}[Two-prime twists]\label{main:twists}
Assume the spectral comparison \eqref{eq:uniformspec} and the local
bounds stated there. Suppose every \(d_i\) is a unit in
\(\mathbb Z[1/6]\) and \(\min_{j\in J} e_j\ge16\).
Let \(\mathcal W\) be the union of the orbits of
\[
 1+1=2,\qquad 1+2=3,\qquad 1+3=4,\qquad 1+8=9 .
\]
Then
\[
 \#\mathcal W=21,\qquad
 Y^\circ(\mathbb Q)=\bigcup_{t_0\in\mathcal W}
                         (t^{-1}(t_0))(\mathbb Q).
\]
Independently of the spectral hypothesis and of the lower bound
\(16\), if a prime \(p\ge5\) divides all three orders, every such
interior point, written \(t=A/C,\ 1-t=B/C\) in lowest terms, satisfies
\[
 1\le v_2(ABC)\le3,\qquad
 p\mid v_3(ABC)\ \Longrightarrow\
 \{|A|,|B|,|C|\}_{\rm multiset}=\{1,1,2\}_{\rm multiset}.
\]
\end{mainresult}
Theorem~\ref{thm:octiccensus} and Proposition~\ref{prop:modtest}
prove the two parts, respectively. In the second part each prime
\(\ell\ge5\) sees a trivial twist, so its valuation in the primitive
product is a multiple of \(p\) by \eqref{eq:obslocal}.

There is a second way to use a finite list. A curve may map to a curve already solved by the tests, while none of the original coordinates displays this map. For a squarefree binary form \(F(X,Z)\) of degree \(2g+2\) write \(C_F\) for \(w^2=F(X,Z)\) in weights \(1,1,g+1\), and \(\pi_F\) for the projection to \([X:Z]\). Use the analogous notation for \(\Psi(U,V)\) of degree \(2h+2\). All forms have rational coefficients.

\begin{mainresult}[Recognition and descent to a fixed target]\label{main:recognition}
Let \(g,h\ge2\). All nonconstant maps \(C_F\to C_\Psi\) over \(\mathbb Q\) can be found by a finite calculation. They are given by
\[
 \begin{gathered}
 [X:Z:w]\longmapsto[A:B:Lw],\qquad \Psi(A,B)=F L^2,\qquad \gcd(A,B)=1,\\
 \deg A=\deg B=d,\quad
 \left\lceil\frac{g+1}{h+1}\right\rceil\le d\le
 \left\lfloor\frac{g-1}{h-1}\right\rfloor,\qquad
 \deg L=d(h+1)-g-1 .
 \end{gathered}
\]
Given one such map and the complete set \(E=\pi_\Psi(C_\Psi(\mathbb Q))\), put
\[
 R_E(X,Z)=\prod_{[u:v]\in E}(vA-uB).
\]
Then
\[
 \begin{aligned}
 C_F(\mathbb Q)&=\{[x:z:w]:[x:z]\in\mathbb P^1(\mathbb Q),\
 R_E(x,z)=0,\ w\in\mathbb Q,\ w^2=F(x,z)\},\\
 \# C_F(\mathbb Q)&\le d\,\# C_\Psi(\mathbb Q)\le 2d\,\# E .
 \end{aligned}
\]
\end{mainresult}
The input \(E\) is needed only for point determination. The proof in Section~\ref{sec:recognition} also explains why every target of genus at least two arising from \(C_F\) admits a double cover of the line over \(\mathbb Q\). With a finite collection of solved targets the search therefore decides whether this particular descent is available. The search does not require a genus bound common to the source curves.

Finally the maps to the three-point line in Theorem~\ref{main:maps} can themselves be found for the hyperbolic test. Write \(b_j(t)\) for the \emph{least} geometric multiplicity over \(j\), and \(e_j(t)\) for their greatest common divisor as before. These integers need not agree.

\begin{mainresult}[Exhausting the hyperbolic projections]\label{main:exhaust}
For any explicitly given smooth projective geometrically integral curve \(C/\mathbb Q\) of genus \(g\ge2\), the following set is finite and effectively enumerable:
\[
 \begin{gathered}
 \mathcal M(C)=\left\{t\in\mathbb Q(C)\setminus\mathbb Q:
       \sum_{j\in J}\frac1{b_j(t)}<1\right\},\\
 t\in\mathcal M(C)\quad\Longrightarrow\quad\deg t\le84(g-1).
 \end{gathered}
\]
In particular every map able to pass test \(\mathrm{(H)}\) on even one pattern is on this list. On a common set of bad primes the exact joint residue test using \(\mathrm{(H)}\) alone can be decided simultaneously for all subcollections. If it succeeds, then, conditional on \(\mathrm{(H)}\),
\[
 C(\mathbb Q)\subseteq
 \bigcup_{t\in\mathcal M(C)}t^{-1}(J\cup\mathcal T)(\mathbb Q),\qquad
 \# C(\mathbb Q)\le 5292(g-1)\,\#\mathcal M(C).
\]
\end{mainresult}

The search is unconditional. The last assertion concerns a nonempty collection passing the test. Section~\ref{sec:allmaps} gives a coefficient construction, and explains why the test uses gcds even though the search only uses minima. Finiteness of maps to a fixed hyperbolic orbifold is classical. We use its curve case and give the details of the effective reduction to rational points.

We now remove the restriction to the strict inequality. A \emph{direct certificate} means a proof of insolubility at a completion, or a finite nonempty collection of projections for which every exact joint pattern passes one of the enabled tests of Theorem~\ref{main:maps}. Any map may be used for either enabled test. In the extended version success means that some projection has \(\sum_j1/r_j\le1\). This definition uses the true local images independently at each finite prime, without auxiliary global exclusions. The curve itself and a presumed list of its points are never allowed as an input.

\begin{mainresult}[Decision including equality]\label{main:complete}
For each explicitly given smooth projective geometrically integral curve \(C/\mathbb Q\) of genus \(g\ge2\), and for either or both direct tests or the extended version, there is a computable finite collection \(\mathcal L(C)\). It consists of the hyperbolic list of Theorem~\ref{main:exhaust} and representatives from the equivariant homomorphism test of Theorem~\ref{thm:realize}. If \(C\) is everywhere locally soluble, then
\[
 \begin{aligned}
 &C\text{ admits a direct certificate with the chosen tests}\\
 &\quad\Longleftrightarrow\
 \text{those tests cover the exact joint patterns of }\mathcal L(C).
 \end{aligned}
\]
The decision requires no conjectural arithmetic input. If the certificate exists and the enabled arithmetic assertions hold, the points are effectively determined. In the locally soluble case a successful list gives
\[
 C(\mathbb Q)=
  \bigcup_{t\in\mathcal L(C)}t^{-1}(J\cup\mathcal T)(\mathbb Q),
 \qquad
 \#C(\mathbb Q)\le63\sum_{t\in\mathcal L(C)}\deg t .
\]
For the extended version only \(\mathrm{(H)}\) is required. The equality cases themselves are classical. Proposition~\ref{prop:realcount} computes the exact minimum cardinality and bounds the equality part of the search independently of the bad primes.
\end{mainresult}
Sections~\ref{sec:euclid}--\ref{sec:proofcomplete} prove the theorem. The construction also gives a decision for the cubic test \(3\mid r_j\) for all \(j\), by using just the cubic character. Section~\ref{sec:flatex} gives a hyperelliptic family to which the cubic calculation applies directly.

The following minimum concerns the cubic test alone. Competitors include all rational functions of all positive degrees. At each pattern a successful function must have all three residual exponents divisible by three.

\begin{mainresult}[A sharp minimum in unbounded genus]\label{main:minimum}
Let \(p\ge5\) be prime and \(n\ge1\) with \(p\nmid n\). Let \(H_{n,p}\) be the smooth projective model of
\[
          V^2=h^{6n}+6p^3 h^{3n}+p^6 .
\]
Then the following assertions hold without recent arithmetic hypotheses:
\[
 \begin{gathered}
 g(H_{n,p})=3n-1,\qquad
 H_{n,p}(\mathbb Q)=\{(0,\pm p^3),\infty_+,\infty_-\},\\
 \min\{\#I:I\text{ gives a complete direct cubic certificate on }H_{n,p}\}=2.
 \end{gathered}
\]
Here \(\infty_\pm\) have \(V/h^{3n}=\pm1\) on the chart at infinity.
\end{mainresult}
The proof in Section~\ref{sec:strict} first excludes every single projection on a genus-two source. An inertia calculation then controls both its rational three-torsion and a possible elliptic quotient after pullback.

The minimum can grow further. Denote the minimum for this same rule by
\(\mu_3(C)\), with value \(+\infty\) if there is no certificate. In the next statement a displayed affine equation always denotes its smooth projective model.

\begin{mainresult}[Three and four projections]\label{main:moremin}
Let \(p\ge5\) be prime, \(n\ge1\), \(p\nmid n\). Put
\[
 \begin{aligned}
 H^-_{n,p}&:\quad V^2=h^{6n}-10p^3h^{3n}+p^6,\\
 D_{n,p}&:\quad y^3=4x(x-1)^2(x-2),\qquad s^n=p x/(x-2).
 \end{aligned}
\]
For the second row below assume also \(p\equiv1\bmod8\),
\(n\equiv2\bmod4\) and \(3\nmid n\). Unconditionally,
\[
\begin{array}{c|ccc}
 C&g(C)&C(\mathbb Q)&\mu_3(C)\\ \hline
 H^-_{n,p}&3n-1&\{(0,\pm p^3),\infty_+,\infty_-\}&4\\
 D_{n,p}&2n&\{\text{unique points over }0,2\}&3 .
\end{array}
\]
\end{mainresult}
Theorems~\ref{thm:fourmaps} and~\ref{thm:threemaps} prove the two rows. In particular the first lower bound includes exponents divisible by three. It comes from two independent local choices. The second family is trigonal.

We now let the ground field vary. Let \(K\) be a number field of degree \(d\) and let \(\Gamma\subset K^\times\) be given by finitely many generators. A cyclic equation of degree \(m\) below has the form
\[
    y^m=c\,t^a(1-t)^b,\quad c\in\Gamma,\quad
    \gcd(a,b,m)=1 .
\]
A system means several such equations with independent characters, i.e.\ the subgroup generated by the rows \((a/m,b/m)\) in \((\mathbb Q/\mathbb Z)^2\) is their direct sum. All genus and lifting assertions refer to the smooth projective normalization. An interior value avoids \(0,1,\infty\). Only systems of genus at least two enter the next statement. The external input \(\mathrm{ABC}_K\) is given in \eqref{eq:abcNF}.

\begin{mainresult}[A common list and the spectrum of degrees]\label{main:spectrum}
Under \(\mathrm{ABC}_K\) there is one computable finite list containing the interior \(t\)-values of every \(K\)-point of every such system. Given \(t\), let \(\mathcal D_t\) consist of the degrees of the single cyclic equations above in which \(t\) lifts, allowing \(a,b,c\) to vary. Without any height hypothesis there is a computable \(M_t\), a period \(P_t>0\) and a set of residues \(U_t\) such that
\[
 m>M_t\quad\Longrightarrow\quad
 \big(m\in\mathcal D_t\ \Longleftrightarrow\ m\bmod P_t\in U_t\big).
\]
The finite initial segment is decidable as well. The same height input makes the exact union of interior values computable for arbitrary \(\Gamma\). When \(K^\times/\Gamma\) is torsion free, for each fixed interior \(t\), unconditionally,
\[
 \begin{aligned}
 &t\text{ lifts in systems of unbounded genus}\\
 &\hspace{16mm}\Longleftrightarrow\quad \mathcal D_t\text{ is infinite}\\
 &\hspace{16mm}\Longleftrightarrow\quad
 \operatorname{rank} A_t\le1\ \text{and all three images of }W_t
                    \text{ are nontrivial}.
 \end{aligned}
\]
Here \(A_t\) consists of the two columns of \(t,1-t\) in a finitely generated free group of units modulo \(\Gamma\), \(W_t\) is its kernel on \((\mathbb Q/\mathbb Z)^2\), and the three maps are the coordinates and their negative sum.
\end{mainresult}
The height argument of Section~\ref{sec:field} bounds the base values. Section~\ref{sec:degrees} determines when the powers actually exist and proves the assertions about degrees. This separation matters when the unit rank is positive. Theorem~\ref{thm:intrinsic5} gives the analogous exact union over all geometrically abelian three-point covers with prescribed support of their twist classes, including the extra ideal classes.

The next result treats moving fields. Write \(h\) for absolute logarithmic Weil height and \(\mu(K)\) for the roots of unity of \(K\). A finite set of geometric points is counted without multiplicity.

\begin{mainresult}[Radicals over varying fields]\label{main:moving}
Let \(C/k\) be a smooth projective geometrically integral curve over a number field and let \(f_1,\ldots,f_l\) be nonconstant rational functions defined over \(k\). Write \(S_C\) for the union of their zeros and poles. Suppose
\[
                    2g(C)-2+\# S_C>0 .
\]
Fix \(D\ge1\). Assume \eqref{eq:abcNF} in degrees at most \(D\). There is an effective \(M\), independent of the individual exponents and of the field, such that
\[
 \left.
 \begin{gathered}
 P\in(C\setminus S_C)(K),\quad Y_i^{m_i}=f_i(P),\quad \min_i m_i>M,\\
 K=k(Y_1,\ldots,Y_l),\qquad [K:\mathbb Q]\le D
 \end{gathered}
 \right\}\Longrightarrow\quad Y_i\in\mu(K)\quad(1\le i\le l).
\]
Consequently all such tuples can be listed by finitely many residue classes in the exponents. For a fixed \(K\supseteq k\) of the indicated degree the conclusion holds without the generation condition, with \(M\) now allowed to depend on \(K\).
\end{mainresult}
Section~\ref{sec:moving} gives a discriminant estimate with an explicit positive margin and a quadratic example. The list on the open curve is independent of choices of compactification. For the hyperelliptic examples we also determine the boundary.

\section{Proof strategy and dependencies}
An arrow indicates the direction of use. Rectangles stand for
internal deductions, rounded blue dashed boxes for external inputs and orange dashed
boxes for hypotheses. Heavy borders identify the principal conclusions. A conditional input applies only to the branch
specified in the corresponding statement.

\begingroup
\tikzset{
  dep/.style={draw=ink!80,fill=ink!3,text=ink,font=\footnotesize,
   text width=3.97cm,align=center,minimum height=1.01cm,
   inner sep=3.5pt,line width=.5pt},
  known/.style={dep,rounded corners=6pt,dashed,draw=citeblue,fill=blue!3},
  result/.style={dep,line width=1pt,fill=black!6},
  assumed/.style={dep,dashed,draw=orange!75!black,fill=orange!5},
  uses/.style={-{Stealth[length=1.8mm,width=1.3mm]},draw=ink!85,line width=.6pt}}
\begin{center}
\begin{tikzpicture}[x=4.95cm,y=1.72cm]
\node[known] (a) at (0,2) {Local decidability\\\cite{Mac}};
\node[dep] (b) at (1,2) {Divided fibres\\\eqref{eq:contact}};
\node[assumed] (c) at (2,2) {Primitive sums\\(B) or (H) \cite{Hotta,OAI}};
\node[dep] (d) at (0,1) {Joint patterns\\Lemma~\ref{lem:contactlocal}};
\node[dep] (e) at (1,1) {Finite fibres\\Theorem~\ref{thm:contact}};
\node[dep] (f) at (2,1) {Integral distances\\under (H), \S\ref{sec:farey}};
\node[dep] (g) at (0,0) {Uncovered patterns\\\eqref{eq:contrem}};
\node[result] (h) at (1,0) {Simultaneous descent\\Theorem~\ref{main:maps}};
\node[dep] (i) at (2,0) {Sharp shift bound\\Theorems~\ref{thm:farey}, \ref{thm:shift}};
\draw[uses] (a)--(d);\draw[uses] (b)--(e);\draw[uses] (c)--(f);
\draw[uses] (c.south west)--(e.north east);
\draw[uses] (d)--(e);\draw[uses] (e)--(h);\draw[uses] (f)--(i);
\draw[uses] (e.south west)--(g.north east);
\end{tikzpicture}
\end{center}
The shifts use only the ten orbits. In contrast, the signed
classification admits a proof for low gonality without either
primitive-sum hypothesis.
\begin{center}
\begin{tikzpicture}[x=4.95cm,y=1.72cm]
\node[known] (a) at (0,2) {Fermat and variants\\\cite{Wiles,TW,DM,BBF}};
\node[assumed] (b) at (1,2) {Rational Catalan\\for distinct \(p,q\ge5\)};
\node[dep] (c) at (2,2) {Local monomials\\Lemma~\ref{lem:kumbound}};
\node[dep] (d) at (0,1) {Small gonality\\Corollary~\ref{cor:kumpencil}};
\node[dep] (e) at (1,1) {Interior exclusion\\Theorem~\ref{thm:kumclosed}};
\node[dep] (f) at (2,1) {Point counts\\Corollary~\ref{cor:kumsharp}};
\node[known] (g) at (0,0) {Genus on a quadric\\and deck actions};
\node[result] (h) at (1,0) {Signed covers\\Theorem~\ref{main:signed}};
\node[dep] (i) at (2,0) {Signed quotient test\\Theorems~\ref{thm:kumextract}, \ref{thm:obsquot}};
\draw[uses] (a.south east)--(e.north west);
\draw[uses] (b)--(e);\draw[uses] (c)--(f);
\draw[uses] (e)--(d);\draw[uses] (e)--(f);\draw[uses] (g)--(d);
\draw[uses] (d.south east)--(h.north west);
\draw[uses] (f.south west)--(h.north east);
\draw[uses] (f)--(i);
\end{tikzpicture}
\end{center}
For twists the local choices are common to several independent
tests. In the third diagram the central column gives a separate
route to small targets. The modular restriction is unconditional. The final census
reports its contribution separately from the conditional tests.
\begin{center}
\begin{tikzpicture}[x=4.95cm,y=1.72cm]
\node[assumed] (a) at (0,2) {Order three or\\seven lists \cite{OAI,Jaswal}};
\node[assumed] (b) at (1,2) {Spectral comparison\\\eqref{eq:uniformspec}};
\node[known] (c) at (2,2) {Level lowering\\\cite{Kraus97,BS20}};
\node[dep] (d) at (0,1) {Coefficient equations\\\ref{prop:full}, \ref{thm:seven}};
\node[dep] (e) at (1,1) {Four primitive sums\\Theorem~\ref{thm:octiccensus}};
\node[dep] (f) at (2,1) {Valuation at two\\Proposition~\ref{prop:modtest}};
\node[dep] (g) at (0,0) {Assignments\\Theorem~\ref{thm:obsassign}};
\node[result] (h) at (1,0) {Two-prime twists\\Theorem~\ref{main:twists}};
\node[dep] (i) at (2,0) {Labelled census\\Section~\ref{sec:compute}};
\draw[uses] (a)--(d);\draw[uses] (b)--(e);\draw[uses] (c)--(f);
\draw[uses] (g)--(d);\draw[uses] (g)--(h);\draw[uses] (e)--(h);
\draw[uses] (f.south west)--(h.north east);
\draw[uses] (h)--(i);\draw[uses] (f)--(i);
\end{tikzpicture}
\end{center}

The next diagram separates the production of an arithmetic list from the search for a map. The two upper inputs are optional alternatives. The pullback construction needs only a complete target list.
\begin{center}
\begin{tikzpicture}[x=4.95cm,y=1.72cm]
\node[assumed] (a) at (0,2) {Cubes or gaps\\\cite[Thms.~1.2--1.3]{Hotta}};
\node[assumed] (b) at (1,2) {Fourth-full sums\\(Q4) \cite{PM4}};
\node[known] (c) at (2,2) {Regular differentials\\Riemann--Hurwitz};
\node[dep] (d) at (0,1) {Pattern tests\\Proposition~\ref{prop:twoextra}};
\node[dep] (e) at (1,1) {Two-prime twists\\Proposition~\ref{prop:fourth}};
\node[result] (f) at (2,1) {Map equations\\Theorem~\ref{main:recognition}};
\node[dep] (g) at (0,0) {Solved target\\finite set \(E\)};
\node[result] (h) at (1,0) {Lifting and square test\\Theorem~\ref{main:recognition}};
\node[dep] (i) at (2,0) {Unbounded genus\\Corollary~\ref{cor:pulltower}};
\draw[uses](a)--(d);\draw[uses](b)--(e);\draw[uses](c)--(f);
\draw[uses](d)--(g);\draw[uses](e.south west)--(g.north east);
\draw[uses](g)--(h);\draw[uses](f.south west)--(h.north east);
\draw[uses](h)--(i);
\end{tikzpicture}
\end{center}

The final search starts with the curve itself. Only the last implication uses the arithmetic classification. Enumeration and the decision on residue patterns are independent of it.
\begin{center}
\begin{tikzpicture}[x=4.95cm,y=1.72cm]
\node[known] (a) at (0,2) {Riemann--Hurwitz\\three marked fibres};
\node[known] (b) at (1,2) {Orbifold finiteness\\\cite[Thm.~1.1]{BJ}};
\node[dep] (c) at (2,2) {Trace-dual basis\\pole estimates};
\node[dep] (d) at (0,1) {Degree bound\\\(84(g-1)\)};
\node[result] (e) at (1,1) {Finite map list\\Theorem~\ref{main:exhaust}};
\node[dep] (f) at (2,1) {Coefficient charts\\Section~\ref{sec:allmaps}};
\node[dep] (g) at (0,0) {Local computation\\Lemma~\ref{lem:contactlocal}};
\node[dep] (h) at (1,0) {Joint coverage\\test \(\mathrm{(H)}\)};
\node[assumed] (i) at (2,0) {Rational fibres under\\(H), Theorem~\ref{main:maps}};
\draw[uses](a)--(d);\draw[uses](b)--(e);\draw[uses](c)--(f);
\draw[uses](d)--(e);\draw[uses](f)--(e);
\draw[uses](e)--(h);\draw[uses](g)--(h);\draw[uses](h)--(i);
\end{tikzpicture}
\end{center}
The elliptic branch replaces a search through maps of unbounded degree by a test on finitely many unramified characters. No elliptic rank oracle is used. A separate local computation verifies each joint pattern.
\begin{center}
\begin{tikzpicture}[x=4.95cm,y=1.74cm]
\node[known] (a) at (0,2) {Divisor descent\\\cite[\S3]{Creutz}};
\node[dep] (b) at (1,2) {One character\\\eqref{eq:unramflat}};
\node[known] (c) at (2,2) {Tate modules\\\cite{AL,Faltings}};
\node[dep] (d) at (0,1) {Active classes\\Lemma~\ref{lem:active}};
\node[dep] (e) at (1,1) {Equivariant maps\\Theorem~\ref{thm:realize}};
\node[dep] (f) at (2,1) {Strict case and patterns\\\ref{main:exhaust}, \ref{lem:contactlocal}};
\node[dep] (g) at (0,0) {Equality arithmetic\\Lemma~\ref{lem:equalarith}};
\node[result] (h) at (1,0) {Complete test\\Theorem~\ref{main:complete}};
\node[result] (i) at (2,0) {Cubic minimum\\Theorems~\ref{thm:strict}, \ref{main:minimum}};
\draw[uses](a)--(d);\draw[uses](b)--(e);\draw[uses](c.south west)--(e.north east);
\draw[uses](d.south east)--(h.north west);\draw[uses](e)--(h);
\draw[uses](f.south west)--(h.north east);\draw[uses](g)--(h);\draw[uses](h)--(i);
\end{tikzpicture}
\end{center}
The computation of rational fibres in Theorem~\ref{main:complete} uses Theorem~\ref{main:maps} on strict patterns. The equality arithmetic is used only for point determination.
\begin{center}
\begin{tikzpicture}[x=4.95cm,y=1.68cm]
\node[dep](a) at (0,2){Local choices and\\torsion on the base};
\node[assumed](b) at (1,2){Number-field \(abc\)\\\eqref{eq:abcNF}, \cite{AAC5}};
\node[known](c) at (2,2){Belyi maps and\\Silverman \cite{CF5,Silv5}};
\node[dep](d) at (0,1){Descent by inertia\\\S\ref{sec:fourmaps}, \S\ref{sec:threemaps}};
\node[dep](e) at (1,1){Common list\\\ref{prop:pool}};
\node[dep](f) at (2,1){Discriminant bound\\\ref{prop:disc5}};
\node[result](g) at (0,0){Cubic minima\\Theorem~\ref{main:moremin}};
\node[result](h) at (1,0){List and lifting\\Theorem~\ref{main:spectrum}};
\node[result](i) at (2,0){Moving fields\\Theorem~\ref{main:moving}};
\draw[uses](a)--(d);\draw[uses](d)--(g);\draw[uses](b)--(e);
\draw[uses](b.south east)--(f.north west);\draw[uses](c)--(f);
\draw[uses](e)--(h);\draw[uses](f)--(i);
\end{tikzpicture}
\end{center}
Only the common list in Theorem~\ref{main:spectrum} needs a height estimate. Its degree calculation uses the Smith normal form and the Chinese remainder theorem. The local lower bounds on the left use no recent arithmetic input.

\endgroup

\section{A finite reduction for any collection of maps}\label{sec:contact}

For each map we shall specify finitely many local choices. A pattern can be settled by a different map at each step, so requiring one successful map for all patterns would be stronger than needed.

\subsection{The precise arithmetic inputs}
Use the following hypotheses separately. The assertions (B) and (H)
refer respectively to \cite[Theorems 1.1 and 1.4]{Hotta}.
Hypothesis (B) excludes a sum of two positive
integer powers equal to a third with all exponents at least three
and pairwise coprime values. The formalization described in \cite{LeanScope} addresses Beal by a different proof and does not certify the spectral inequalities used below. We may equally take the Beal assertion from
\cite[Theorem 1.1]{OAI}. Under (H), up to interchanging summands,
the complete list of pairwise coprime positive triples of values
\(a+b=c\) with \(a,b,c\) respectively powers of exponents
\(r,s,k\ge2\) satisfying \(1/r+1/s+1/k<1\) is
\[
\begin{array}{rrr@{\qquad\quad}rrr}
\toprule
a&b&c&a&b&c\\\midrule
1&2^3&3^2&17^7&76271^3&21063928^2\\
2^5&7^2&3^4&1414^3&2213459^2&65^7\\
7^3&13^2&2^9&9262^3&15312283^2&113^7\\
2^7&17^3&71^2&43^8&96222^3&30042907^2\\
3^5&11^4&122^2&33^8&1549034^2&15613^3\\
\bottomrule
\end{array}
\]
The unit can have any exponent at least seven in the indicated
signature. Throughout the paper use \(\mathcal T\) for the ratios
\(-a'/c'\) for all permutations \((a',b',c')\) of \((a,b,-c)\)
in this table. Thus the other ratio is \(1-t=-b'/c'\).
The input concerns values. One must still test divisibility for
the exponents in a given problem, the signs of even powers, and
the existence of preimages on the original curve.
\subsection{Geometric multiplicities and local data}
Let \(C/\mathbb Q\) be smooth, projective and geometrically integral.
Choose any finite nonempty list of nonconstant rational functions
\(t_i:C\to\mathbb P^1\), indexed by \(i\in I\). Set \(J=\{0,1,\infty\}\)
and let \(Z\) be the reduced union of their inverse images of \(J\).
Write \(e_{is}\) for the gcd of the geometric multiplicities in
\(t_i^*(s)\), for \(s\in J\). These are positive integers, possibly one.
At \(P\in C(\mathbb Q)\setminus Z\), write
\[
 t_i(P)=A_i/C_i,\qquad 1-t_i(P)=B_i/C_i,\qquad
 C_i>0,\quad \gcd(A_i,C_i)=1 .
\]
Then \(A_i+B_i=C_i\) and the three entries are pairwise coprime.
Write \(k_{is,q}\) for the \(q\)-valuation of the corresponding
entry in the order \(A_i,B_i,C_i\). The same definition works over
\(\mathbb Q_q\) by taking primitive projective coordinates. At most
one of the three valuations is positive.

There is a finite set \(S\) of primes such that
\begin{equation}\label{eq:contact}
                 e_{is}\mid k_{is,q}\quad(q\notin S)
\end{equation}
for every local point off \(Z\). Indeed spread out the curve,
the maps and the finitely many divisors \(V_{is}=t_i^*(s)/e_{is}\)
over \(\mathbb Z[1/M]\), clearing denominators and deleting the
finitely many bad fibres until the maps extend and the equalities
of Cartier divisors hold. This can be done by clearing finitely
many equations, transition functions and identities on affine charts.
Take \(S\) to contain the prime divisors of \(M\).
To see the finite nature of this construction, take a projective
model and affine charts on which each \(V_{is}\) has a generator
\(f\) and the pulled-back ideal of the mark has generator \(g\).
On the generic fibre the identity has the form \(g=u f^{e_{is}}\)
with \(u\) a unit. Include equations for the inverses of the units
and for the transition maps. These finitely many equalities hold
after inverting a single integer. The complement of the chart
cover has empty generic fibre. Its image on the base is closed
by properness, hence is removed by inverting finitely many more
primes. Given explicit equations this construction can also be
performed by enumerating finite charts and checking the polynomial
identities and the cover by ideal membership.

For \(q\notin S\) properness extends a local point to a section
\(\sigma:\operatorname{Spec}\mathbb Z_q\to C_{\mathbb Z_q}\)
of the chosen model. In primitive coordinates \([A_i:C_i]\),
the sections cutting out the marks have values \(A_i,C_i-A_i,C_i\).
A unit among \(A_i,C_i\) trivializes the pulled-back line bundle,
so taking the corresponding valuation introduces no correction.
In a chart containing the reduction one obtains
\[
 k_{is,q}=v_q(\sigma^*g)=v_q(\sigma^*u)+e_{is}v_q(\sigma^*f)
                        =e_{is}v_q(\sigma^*f).
\]
The last valuation is finite because the generic point avoids
\(Z\). Other branch values never enter the identity.

For each \(q\in S\) take the joint set of residue vectors
\((k_{is,q}\bmod e_{is})_{i,s}\) on \(C(\mathbb Q_q)\setminus Z\),
or any certified superset. A pattern \(\rho\) chooses one such
vector at every \(q\). Use representatives \(0\le\rho_{is,q}<e_{is}\).
One may further subdivide by real signs, or rule out combinations
by other necessary conditions. There are always finitely many patterns.

\begin{lemma}\label{lem:contactlocal}
The exact joint sets are computable, including at primes of bad reduction.
\end{lemma}
\begin{proof}
For fixed residues the assertion that they occur is a first-order
sentence over \(\mathbb Q_q\) with rational coefficients. Use
finitely many charts for \(C\), exclude \(Z\), and express primitive
coordinates by integrality and at least one unit. For a nonzero
entry \(w\), the congruence \(v_q(w)\equiv a\bmod e\) says
\(w=q^a u z^e\) with \(u\) a unit and \(z\ne0\). Here the valuation ring is itself definable by requiring \(1+q w^2\) to be a square for odd \(q\), or \(1+8w^2\) to be a square at two. Integral \(w\) satisfy these conditions by the square criteria for local units. For negative valuation the first expression has odd valuation at odd \(q\). The second has odd valuation if \(v_2(w)\le-2\), and is three modulo eight if \(v_2(w)=-1\). A unit is characterized by integrality of both it and its inverse. Apply decidability
of the theory of the \(q\)-adic field (Ax--Kochen and Ershov,
or Macintyre's quantifier elimination with power predicates \cite{Mac}).
There is also a geometric explanation for finite precision locally.
Near a rational point of \(Z\), any vanishing local coordinate
of a mark has the form \(z^b u(z)\) in a parameter, with
\(e_{is}\mid b\) and \(v_q(u(z))\) constant sufficiently close.
Thus the residues stabilize even on the punctured disc. Away
from these points the valuations are locally constant, and
\(C(\mathbb Q_q)\) is compact.
\end{proof}

\subsection{A certificate and its exact remainder}
Set
\[
 r_{is}(\rho)=\gcd(e_{is},\rho_{is,q}:q\in S),\qquad
 D_{is}(\rho)=\prod_{q\in S}q^{\rho_{is,q}},
\]
where an empty gcd with the initial entry returns that entry.
Say that \(i\) succeeds for \(\rho\) if either every \(r_{is}\ge3\)
and we use (B), or \(\sum_{s\in J}1/r_{is}<1\) and we use (H).

\begin{theorem}\label{thm:contact}
Assume the inputs used in the successful tests. If every retained
pattern has a successful index, all rational points of \(C\) are
obtained by factoring the reduced fibres above
\(J\cup\mathcal T\) of the given maps. In particular
\[
              \#C(\mathbb Q)\le63\sum_{i\in I}\deg t_i .
\]
Only \(J\) is needed for the tests using (B).
If there are uncovered patterns, the complement of those fibres
has an exact description by the following simultaneous equations
for one of the uncovered patterns, with \(U_{is}\) positive integers,
\(\epsilon_{i0},\epsilon_{i1}\in\{\pm1\}\).
\begin{equation}\label{eq:contrem}
 \epsilon_{i0}D_{i0}(\rho)U_{i0}^{e_{i0}}
 +\epsilon_{i1}D_{i1}(\rho)U_{i1}^{e_{i1}}
 =D_{i\infty}(\rho)U_{i\infty}^{e_{i\infty}} .
\end{equation}
Require pairwise coprimality of the three terms and take the
common rational lifts to \(C\) of their first-to-last ratios,
discarding fibres already taken. Any further restrictions used
to select the pattern must also hold.
\end{theorem}
\begin{proof}
At a rational point outside \(Z\), put \(\rho_{is,q}=0\)
for \(q\notin S\). For each entry \(T_{is}\) of the ordered list
\((A_i,B_i,C_i)\), set
\[
 U_{is}=\prod_q q^{(k_{is,q}-\rho_{is,q})/e_{is}},\qquad
 |T_{is}|=D_{is}(\rho)U_{is}^{e_{is}} .
\]
The exponents are integers by \eqref{eq:contact} and the definition
of a pattern. They are nonnegative because residues were chosen
least nonnegative. Only divisors of \(T_{is}\) contribute.
Unique factorization proves the second equality and uniqueness,
and substitution in \(A_i+B_i=C_i\) gives \eqref{eq:contrem}.
Since \(r_{is}\) divides \(e_{is}\) and all the residues, it divides
every valuation of \(|T_{is}|\), which is thus an \(r_{is}\)-th power. Move the terms of either
sign to opposite sides, so that the sum of two positive values
is the third. This preserves both primitivity and the reciprocal sum.
Hypothesis (B) excludes the first test altogether. Hypothesis (H)
forces the ratio into \(\mathcal T\) in the second test.
For the remaining patterns the equations are necessary by construction.
Conversely a common rational lift has those same primitive triples
by uniqueness of the positive denominator, so there is no assertion
of sufficiency based solely on divisibility. A reduced fibre over
a rational value has a finite product of number fields as its
coordinate algebra. Its factors of degree one give exactly the
rational points, even at ramification. Each fibre contributes at
most the degree of its map, counted before reduction.

More precisely, delete all patterns excluded by (B), and let
\(I_0\) cover the others by successful (H) tests. Each rational
point outside \(Z\) belongs to a fibre above \(\mathcal T\) of
some \(i\in I_0\), irrespective of how many other patterns use
that map. Thus
\[
 \#C(\mathbb Q)\le \#Z(\mathbb Q)+|\mathcal T|\sum_{i\in I_0}\deg t_i,
 \qquad \#Z(\mathbb Q)\le3\sum_{i\in I}\deg t_i .
\]
There are at most six ratios per row and ten rows, giving
Theorem~\ref{main:maps}. The minimum cost \(\sum_{i\in I_0}\deg t_i\)
is computable by testing all subsets of the finite index set,
including the empty subset if no pattern survives (B).
\end{proof}

This theorem covers the entire range of signatures of (H) whenever
the geometry and local data force the relevant powers. The contents
of the coefficient equations are a genuine limitation. For instance
\(y^5=4t(1-t)\) has genus two, all three indices five, and the
point \(t=1/2,\ y=1\). Its primitive triple is \((1,1,2)\).
The denominator valuation at two reduces the third weight to one.
Even perfect knowledge of all primitive triples in (H) does not
justify removing that point. On a different map the same point
may be a boundary point. For a fixed map the gcd is optimal for
the formal divisibilities alone, since the allowed local exponents
are progressions of step \(e_{is}\). Extra global restrictions can
improve it.

\subsection{Two additional tests on the same patterns}\label{sec:twoextra}
The other two results of \cite[Theorems 1.2 and 1.3]{Hotta} have different quantifiers. One controls a prime divisor. The other requires a bound for a difference.

\begin{proposition}\label{prop:twoextra}
Fix a pattern \(\rho\), a map \(i\), and a permutation \(j,k,l\) of \(J\). Denote the entries \(A_i,B_i,-C_i\) by \(T_0,T_1,T_\infty\), respectively. Each test below may be added to Theorem~\ref{thm:contact} on this pattern.
\begin{enumerate}
\item Assume the two-cubes assertion of \cite[Theorem 1.2]{Hotta}. Suppose \(3\mid\gcd(r_{ij},r_{ik})\), \(e_{il}\ge6\), and, with least nonnegative residues,
\[
 \begin{gathered}
 \rho_{il,q}\notin\{1,2\}\quad(q\in S),\\
 \rho_{il,q}\notin\{3,4,5\}\quad
       (q\in S,\ q\equiv1\bmod3).
 \end{gathered}
\]
This pattern produces no point off \(Z\).
\item Assume the gap inequality of \cite[Theorem 1.3]{Hotta}. Suppose \(r_{ij},r_{ik}\ge2\) and that on the pattern a known integer \(K\ge1\) bounds \(|T_l|\). Put
\[
 M_K=\max\{K+1,\lceil\min(2^{160}K^{4463/100},\,2^{152}K^{4507/100})\rceil\}.
\]
All interior solutions occur above the ratios of primitive triples with \(\max_s|T_s|\le M_K\). At most \(2 M_K^2\deg t_i\) points need be considered for this pattern.
\end{enumerate}
\end{proposition}
\begin{proof}
In the first case \eqref{eq:contrem} makes \(T_j=x^3,T_k=y^3\) with \(xy\ne0\), \(\gcd(x,y)=1\). For \(q\notin S\), a positive valuation of \(T_l\) is at least \(e_{il}\). For \(q\in S\), a positive valuation is \(\rho_{il,q}+e_{il}b\) for some \(b\ge0\). A zero residue and positive valuation require \(b\ge1\). Hence \(-T_l=x^3+y^3\) is nonzero and \(3\)-full, meaning that every prime divisor has valuation at least three. The asserted prime \(q\equiv1\bmod3\) with valuation \(3,4\) or \(5\) can neither lie outside \(S\) nor meet the second residue constraint inside \(S\).

For the second test the absolute values of the two selected entries are powers with the stated exponents. If their signs agree, their sum in absolute value is at most \(K\). Otherwise the difference of their magnitudes has absolute value \(|T_l|\ne0\). A unit forces the larger to be at most \(K+1\). In all other cases apply the gap inequality to the two positive powers, using monotonicity in the gap. The comparison with \(M_K\) is effective by raising positive numbers to the hundredth power. For \(t_i=A_i/C_i\) there are at most \(2M_K\) nonzero numerators and \(M_K\) positive denominators. Each reduced fibre has at most \(\deg t_i\) geometric points. Testing signs, valuations and lifts as in Theorem~\ref{thm:contact} finishes the calculation.
\end{proof}

Each successful pattern now either disappears or yields a finite set of fibres. Taking their union with the boundary and testing the original equations is exact. In the absence of an independent bound \(K\), a condition on valuation residues alone does not supply it. If all enabled tests fail, \eqref{eq:contrem} retains its full force.

\subsection{Finding all hyperbolic projections}\label{sec:allmaps}
The finiteness input here is the curve case of the orbifold theorem of Campana, also covered by Bartsch and Javanpeykar \cite[Theorem 1.1]{BJ}. We separate it from the algorithm. A bound on degree alone does not bound the coefficients of a rational function. We must show how to obtain a finite algebraic parameter set and extract the maps defined over the ground field.

\begin{proof}[Proof of Theorem~\ref{main:exhaust}]
Fix a map of degree \(d\), and let \(N_j\) be the number of geometric points above \(j\). The sum of multiplicities in that fibre is \(d\), so \(N_j\le d/b_j\). The marked fibres alone give the following lower bound on the total ramification:
\[
  2g-2+2d\ \ge\ \sum_{j\in J}(d-N_j)
             \ \ge\ d\left(3-\sum_{j\in J}1/b_j\right).
\]
For three positive integers \(a\le b\le c\) with sum of reciprocals below one, the deficit from one is at least \(1/42\). Indeed if \(a\ge3\) the sum is at most \(1/3+1/3+1/4\). If \(a=2\), then \(b\ge3\). For \(b=3,4,\ge5\), respectively, one needs \(c\ge7,5,b\), giving the maximum \(1/2+1/3+1/7\). Thus \(d\le84(g-1)\).

For fixed \(d\) only finitely many triples \(b_j\le d\) arise. For each admissible triple give the three marks of the projective line coefficients \(1-1/b_j\). The degree of the resulting orbifold canonical divisor is \(1-\sum 1/b_j>0\). Every map in question is dominant, separable, and has multiplicity at least \(b_j\) at every point above \(j\). These are precisely the required orbifold morphism inequalities. The line is smooth and proper, the divisor is supported on distinct points, and the source is normal. The cited theorem gives finiteness over \(\overline{\mathbb Q}\), even before we impose rationality.

We now construct a parameter space with no arbitrary change of representation. Choose a nonconstant \(x\in\mathbb Q(C)\), let \(s=[\mathbb Q(C):\mathbb Q(x)]\), and choose a basis \(a_1,\ldots,a_s\) with trace-dual basis \(a_1^*,\ldots,a_s^*\). These data can be computed by linear algebra on the generic fibre of \(x\), using the multiplication matrices for the trace and inverting their trace pairing. For example, for \(w^2=F(x,1)\) one can use \(1,w\) with dual \(1/2,1/(2w)\). Geometric integrality preserves the degree and the basis after extending constants. With \(c_i\) the pole degree of \(a_i^*\), write
\[
 t=\sum_i R_i(x)a_i,\qquad
 R_i=\operatorname{Tr}_{\mathbb Q(C)/\mathbb Q(x)}(t a_i^*).
\]
The following bound is uniform in \(t\):
\[
                         \deg (R_i)_\infty\le d+c_i.
\]
Here zero has pole degree zero. To verify the inequality, work over algebraically closed constants. For a point \(P\) of the \(x\)-line, put
\[
 m_P=\max_{Q\mid P}\left\lceil
 \frac{\max(0,-\operatorname{ord}_Q(t a_i^*))}{e(Q/P)}
 \right\rceil ,
\]
where \(e(Q/P)\) is the ramification index of \(x\). Multiplication by the \(m_P\)-th power of a local parameter at \(P\) makes the product integral everywhere over \(P\). Its trace is integral. Thus the pole order of the trace at \(P\) is bounded by \(m_P\), at most the sum of the pole orders of the product over \(P\). Summation proves the bound.

Write \(R_i=P_i/Q_i\) with coprime polynomials of degrees at most \(d+c_i\) and \(Q_i\) monic. This is possible because the pole degree on the projective line is the larger degree after cancellation. Represent zero uniquely by \(0/1\). Use separate charts for the degrees. Coprimality and the leading coefficient conditions are polynomial equalities and inequations.

Here are details for imposing the three geometric fibres on these charts. Run over all triples of partitions of \(d\) with the required minima. For each partition introduce the indicated number of distinct points of \(C\), with the prescribed orders of \(t,\ t-1,\ 1/t\) at the corresponding marks. Require that there are no other points mapping to any mark and exclude constant maps. All these conditions are constructible:
\begin{enumerate}
\item On finitely many affine charts write \(t=N/D\) by clearing the fixed denominators and those of the \(R_i\). The three orders are differences of orders of the pairs \((N,D),(N-D,D),(D,N)\). Common zeros are allowed. Each nonzero expression ranges in a fixed finite-dimensional span of functions regular on the chart. A common pole divisor for a basis bounds the order of every zero of every nonzero member, by equality of the degrees of zeros and poles.
\item Cover the smooth chart by the loci on which a chosen Jacobian minor is nonzero and a remaining coordinate is a parameter. The derivative along that coordinate on the curve is obtained by solving the linearized chart equations with this minor. The first \(k\) derivatives, starting with order zero, vanish and the derivative of order \(k\) is nonzero exactly for order \(k\), in characteristic zero. After clearing the nonvanishing minor this is a polynomial test. One may therefore express every required order using the finite bounds just obtained.
\item Additional points are excluded by projecting the incidence conditions for another point outside the indicated lists and taking the complement. Equivalently apply elimination of quantifiers over algebraically closed fields. This step prevents maps of higher degree from entering through an incomplete fibre.
\end{enumerate}
For clarity, the finite projections in the last step are algorithmic. In one variable, split into cases by the degrees of the specialized polynomials, take the gcd of all nonzero equations by Euclidean division, branching on vanishing leading coefficients, and discard roots of the product of the inequations. In characteristic zero the squarefree part of that gcd divides the product precisely when all roots are forbidden. If no equation remains, finitely many nonzero polynomials cannot exclude the entire line. Converting Boolean combinations to finite unions of such systems and iterating eliminates every auxiliary variable.

There is also a direct proof of finiteness for these charts which explains the strict inequality. If a constructible coefficient set were infinite, a locally closed part would contain an irreducible algebraic curve of varying coefficients over \(\mathbb C\). Fix the degree and the three partitions on this part. Pass to a finite cover of the parameter curve so that all marked preimages are rational over its function field. After shrinking the smooth parameter curve \(B\), they give disjoint sections and the generic morphism extends to a family \(C\times B\to\mathbb P^1\). For this extension spread out the finite charts of the generic morphism and remove the projection of the uncovered closed locus by properness of \(C\). Remove also the vertical components of the three pullback divisors. Their remaining horizontal components are exactly the sections with their generic multiplicities.

At a general parameter the derivative along \(B\) is a nonzero section of \(t^*T_{\mathbb P^1}\). Indeed a zero generic derivative would make the function independent of the parameter in characteristic zero, contrary to uniqueness of the normalized coefficients. Near a moving preimage of multiplicity \(b\), a target coordinate vanishing at the fixed mark pulls back to \(z^b u\), where \(z\) cuts out the section and \(u\) is a unit. Its parameter derivative is divisible by \(z^{b-1}\). Thus the zeros of the derivative on a general fibre have total degree at least
\[
        \sum_j(d-N_j)\ \ge\ d\left(3-\sum_j1/b_j\right)>2d.
\]
This contradicts \(\deg(t^*T_{\mathbb P^1})=2d\). At equality the last contradiction disappears.

The coefficient set is therefore finite over the algebraic closure. Project to one coefficient at a time. Each finite projection is cut out by univariate tests over \(\mathbb Q\). Factoring their nonzero equations and retaining the rational roots yields a finite Cartesian list. Substitution removes spurious combinations. No choice of a rational point above a mark is required in this elimination.

Finally at any pattern
\[
                 r_{ij}(\rho)\mid e_j(t_i),\qquad e_j(t_i)\le b_j(t_i).
\]
Hence an index passing the reciprocal sum test lies in \(\mathcal M(C)\). The converse need not hold, since a minimum of two and a gcd of one can occur in the same fibre. Compute a common \(S\) by \eqref{eq:contact} and the exact joint sets by Lemma~\ref{lem:contactlocal}. For a subcollection, deleting the other coordinates of a joint set gives exactly its own set on this \(S\). Indeed at a local point avoiding its marks all the retained residues are locally constant. A sufficiently small open disc in the smooth local curve contains infinitely many points, so it avoids any extra finite set after moving the point if necessary. This proves the reverse inclusion in the projection assertion. A successful subcollection therefore also yields success for the full list, whose new boundary fibres are simply factored. Theorem~\ref{thm:contact} now gives the bound \(63\cdot84(g-1)\#\mathcal M(C)\).
\end{proof}

The failure of the degree bound at equality is essential. A map to an elliptic curve may be composed with multiplication by arbitrarily large integers. We now replace the degrees of the resulting projections by finite data describing \emph{where} they can succeed.

\subsection{The three cases of equality}\label{sec:euclid}
Arrange three positive integers in increasing order. If their reciprocal sum is one, the first is two or three. With first entry three equality forces all entries to be three. With first entry two the second is three or four and determines the last. The possibilities, up to permutation, are
\begin{equation}\label{eq:flat}
 (3,3,3),\qquad(2,4,4),\qquad(2,3,6).
\end{equation}
For a test in Theorem~\ref{main:maps} which succeeds outside \(\mathcal M(C)\), one has
\[
 1\le\sum_j1/b_j\le\sum_j1/e_j\le\sum_j1/r_j\le1 .
\]
Here the last inequality for (B) follows from \(r_j\ge3\). Every inequality is equality term by term, so \(r_j=e_j=b_j\). For (B) only \((3,3,3)\) survives. The same argument allows all of \eqref{eq:flat} when we enable the equality test. Maps in \(\mathcal M(C)\) whose weights drop at bad primes remain in the finite search, whatever their residual signature.

\begin{lemma}[Arithmetic at equality]\label{lem:equalarith}
In a primitive sum of three nonzero integers whose absolute values have the respective weights in \eqref{eq:flat}, the first two signatures are impossible. The third gives the absolute values \((9,8,1)\) in the order \((2,3,6)\).
\end{lemma}
\begin{proof}
The first case is Fermat for cubes. In the second, a square would be the sum or a positive difference of two fourth powers. The sum is excluded by \cite[Main Theorem, part 2]{DM}, the difference by the square-area argument of \cite[Appendix A]{Conrad}, given also in the proof of Theorem~\ref{thm:kumclosed}. For the last case write the absolute terms as \(a^2,b^3,c^6\) with \(a,b,c>0\). Division by \(c^6\) gives
\[
 y^2=x^3+\eta,\qquad y=a/c^3,\quad x=\pm b/c^2,\quad\eta=\pm1.
\]
For \(\eta=1\) the descent in the proof of Theorem~\ref{thm:kumclosed} gives \(x=2,\ y=3\) when \(xy\ne0\), \(y>0\). For \(\eta=-1\), put \(X=x-1\). The two isogenous equations have right sides
\(X^3+3X^2+3X\) and \(X^3-6X^2-3X\).
The descent of \cite[Ch.~III]{ST} has images contained in the classes \(\{\pm1,\pm3\}\). Indeed negative valuations of \(X\) are even by the leading term, and positive ones away from three are even by the linear term. On the first equation \(X^2+3X+3>0\), giving exactly the classes \(1,3\) from the origin of the group and \((0,0)\). On the second, the classes \(1,-3\) occur. Class \(-1\) would give
\(L^2=-M^4-6M^2H^2+3H^4\) for coprime \(M,H\), by putting \(X=-M^2/H^2\). Reduction modulo three forces \(3\mid M\), then the right side has valuation one. Class \(3\) would give class \(-1\) by multiplication. The images thus both have size two, giving rank zero by the two-isogeny formula. The point counts at five and seven are six and four. Cubing is bijective at five, and at seven only \(x^3=1\) among \(0,1,-1\) gives a square \(x^3-1\). Prime-to-characteristic torsion injects at each good prime, so the torsion order divides two. The only points are infinity and \((1,0)\). This excludes the negative sign. Finally \(a=3c^3,\ b=2c^2\) force \(c=1\) by primitivity.
\end{proof}

This computation is classical and is also consistent with the broader signed Catalan assertion \cite[Theorem~9.1]{OAI}. In particular the direct tests with \(\sum 1/r_j\le1\) need only (H) beyond classical results. Even (B) on a hyperbolic pattern follows from (H), since each row has at least one base squared with a prime of valuation exactly two. The equality \((3,3,3)\) is already excluded by Fermat.

\subsection{One character for each Euclidean signature}\label{sec:onechar}
Fix an ordering \(\mathbf d=(d_0,d_1,d_\infty)\) of a triple in \eqref{eq:flat}. Write
\[
 m=\operatorname{lcm}_j d_j,\qquad h_j=m/d_j,\qquad
 R(T)=T^{h_0}(1-T)^{h_1},\qquad E_{\mathbf d}: W^m=R(T).
\]
We always take the smooth projective model. At least one \(h_j\) equals one, and their sum is \(m\). The valuation of \(R\) at each mark is congruent to \(h_j\bmod m\), including at infinity. An order prime to \(m\) gives geometric connectedness and a unique rational point over that mark, which we take as origin. The three indices are \(d_j\), and Riemann--Hurwitz gives genus one. The action of the group scheme \(\mu_m\) by scaling \(W\) fixes the origin and hence acts by group automorphisms. These are the classical three-mark elliptic orbifolds, cf.\ \cite{Engel}. Our use of equivariant maps is related to the description of twists by Prym varieties in \cite[Theorem~1.1]{Salami}. We need a nonvanishing criterion without a chosen rational point on the covering curve, including the case of a disconnected torsor.

For \(t\in\mathbb Q(C)\setminus\mathbb Q\) write \([R(t)]\) for its class modulo \(m\)-th powers. At a geometric point over a mark \(j\) the order of \(R(t)\) is the local multiplicity times the order of \(R\) at \(j\). Therefore
\begin{equation}\label{eq:unramflat}
  m\mid\operatorname{div} R(t)
       \quad\Longleftrightarrow\quad d_j\mid e_j(t)\quad(j\in J),
\end{equation}
where divisibility of a divisor means divisibility of each coefficient. At a local point off the marks,
\[
 v_q(R(t))=h_0 k_{0,q}+h_1 k_{1,q}-(h_0+h_1)k_{\infty,q}
       \equiv\sum_j h_j k_{j,q}\pmod m.
\]
At most one contact is positive. Consequently the single residue vanishes if and only if \(d_j\mid k_{j,q}\) for every \(j\). This is a statement about valuations. A unit need not be a local \(m\)-th power. For instance \(2\) is a unit at seven and is not a cube there.

For the cubic signature the two equations \(U^3=t,\ V^3=1-t\) give, over the function field, a torsor under \(\mu_3^2\). Divisibility in \eqref{eq:unramflat} makes both individual divisors divisible by three. Locally one removes a cube of a uniformizer, leaving a unit. Adjoining its cube root is étale in characteristic zero. The normalized pullback is thus étale over \(C\), with components allowed. The multiplication character \((U,V)\mapsto UV\) gives the quotient \(W^3=t(1-t)\) by the antidiagonal subgroup. Indeed at the generic point the invariant monomials in the basis \(U^iV^j\), \(0\le i,j<3\), have \(i=j\). The calculation with the contacts explains why discarding the second character retains precisely the simultaneous divisibility test. We never infer that a local lift of the quotient lifts through both cube roots.

\subsection{The finite list of relevant classes}\label{sec:classes}
For \(f\in\mathbb Q(C)^\times\) with \(m\mid\operatorname{div} f\), the function
\[
  \lambda_{q,[f]}: C(\mathbb Q_q)\longrightarrow\mathbb Z/m,\qquad
             P\longmapsto v_q(f(P))\bmod m
\]
extends across every zero and pole. In a local parameter \(z\) at such a point write \(f=z^{mn}u\) with \(u\) a unit. The extended value is \(v_q(u(P))\bmod m\). A change of parameter alters the valuation by a multiple of \(m\), and multiplication by an \(m\)-th power has the same effect. The function is locally constant. By the chart argument of \eqref{eq:contact}, used for a rational divisor with both signs, it vanishes identically outside an effectively computable finite set of primes.

Finiteness of everywhere locally soluble twists is familiar in finite descent, see Stoll \cite[\S\S4--5]{Stoll}. Our filtering condition is weaker. It asks only for the vanishing of a valuation residue at some local point and does not test lifts through the torsor.

We check local solubility first. Spread out a smooth proper geometrically integral model away from a finite set of primes by the equations and Jacobian criterion, enlarging the set so that the fibres are geometrically connected. For instance one can check geometric smoothness and irreducibility on the fibres by elimination using a bounded-degree projective presentation, or spread out a smooth model and the equality \(H^0(\mathcal O)=\mathbb Q\) by cohomology and base change. At good primes \(q>4g^2\) the Hasse--Weil lower bound \(q+1-2g\sqrt q>0\) and smooth lifting give local points. The remaining primes use Lemma~\ref{lem:contactlocal} and the real place uses real closed field elimination. Henceforth assume there is a point at every completion.

\begin{lemma}[Relevant classes]\label{lem:active}
The following set is finite and effectively computable:
\[
 \mathcal U_m(C)=
 \{[f]\in\mathbb Q(C)^\times/\mathbb Q(C)^{\times m}:
   m\mid\operatorname{div}f,\quad
   0\in\lambda_{q,[f]}(C(\mathbb Q_q))\ \text{for all finite }q\}.
\]
\end{lemma}
\begin{proof}
The map \([f]\mapsto[\operatorname{div}(f)/m]\) takes values in \(\operatorname{Jac}(C)[m](\mathbb Q)\). Its kernel consists of classes of constants, since a rational principal divisor has a defining function over \(\mathbb Q\) by Riemann--Roch. All the rational torsion classes here admit rational divisor representatives. Indeed the obstruction to descending an invariant divisor class lies in \(\operatorname{Br}(\mathbb Q)\) and restricts to zero at a completion with a point, by evaluation at that point. Injectivity of the global-to-local Brauer map kills it, as in \cite[\S3, (3-1)]{Creutz}.

For explicit computation one can enumerate divisors of degree zero over finite extensions and retain pairwise inequivalent ones killed by \(m\). Equivalence and triviality after multiplication are Riemann--Roch tests on divisors of degree zero. Stop when \(m^{2g}\) geometric classes have appeared, the order of geometric \(m\)-torsion in characteristic zero. A common normal field of definition of these representatives suffices to compute the Galois action. For each fixed class enumerate rational divisors, that is, sums of orbits of closed points with integer multiplicities, until a representative \(D\) is found. The preceding descent guarantees termination. Find \(f_D\) with \(\operatorname{div}(f_D)=mD\) by the same test.

Take one common finite set \(S_m\) outside which every \(\lambda_{q,[f_D]}\) vanishes. A class above \([D]\) has the form \([c f_D]\). Its activity requires \(v_q(c)\equiv0\bmod m\) for \(q\notin S_m\), since a local point exists there. Thus it suffices to try
\[
                   c=\pm\prod_{q\in S_m}q^{a_q},
                \qquad 0\le a_q<m .
\]
One sign suffices for odd \(m\). For \(q\in S_m\) test the local zero condition exactly by Lemma~\ref{lem:contactlocal}, omitting zeros and poles. Omission is valid since a nonempty open subset of a smooth local curve is infinite. This proves the assertion, with at most \(\gcd(2,m)m^{|S_m|}\#\operatorname{Jac}(C)[m](\mathbb Q)\) trials.
\end{proof}

\subsection{Realizing a class by a projection}\label{sec:realize}
Let \(Y_f\) be the normalization of \(C\) in the finite étale generic algebra \(Z^m=f\). It is a finite étale \(\mu_m\)-torsor over \(C\), by the uniformizer argument above. Over a splitting field let
\(A_f=\prod_D\operatorname{Jac}(D)\), where \(D\) runs over the geometric components of \(Y_f\). The permutation and transport of components descend the product to \(\mathbb Q\). Equivalently this is the identity component of the Picard scheme. We let every deck transformation act on divisor classes by \emph{pushforward}. This convention matters for the character in the next test.

\begin{theorem}[Equivariant realization]\label{thm:realize}
For every such class and every ordered signature \(\mathbf d\) as above,
\[
 \begin{aligned}
 &\exists\,t\in\mathbb Q(C)\setminus\mathbb Q
                   \text{ with }[R(t)]=[f]\\
 &\hspace{22mm}\Longleftrightarrow\
 \operatorname{Hom}_{\mathbb Q,\mu_m}(A_f,E_{\mathbf d})\ne0 .
 \end{aligned}
\]
This condition is decidable. In the affirmative case a projection can be constructed.
\end{theorem}
\begin{proof}
If \(R(t)=f h^m\) with \(h\in\mathbb Q(C)^\times\), set \(T=t,\ W=hZ\) on \(Y_f\). This defines an equivariant map to \(E_{\mathbf d}\) on a dense open and it extends by properness on the smooth components. It is nonconstant on every component because the composite with \(T\) is \(t\) pulled back along a finite surjective map. Pushing forward degree-zero divisors on each component and adding in \(E_{\mathbf d}\) gives a rational equivariant homomorphism. It is nonzero, since the image of a difference of points on one component is the difference of their images.

Conversely take a nonzero equivariant homomorphism \(\phi\). Choose a rational effective divisor of positive degree on \(C\), for instance a hyperplane section, and pull it back to \(Y_f\), calling the pullback \(H\). The group \(\mu_m(\overline{\mathbb Q})\) permutes the components transitively, because each component surjects onto \(C\) and the group is transitive on a geometric fibre. Hence \(H|_D\) has the same positive degree \(a\) on every component, and \(\phi\) is nonzero on each factor. The maps
\[
 D\longrightarrow E_{\mathbf d},\qquad
 P\longmapsto\phi\big([aP-H|_D]\big)
\]
are compatible with Galois and the deck group. If one were constant, all differences of points on that component would map under \(\phi\) into \(E_{\mathbf d}[a]\). They generate the Jacobian, whose connected image in a finite group would be zero. Thus these maps assemble to a rational equivariant map nonconstant on every component. The invariant coordinate \(T\) descends to a nonconstant \(t\) on \(C\), and \(W/Z\) descends to \(h\in\mathbb Q(C)^\times\) since both numerator and denominator transform by the same character. Indeed the invariant subalgebra of the generic algebra with basis \(1,Z,\ldots,Z^{m-1}\) is \(\mathbb Q(C)\), even for a split algebra. Taking \(m\)-th powers proves \(R(t)=f h^m\).

Here is a decision procedure that does not require an effective bound on the degree of a first projection. It is the nonvanishing variant of the torsion method of Alp\"oge and Lawrence \cite[Algorithm~7.6 and Theorem~7.7]{AL}. Run two searches in parallel. Enumerate pairs \(t,h\) as above and test the identity by arithmetic in the function field. This search terminates in the affirmative case. For the negative case fix a prime \(\ell\nmid m\). For \(n=1,2,\ldots\), compute the finite group of homomorphisms
\[
 A_f[\ell^n](\overline{\mathbb Q})\longrightarrow
 E_{\mathbf d}[\ell^n](\overline{\mathbb Q})
\]
commuting with Galois and the geometric deck group. The divisor enumeration in Lemma~\ref{lem:active}, now on the separate geometric components, gives the torsion tables. Adjoin all component fields and \(\mu_m\) to a common normal field for the representatives. Addition, group actions and restriction to \(\ell\)-torsion are finite operations on these tables.

Stop with a negative answer if all these homomorphisms restrict to zero on \(\ell\)-torsion. To justify the test, compatible systems at every level are precisely homomorphisms commuting with both actions on the corresponding Tate modules. By Faltings' homomorphism theorem \cite[\S5, Satz~4]{Faltings}, applied to the off-diagonal block of the endomorphisms of \(A_f\times E_{\mathbf d}\), after tensoring with \(\mathbb Q_\ell\) this space is
\(\operatorname{Hom}_{\mathbb Q,\mu_m}(A_f,E_{\mathbf d})\otimes\mathbb Q_\ell\).
Indeed, over a field containing \(\mu_m\) the additional conditions are the kernels of the finitely many maps \(\phi\mapsto\phi\gamma_*-\gamma\phi\) on homomorphisms, and taking kernels commutes with scalar extension. If a nonzero Tate-module map exists, divide by the largest common power of \(\ell\) in its matrix. This gives an integral commuting map nonzero modulo \(\ell\), preventing a negative answer. Conversely if the negative test never stops, the finite sets of commuting maps with nonzero restriction to \(\ell\)-torsion form a finitely branching tree under restriction with vertices at arbitrarily large depths. Choosing at each step a vertex with descendants at arbitrarily large depths yields an infinite path. It defines a nonzero Tate-module map. Thus one of the searches must terminate, and their answers are mutually exclusive.
\end{proof}

\subsection{Completeness of the decision}\label{sec:proofcomplete}
For clarity, work on the product \(\Omega_C=\prod_{q<\infty} C(\mathbb Q_q)\). For a fixed projection the residues extend to the marks by the same local-parameter calculation as in Lemma~\ref{lem:contactlocal}. The resulting tests are defined on all of \(\Omega_C\). A finite collection of their predicates depends on finitely many primes and is locally constant. Each resulting pattern can be realized off any additional finite union of marked fibres by perturbing each of its finitely many local components. This operation preserves all the residues concerned. Consequently adding or deleting a map acts by refinement or projection on patterns, even if its boundary differs. Enlarging a valid bad set adds only zero residues for a retained map, and passing to an isomorphic smooth model does not change any predicate. This use of local tuples makes no assertion of simultaneous global approximation.

\begin{proof}[Proof of Theorem~\ref{main:complete}]
If the local test fails we have the claimed local certificate. Otherwise enumerate \(\mathcal M(C)\) by Theorem~\ref{main:exhaust}. For each enabled ordered signature \(\mathbf d\) of equality, compute \(\mathcal U_m(C)\) and retain exactly its classes with nonzero equivariant Hom in Theorem~\ref{thm:realize}. Choose one resulting map for each retained class and add it to the list. For the original tests (B) and (H) only the cubic signature is required when (B) is enabled. The search for (H) alone needs no extra maps. For the extended test enable all three signatures. Repeated maps may be discarded.

\emph{Necessity.} Suppose some finite list of maps covers every tuple by the enabled tests. Fix a tuple. A successful hyperbolic projection is already listed. If a successful projection lies outside \(\mathcal M(C)\), it has exactly the successful ordered signature of equality by the chain preceding Lemma~\ref{lem:equalarith}. Its character is unramified by \eqref{eq:unramflat}, and success on this tuple puts the class in \(\mathcal U_m(C)\). The projection itself witnesses the required homomorphism. Its replacement by the chosen representative of that class preserves the vanishing of the character at every finite place. At the tuple the replacement therefore has \(d_j\mid r_j\) for all \(j\). It passes (B) in the cubic case and the weak reciprocal-sum test in the extended case. The representative may have larger geometric indices, which cannot invalidate either conclusion. This proves coverage by the computed list.

\emph{Sufficiency and output.} Compute the exact joint patterns of the list using the common bad set. If they are covered, the list itself is a certificate. If they are not, a failed pattern supplies a tuple defeating every possible certificate by the preceding argument. No rational point is inferred from the tuple. For a successful list factor the boundary fibres of the \emph{chosen} maps, not those of the discarded maps. At a rational point outside this boundary, (B) excludes the corresponding branch, (H) restricts the projection to \(\mathcal T\), and Lemma~\ref{lem:equalarith} either excludes the branch or gives a permutation of \(1+8=9\), already in \(\mathcal T\). Factoring and testing the reduced fibres as in Theorem~\ref{thm:contact} is exact. In particular class replacement need not preserve a former map's boundary or the values of its individual target parameters.

\emph{Termination.} There are at most
\[
 \#\mathcal M(C)+
 \#\mathcal U_3(C)+3\#\mathcal U_4(C)+6\#\mathcal U_6(C)
\]
maps in the extended list, by the numbers of ordered signatures. The bad sets depend on the model, the torsion representatives and the chosen maps. Theorem~\ref{thm:realize} terminates without an a priori degree cutoff on the representatives. The remaining tests concern finite sets. This proves the equivalence and the output assertion of Theorem~\ref{main:complete}.
\end{proof}

For the cubic test alone there is a smaller description of the minimum number of projections. Each realized active class contributes the set
\(\bigcap_q\{\lambda_{q,[f]}=0\}\) on the product of local points. In this test only \(3\mid r_j\) for all \(j\) is required. Thus even geometrically hyperbolic maps can be replaced by a single class each. Minimizing the number of these sets needed to cover the finite joint patterns computes the true minimum over all degrees. Classes and their inverses have identical zero sets, whether or not both are realized. For the combined test one must retain the full success sets of the hyperbolic projections.

\begin{corollary}[Families and additional inputs]\label{cor:extra}
The decision is uniform for computably presented families of smooth projective geometrically integral curves of genus at least two over \(\mathbb Q\). It remains a decision if one adds any of the following operations:
\begin{enumerate}
\item the two-cubes test of Proposition~\ref{prop:twoextra} on arbitrary maps;
\item a finite supplied list of projections with independently certified gap bounds on specified patterns as in that proposition;
\item direct transfer to any member of a supplied finite list of solved hyperelliptic targets as in Theorem~\ref{main:recognition}, for hyperelliptic sources, or to any of a finite list of elliptic curves with independently known finite rational loci, for all sources.
\end{enumerate}
Each arithmetic conclusion uses only the hypotheses of the operations selected. A solved target includes a proof of completeness independent of the source problem.
\end{corollary}
\begin{proof}
The first operation requires \(b_j,b_k\ge3,\ b_l\ge6\), so its maps are already in \(\mathcal M(C)\). For the second, append the given maps before forming joint patterns. The supplied bound must concern primitive terms after denominators are cleared. For instance, the two squares \((s+1)^2,s^2\) of consecutive positive integers are coprime and have difference \(2s+1\). Divisibility of the first two terms and their signs alone give no such bound. For any fixed set of primes one can take \(s\) a growing multiple of their product so the positive differences are units there.

For the last operation use Theorem~\ref{main:recognition} or compute \(\operatorname{Hom}_{\mathbb Q}(\operatorname{Jac}(C),E)\) for the given elliptic target \(E\). Its nonvanishing is equivalent to a nonconstant map, by the same divisor argument and torsion search as in Theorem~\ref{thm:realize} with trivial action. One such map suffices, by taking inverse images of the given finite list. A chain of nonconstant maps ending at a supplied target gives a single nonconstant map by composition. A direct certificate on an intermediate curve also pulls back. Indeed its marked multiplicities are multiplied by ramification indices so their gcds can only increase by divisibility, and its local tuples are images of source tuples. Residual exponents upstairs are thus multiples of the corresponding ones downstairs, preserving each direct test. This argument uses only the direct tests of Theorem~\ref{main:complete} for intermediate curves.

All algorithms take the equations as inputs, with no common bound on genus. For a computable family the same algorithm therefore decides the property and produces a certificate or a negative answer at each parameter. If every member admits such a certificate, this gives a uniform procedure producing one for each member. Conversely such a procedure implies memberwise existence. This does not decide a universal quantifier over infinitely many unspecified parameters or bound the running times uniformly.
\end{proof}

For the two-cubes test one can refine the local calculation further. At a prime of \(S\), subdivide the pattern by whether \(k_{l,q}\) is \(0,1,2,3,4,5\), or at least six. These predicates are decidable by the same local field calculation. If \(3\mid r_j,r_k\) and \(e_l\ge6\), absence of contacts \(1,2\) and of contacts \(3,4,5\) at \(q\equiv1\bmod3\) is precisely the contradiction obtainable from the two valuation requirements in that test. At the level of these two requirements this is exact: a contact \(1,2\) makes the fullness premise fail, and an allowed prime with contact \(3,4,5\) prevents this particular contradiction. Neither is evidence of global solubility. The refinement is a sufficient extra test on the finite maps in \(\mathcal M(C)\). Unlike residues, exact small valuations at a boundary point of another map must be handled on the complement of all marked fibres, as in Lemma~\ref{lem:contactlocal}.

\begin{remark}[Number fields]\label{rem:fields}
The decision on \emph{valuation coverage} works over any fixed number field \(K\). Use normalized discrete valuations of primitive local coordinates, all archimedean places in the preliminary local check, and finite extensions of the local fields in the decision on patterns. For the latter, one can represent \(K_v\) in a basis over \(\mathbb Q_p\) with multiplication given by a defining polynomial over \(\mathbb Q\) irreducible over \(\mathbb Q_p\), obtained by approximating a local generator and using Hensel's lemma and Krasner's lemma. To encode the chosen embedding of \(K\), specify the images of generators as roots in isolating local balls. The valuation of a nonzero element equals the valuation of its norm to \(\mathbb Q_p\) divided by the residue degree. This reduces the local questions to the same first-order decisions. All other geometric arguments above are over number fields. In Lemma~\ref{lem:active} the constants are now in
\[
 \{c\in K^\times:v_{\mathfrak p}(c)\equiv0\bmod m
                      \text{ off }S_m\}/K^{\times m}.
\]
To obtain this finite group, write \((c)=\mathfrak a^m\) in the ring of \(S_m\)-integers. Compute its class group and units, using ordinary number-field algorithms \cite{Cohen}. For each class killed by \(m\), choose \(\mathfrak a\) and a generator of \(\mathfrak a^m\). Changing the ideal by a principal ideal changes that generator only by an \(m\)-th power and an \(S_m\)-unit. The finitely generated unit group modulo \(m\)-th powers is finite. This proves the required enumeration. Point determination over \(K\) still needs valid arithmetic lists for the resulting signatures, ideal classes and units. The ten rational triples alone cannot provide such lists. Section~\ref{sec:field} supplies one in the strictly hyperbolic case under a separate height input.
\end{remark}

\subsection{A hyperelliptic family at equality}\label{sec:flatex}
For each integer \(k\ge2\) set \(A=x^k-1,\ B=x^k+1\). Consider
\[
 D_k:\quad y^2=B(B^3-4A^3),\qquad
 t=\frac{1-y/B^2}{2},\qquad t(1-t)=(A/B)^3 .
\]
The polynomial has degree \(4k\) and leading coefficient \(-3\). The roots of \(B\) are simple and are not roots of \(A\). Those of the other factor come in three disjoint sets defined by \(B=\gamma A\) with \(\gamma^3=4\). Each gives \(x^k=(\gamma+1)/(\gamma-1)\ne0\) and has \(k\) distinct roots. Thus \(g(D_k)=2k-1\). At a zero of \(A\) the two unramified points on the double cover have \(y=\pm B^2\), and one of \(t,1-t\) vanishes to order three by the product formula. At each zero of \(B\), its order on the double cover is two and \(y\) has order one, so \(t\) has pole order three. There are no other marked fibres, since \(A/B\) is a unit at infinity. All three minima and gcds equal three. Hence \(t\notin\mathcal M(D_k)\), but it gives a cubic certificate with trivial character. Fermat for cubes and the boundary calculation give
\[
 D_k(\mathbb Q)=\{(x,\pm4):x\in\mathbb Q,\ x^k=1\}
       \ \cup\ \{(x,0):x\in\mathbb Q,\ x^k=-1\}.
\]
There are three points for odd \(k\) and four for even \(k\). The two geometric points at infinity have nonsquare leading coefficient and are not rational. The example concerns this projection and does not rule out other projections of the same curve.

\subsection{A strict two-map theorem in unbounded genus}\label{sec:strict}

Here the cost is the number of maps. We allow \emph{every} nonconstant
rational function on the curve as a potential competitor. We fix the
arithmetic rule to be the cubic one: all three geometric fibre divisors
must be divisible by three, and at a given pattern all three contact
orders at every place must be divisible by three. This is an exclusion
by Fermat for cubes (Euler, or \cite{Wiles,TW}). No extra restrictions on patterns
or other arithmetic tests are allowed in this comparison.

\begin{theorem}[Two maps are necessary and sufficient]\label{thm:strict}
Let \(n\ge1\) be prime to six and \(p\ge5\) prime with \(p\nmid n\).
Write \(C_*\) and \(D_{n,p}\) for the smooth projective models of
\[
 C_*:\ y^3=x(x-1)(x+1)^2,\qquad
 D_{n,p}:\ y^3=x(x-1)(x+1)^2,\quad s^n=p x.
\]
Then \(g(D_{n,p})=2n\). The minimum number of maps giving a complete
direct cubic certificate on \(D_{n,p}\) is two, attained by
\[
 t_1=x,\qquad t_2=(x+1)/2.
\]
The rational points are exactly the points over \(x=0,\infty\) for
\(n>1\), and the four points over \(0,1,-1,\infty\) for \(n=1\).
\end{theorem}

\begin{proof}
The four orders of the defining function on the line are \(1,1,2,-4\).
Each is prime to three, so there is one rational point above each mark
and the cubic map is totally ramified there. Riemann--Hurwitz gives
\(2g(C_*)-2=-6+8=2\). On \(C_*\), \(x\) has one zero and one pole,
both of order three. Taking the \(n\)-th root gives a geometrically
connected cover totally ramified at just those two points, since an
extension containing that root must have ramification index divisible
by \(n\). Thus
\[
 2g(D_{n,p})-2=2n+2(n-1).
\]
Both displayed maps have the required geometric divisibilities.

First consider a point of \(C_*\) off the four fibres. At an odd
prime a pole of \(x\) has order divisible by three by taking valuations
in the equation. For integral \(x\), at most one of \(x,x-1,x+1\)
has positive valuation, and that valuation is divisible by three.
Both maps therefore pass at every odd prime. At two, if \(v_2(x)\ne0\),
the same equation gives \(3\mid v_2(x)\) and \(t_1\) passes.
For a dyadic unit set \(r=v_2(x-1)\), \(s'=v_2(x+1)\). Then
\[
 \min(r,s')=1,\qquad r+2s'\equiv0\pmod3,
 \qquad r\equiv s'\equiv1\pmod3 .
\]
The contacts of \(t_2\) at the finite marks are \(s'-1,r-1\);
the contact at infinity is zero. Thus every joint pattern is covered.
The assertion persists under pullback. At a rational interior point
the selected map would give a primitive sum of three nonzero signed
cubes, which is impossible. For \(n>1\), \(s^n=\pm p\) has no rational
solution by the valuation at \(p\). The ramified fibres supply the
remaining rational points.

We now rule out every singleton. Write \(D=D_{n,p}\) and use \(J_B\)
for the Jacobian of a curve \(B\). The following two facts will be used:
\[
 J_D[3](\mathbb Q)=
 \left\langle [\operatorname{div}(x)/3],
                [\operatorname{div}(x-1)/3]\right\rangle,\qquad
 \operatorname{Hom}_{\mathbb Q}(J_{\widetilde D},E_*)=0 ,
 \tag{*}\label{eq:strictfacts}
\]
where \(\widetilde D\) is the normalization obtained by adjoining
\(z^3=x\) and \(E_*\) is \(w^3=t(1-t)\), with origin above infinity.
We prove both facts below.

Suppose a singleton \(t\) worked. Then \(a=t(1-t)\) has divisor
divisible by three. At each finite prime \(q\), every local point
away from the marks has \(v_q(a)\equiv0\bmod3\): otherwise use that
point at \(q\) and arbitrary local points elsewhere to produce a failed
pattern. Such choices exist since \(D\) has a rational smooth point
and its local discs are infinite. By the first assertion in
\eqref{eq:strictfacts} there are integers \(i,j\), a rational constant
\(c\ne0\) and \(h\in\mathbb Q(D)^\times\) with
\[
                 a=c x^i(x-1)^j h^3.
\]
Indeed the difference of the three divided divisors is rational and
principal. Its one-dimensional space of defining functions descends
by base change for sections. Near the point over \(x=0\) choose
\(q\)-adic points with \(v_q(x)>0\), avoiding the finitely many
exceptional zeros and poles. Then \(3\mid v_q(x)\) and \(v_q(x-1)=0\),
so \(3\mid v_q(c)\) for all \(q\). Hence \(c\) is a rational cube.
There is a dyadic point over \(x=-1\) because raising units to the
odd power \(n\) is bijective on \(\mathbb Z_2^\times\) by Hensel's
lemma. Nearby \(v_2(x)=0\) and \(v_2(x-1)=1\), forcing \(3\mid j\).
Consequently \(a\) becomes a cube on \(\widetilde D\). The resulting
nonconstant map to \(E_*\) contradicts the second assertion of
\eqref{eq:strictfacts}: pushforward composed with pullback acts on
\(E_*\) by multiplication by the positive degree.

To prove \eqref{eq:strictfacts}, start on \(C_*\). The two displayed
classes are independent even geometrically. Over the algebraic closure
a cube root of \(x^i(x-1)^j\) on \(C_*\) is an eigenfunction for
\(y\mapsto\zeta_3y\), hence is \(R(x)y^k\) with \(0\le k<3\).
Comparing orders on the line after cubing, first at \(-1\) and then
at \(0,1\), gives \(k=0\) and \(3\mid i,j\). Rational three-torsion
is isotropic for the Weil pairing since \(\mu_3(\mathbb Q)=1\).
Nondegeneracy for the canonical principal polarization bounds the
dimension by two \cite{MilneStrict}. This proves the first fact on
\(C_*\).

Over \(C_*\) the cubic extension \(z^3=x\) is connected by this same
independence and is unramified. Its genus-four curve \(Y\) has equations
\[
 z^3=x,\qquad w^3=(x-1)/(x+1),\qquad w=y/(z(x+1)).
\]
The two quotients with coordinates \(z^a w(x+1)\), \(a=1,2\), are
\[
 B_a:\quad u^3=x^a(x-1)(x+1)^2,\qquad g(B_a)=2 .
\]
Their pulled-back differential spaces have zero intersection. Over the
algebraic closure a differential in both is fixed by two distinct
order-three subgroups of the deck group \(\mu_3^2\), hence by the
whole group, and would descend to the line. Descent of regularity
follows from the local order formula \(e(b+1)-1\) at a point of
ramification index \(e\). The dimensions add to four, so the two
pushforwards give an isogeny \(J_Y\to J_{B_1}\times J_{B_2}\)
over \(\mathbb Q\).

All three cubic equations for \(E_*,B_1,B_2\) have good reduction
at 13, since their branch sections remain distinct and the
ramification is tame. The finite abscissas with nonzero cube value
in \(\mathbb F_{13}\) are respectively
\[
 \{4,10\},\quad \{2,3,4,5,6,8\},\quad \{5,7,8,9,10,11\}.
\]
This uses \(v^4=1\) for a nonzero cube \(v\). Including the three
or four ramified points gives counts \(9,22,22\) and Frobenius
traces \(5,-8,-8\). A nonzero homomorphism from either Jacobian
to \(E_*\) would give a quotient of its rational Tate module with
trace 5, leaving two eigenvalues of trace \(-13\). This contradicts
the Weil bound \(13>2\sqrt{13}\) for that sum
\cite{MilneStrict}. Thus \(\operatorname{Hom}_{\mathbb Q}(J_Y,E_*)=0\).

Finally both towers \(D/C_*\) and \(\widetilde D/Y\) have the form
\(s^n=p x\). On \(Y\) the orders of \(x\) above zero and infinity
are still \(3,-3\). The two towers with the factor \(p\) omitted
have good reduction at \(p\). Indeed the original cubic branch
sections are disjoint modulo \(p\), the unramified cubic step is
locally a cube root of a unit after removing a cube, and in the
last step the disjoint zero and pole sections have orders prime to
\(n\). After an \'etale unit extraction, the normalization of the last
step at such a section has a parameter \(b\) with the old parameter
\(b^n\), by coprimality. Off these sections the step is \'etale.
This also explains good reduction in the trace computation.

Over the maximal unramified extension of \(\mathbb Q_p\) all
\(n\)-th roots of unity are present, and \(X^n-p\) is Eisenstein.
Identifying the twisted and untwisted curves by dividing \(s\)
by \(p^{1/n}\), inertia acts on the twisted three-adic Tate module,
and on three-torsion, through the full deck group. Indeed inertia
acts trivially on the untwisted groups by good reduction
\cite{MilneStrict}, and the ratios of the conjugates of \(p^{1/n}\)
give every deck transformation. For either quotient map \(f\),
\[
 f^* f_*=\sum_{\gamma\in\mu_n}\gamma_*,\qquad
 f_* f^*=[n].
\]
Since \(3\nmid n\), an invariant three-torsion point is the pullback
of \(n^{-1} f_*\) of that point, rational when the point is rational.
This proves the first assertion for \(D\). On the rational three-adic
Tate module of \(E_*\) inertia is trivial. Any rational homomorphism
from \(J_{\widetilde D}\) to \(E_*\) therefore agrees there with its
composition with \(f^* f_*/n\). The composition with \(f^*\) vanishes
by the result for \(Y\), and faithfulness on Tate modules gives the
second assertion. This proves \eqref{eq:strictfacts} and the theorem.
\end{proof}

The case \(n=1\) is hyperelliptic. The higher-genus examples have a
degree-three function \(s\), with cubic ramification over the simple
zeros of \(s^n-p\). The lower bound concerns the cubic rule alone.
A change of exclusion theorem or the use of independent information
about global lifts changes the minimization problem.

\begin{corollary}[Strictness on hyperelliptic curves]\label{cor:strictH}
For every \(n\ge1\) and every prime \(p\ge5\)
not dividing \(n\), the smooth projective model
\[
 H_{n,p}:\quad V^2=h^{6n}+6p^3 h^{3n}+p^6
\]
has genus \(3n-1\). Two maps are necessary and sufficient for a
direct cubic certificate, with the same convention as in
Theorem~\ref{thm:strict}. Writing \(\infty_\pm\) for the two points
where \(V/h^{3n}\) takes the limiting values \(\pm1\), one has
\[
 H_{n,p}(\mathbb Q)=
 \{(0,p^3),(0,-p^3),\infty_+,\infty_-\}.
\]
\end{corollary}
\begin{proof}
Use the degree-two function \(W=y/(x+1)\) on \(C_*\). Its equation is
\[
 W^3=\frac{x(x-1)}{x+1},\qquad
 x^2-(1+W^3)x-W^3=0,\qquad (2x-1-W^3)^2=W^6+6W^3+1 .
\]
Thus the zeros of \(W\) are the two distinct rational points above
\(x=0,1\), and its poles are the two above \(x=-1,\infty\), all
simple by the divisors of \(x,x-1,x+1\). Put \(h^n=pW\) and
\(V=p^3(2x-1-W^3)\). This gives the displayed model, with inverse
\(2p^3x=p^3+h^{3n}+V\). The two roots of
\(T^2+6p^3T+p^6\) are distinct and nonzero, and taking \(3n\)-th
roots gives \(6n\) simple branch points. The genus is therefore
\(3n-1\). All four marked points of \(C_*\) lift uniquely to
rational points by total ramification. Pulling back the two tests
already proved gives the claimed list.

We prove minimality for a slightly more general twist. In the equation and the displayed point list replace \(p\) throughout by \(a\in\mathbb Q^\times\), subject to
\begin{equation}\label{eq:jointtwist}
        \gcd\big(n,\ v_\ell(a)\ :\ \ell\ge5\ {\rm prime},\ \ell\nmid n\big)=1 .
\end{equation}
Only nonzero valuations matter. For \(n=1\) the condition is automatic. The preceding construction with \(h^n=aW\) and \(V=a^3(2x-1-W^3)\) is unchanged. Denote this curve by \(H\), its untwisted form by \(H_0\), and its pullback to \(Y\) of Theorem~\ref{thm:strict} by \(\widetilde H\). Since \(Y\to C_*\) is \'etale, the divisor of \(W\) on \(Y\) again has simple zeros and poles. Both towers are geometrically connected by total ramification. At each prime in \eqref{eq:jointtwist} the untwisted towers have good reduction. The discriminant of \(T^2+6T+1\) is \(32\), the four sections are distinct, and the cubic step is \'etale after removing cubes of parameters. The last step just takes an \(n\)-th root of a parameter or its reciprocal up to a unit at these sections. It is \'etale elsewhere.

\emph{The elliptic obstruction.}
Over \(L=\mathbb Q_\ell^{\rm nr}\) all \(n\)-th roots of unity and all \(n\)-th roots of units exist. An \(n\)-th root \(\alpha\) of \(a\) generates an extension of degree \(n/\gcd(n,v_\ell(a))\). Indeed its valuation has this denominator, and raising it to that denominator gives an element of \(L\) by the unit assertion. Thus comparison by \(h_0=h/\alpha\) identifies inertia with a subgroup of that order in the deck group on the rational three-adic Tate module, in the sense that its action factors through the action of this subgroup. These subgroups generate the whole deck group by \eqref{eq:jointtwist}. Any rational homomorphism \(J_{\widetilde H}\to E_*\) is invariant under each subgroup on Tate modules, since \(E_*\) has good reduction. Averaging over the full group and using \(\operatorname{Hom}_{\mathbb Q}(J_Y,E_*)=0\) as in Theorem~\ref{thm:strict} gives
\[
                \operatorname{Hom}_{\mathbb Q}(J_{\widetilde H},E_*)=0 .
\]
Here division by \(n\) takes place in \(\mathbb Q_3\). The same averaging need not work on three-torsion.

\emph{Descent of a universally successful character.}
If one projection \(t\) sufficed, the normalized \'etale \(\mu_3\)-torsor \(P\) defined by \(Z^3=f=t(1-t)\) on \(H\) would have \(\lambda_{q,[f]}=0\) everywhere for every finite \(q\). This follows as in the singleton argument above, using continuity at marks. In particular its fibres at all four rational ramification points are split over \(L\). Indeed the valuation of their Kummer class is a multiple of three, and units in \(L\) are cubes.

We claim that the deck action on \(H\) lifts to a \(\mu_3\)-equivariant action on \(P\) fixing every geometric point above these four points. For a prime as above transport \(P\) geometrically to \(H_0\). Its geometric class corresponds to a point of \(J_{H_0}[3]\) by the divided divisor, since geometric constants are cubes. This point is defined over \(L\) by good reduction. A rational base point gives a divisor representative \(D\) over \(L\), and \(3D=\operatorname{div}f_0\) for an \(L\)-rational function. For instance, add a large multiple of the base point to the class, take a section over \(L\), then subtract the multiple. Rescale \(f_0\) to make the torsor \(P_0\) given by \(Z_0^3=f_0\) split above the first marked section.

In fact it splits at every marked section. On the smooth proper model of \(H_0\) with geometrically integral special fibre \(F\), one has
\(\operatorname{div} f_0=3\overline D+bF\).
All these data can be taken over a finite unramified extension before passing to \(L\). At a section, with \(r\) a local equation for \(\overline D\) on the regular model, write \(f_0=r^3\ell^b u\) with \(u\) a unit. The fibre is computed after removing \(r^3\), even if the section meets that divisor. The first section gives \(3\mid b\), and hence every section splits over \(L\).

Choose an equivariant geometric isomorphism \(i:P\to P_0\) covering \(h_0=h/\alpha\), possible since the divided divisor classes agree. For \(\sigma\) in inertia,
\(i^{-1}\circ{}^\sigma i\) lifts multiplication by \(\alpha/\sigma(\alpha)\) on \(h\). It fixes the four fibres pointwise, since the marked sections correspond independently of \(\alpha\) and the points in both sets of fibres are defined over \(L\). Such a lift is unique even for a disconnected torsor. Two lifts differ by a section of \(\mu_3\) on the geometrically connected base \(H\), hence by a constant translation, which must be trivial if it fixes one fibre. The lifts are algebraic over \(\overline{\mathbb Q}\). Indeed over the generic point a lift amounts to taking a cube root of the ratio of the two defining functions after applying the deck transformation. Existence over an algebraically closed extension implies existence over \(\overline{\mathbb Q}\) by the divided divisor and Riemann--Roch, with only a constant cube root left to choose. The fixing condition selects the same lift.

As the subgroups generate \(\mu_n\), composition and uniqueness give the full group action, compatible with Galois by the same uniqueness. Its quotient is an \'etale \(\mu_3\)-torsor on \(C_*\) with pullback \(P\). Away from the branch points this is ordinary descent along the free deck action. At a branch point each of the three points has stabilizer of order \(n\), so \(P\to P/\mu_n\) has ramification index \(n\) there. Multiplicativity leaves index one for the quotient over \(C_*\). The induced map to its pullback is an isomorphism on every geometric fibre. In particular the fibres at the four rational points are preserved over \(\mathbb Q\).

\emph{Conclusion.}
The three-torsion computation on \(C_*\) now writes the descended class as \(c x^i(x-1)^j\) modulo cubes. Pulling it back to \(H\) and evaluating near the rational point above \(x=0\) forces \(3\mid v_q(c)\) for every \(q\), exactly as above. Near the rational point over \(x=-1\) the dyadic evaluation forces \(3\mid j\). Thus \(f\) becomes a cube on \(\widetilde H\), giving a forbidden nonconstant map to \(E_*\). For \(a=p\) the condition \eqref{eq:jointtwist} holds by \(v_p(a)=1\). This proves the minimum without a coprimality restriction at three.
\end{proof}
This also proves Theorem~\ref{main:minimum}.

\subsection{A genus bound for the equality part and the exact minimum}
The local list of Lemma~\ref{lem:active} can be large when many primes are bad. The realized part admits a bound independent of this set. We continue over \(\mathbb Q\).

\begin{proposition}[Size of the realized list]\label{prop:realcount}
Put \(T_m=\operatorname{Jac}(C)[m](\mathbb Q)\), \(\delta_m=\gcd(2,m)\) and
\(B_m=\delta_m(1+(g-1)\#T_m)\).
For a fixed ordering of an equality signature of level \(m\), the total number of classes realized as \([R(t)]\) with \(m\mid\operatorname{div}R(t)\) is at most \(B_m\), even before the local test. Moreover
\[
  \#T_m\le(m\delta_m)^g .
\]
In the extended test an exact minimum for the number of projections can be computed using a list of length at most
\[
       \#\mathcal M(C)/6+B_3+B_4+B_6.
\]
The same holds for the original tests, retaining only the enabled equality signatures. In the purely cubic test one can use at most
\(1+(g-1)3^g\) candidates in total. These bounds concern the number of maps and impose no bound on their individual degrees.
\end{proposition}
\begin{proof}
The Weil pairing of two rational torsion points has order dividing \(\delta_m\). Hence \(\delta_m T_m\subset T_m^\perp\). The pairing is perfect, so
\(\#T_m\,\#T_m^\perp=m^{2g}\) and
\(\#(\delta_m T_m)\ge\#T_m/\delta_m^{2g}\), as asserted.

Fix a class \([D]\in T_m\) admitting a representative with \(\operatorname{div}f=mD\). All classes above it have representatives \(cf\), \(c\in\mathbb Q^\times\). Write \(K=\mathbb Q(\mu_m)\), \(E=E_{\mathbf d}\). Choose one \(c\) per distinct image in \(K^\times/K^{\times m}\) among realized classes. With \(\alpha_c^m=c\), the isomorphism \(Y_f\to Y_{cf}\) over the algebraic closure given by \(Z\mapsto\alpha_c Z\) transports the homomorphism of Theorem~\ref{thm:realize} to a nonzero \(\phi_c:A_f\to E\). For \(\sigma\in\operatorname{Gal}(\overline{\mathbb Q}/K)\) it satisfies
\[
       {}^\sigma\phi_c=\gamma_{\sigma(\alpha_c)/\alpha_c}\circ\phi_c ,
       \qquad \gamma_\xi(T,W)=(T,\xi W).
\]
The characters are distinct, since equality would make the ratio of the two chosen roots \(K\)-rational.

We detail the linear independence argument. The algebra \(\operatorname{End}^0(E_{\overline{\mathbb Q}})\) of rational endomorphisms is \(K\) via this action. Indeed over \(\mathbb C\) the endomorphisms act by complex scalars preserving a period lattice. After tensoring with \(\mathbb Q\), evaluation at a nonzero period embeds this algebra into the two-dimensional rational period space. Its subalgebra generated by a primitive \(\gamma_\xi\) already has dimension two. These generators are defined over \(K\). Thus Galois over \(K\) acts linearly over this field on the rational homomorphism space by conjugation. In a shortest nontrivial relation between the \(\phi_c\), apply an element distinguishing two characters and subtract the multiple given by the first character. This gives a shorter relation, a contradiction.

For any finite selection of \(r\) such maps the product \(A_f\to E^r\) is surjective. Otherwise by isogeny decomposition \cite{MilneStrict} a nonzero homomorphism \(E^r\to E\) kills its image. Indeed project up to isogeny onto a positive-dimensional complement, include it in \(E^r\), and use a nonzero coordinate. This would be a relation over \(K\). The pullbacks of a nonzero invariant differential on \(E\) are therefore independent in characteristic zero. By equivariance they lie in the same primitive character space on \(Y_f\). Here invariant differentials on the product of Jacobians identify with regular differentials on the disjoint union, and pushforward on Jacobians induces pullback on forms. The character is primitive since an origin-preserving automorphism acting trivially on differentials is the identity, as seen on the complex torus.

Write \(\pi:Y_f\to C\). The \(i\)-th eigensheaf of \(\pi_*\mathcal O_{Y_f}\) consists of \(uZ^i\) with \(\operatorname{div}(u)+iD\ge0\) locally, hence is \(\mathcal O_C(iD)\). Since \(\pi\) is \'etale, tensoring by the canonical bundle gives the corresponding differential sheaf. For \(\gcd(i,m)=1\), Riemann--Roch gives dimension \(g\) if \([D]=0\) and \(g-1\) otherwise. Indeed a degree-zero line bundle has a nonzero section only when trivial. This bounds \(r\), including for disconnected \(Y_f\).

Finally the kernel of the restriction of constant classes to \(K\) has order at most \(\delta_m\). For \(c=\alpha^m\) with \(\alpha\in K^\times\) its class maps injectively to \(\mu_m/\mu_m^2\) by \(\overline\alpha/\alpha\), where the bar is complex conjugation. Changing the root modifies the ratio by a square. A square ratio allows a root fixed by conjugation, hence in \(\mathbb Q\) since \(K\) is imaginary quadratic. Summing over \([D]\) proves the bound.

The six permutations of the marks act freely on nonconstant maps and permute the three contacts, since they permute primitive signed triples up to overall sign. Thus one ordering of each equality signature and one representative of each hyperbolic orbit suffice. Outside \(\mathcal M(C)\) any successful projection has its unique ordered equality signature fixed by its geometric minima. After permuting the marks, a single representative of its class succeeds on \emph{every} tuple on which that projection succeeds, by the necessity proof of Theorem~\ref{main:complete}. Replacement therefore never increases the number needed. Every candidate on the list is itself a projection. Minimizing cardinality by checking all subcollections on the common patterns proves exactness in both directions, with failure recorded if no subcollection works. For the purely cubic rule, the character test applies to every successful projection regardless of the geometric minima, so the hyperbolic part can be omitted altogether.
\end{proof}

\subsection{A four-map minimum and descent from a single marked fibre}
\label{sec:fourmaps}
The two-map example distinguished two local possibilities at one prime. Two independently chosen places can force four maps. To exclude every shortcut we shall descend any rational unramified character, even if it succeeds on only one tuple. In this argument a branch point fixed by the entire geometric deck group replaces the splitting assumption at all four fibres. The price is a small computation of rational torsion on the base.

\begin{theorem}[Four maps are necessary and sufficient]\label{thm:fourmaps}
Let \(n\ge1\) and \(a\in\mathbb Q^\times\) satisfy \eqref{eq:jointtwist}. Let \(H\) be the smooth projective curve
\[
           V^2=h^{6n}-10a^3 h^{3n}+a^6.
\]
Then \(g(H)=3n-1\), and with the convention of Theorem~\ref{thm:strict},
\[
 \begin{aligned}
 H(\mathbb Q)&=\{(0,a^3),(0,-a^3),\infty_+,\infty_-\},\\
 \min\{\#I:I\text{ gives a complete direct cubic certificate on }H\}&=4.
 \end{aligned}
\]
In particular \(a\) may be any prime \(p\ge5\) not dividing \(n\).
\end{theorem}

\begin{proof}
\emph{The four projections.}
Use the genus-two base \(B\), with the following equivalent function field presentations:
\[
 y^3=F(x)=x(x-1)(x-3)^2,\qquad
 W=\frac{y}{x-3},\qquad W^3=\frac{x(x-1)}{x-3}.
\]
The four branch points \(P_0,P_1,P_3,P_\infty\) over \(0,1,3,\infty\) are totally ramified and rational. The function \(W\) has orders \(1,1,-1,-1\) there. Adjoining \(h^n=aW\) gives a geometrically connected cover by the simple zero of \(W\). The quadratic equation for \(x\) is
\(x^2-(1+W^3)x+3W^3=0\).
Its discriminant \(W^6-10W^3+1\) yields the asserted model with \(V=a^3(2x-1-W^3)\). Its polynomial has \(6n\) simple roots since \(T^2-10T+1\) has distinct nonzero roots. Thus the genus is \(3n-1\). Each of the four marked points has a single rational lift by total ramification.

Use the four functions
\[
 x,\qquad \frac{-2x}{x-3},\qquad \frac{x}{3},\qquad \frac{x-1}{2}.
\]
Each has geometric multiplicities divisible by three over \(0,1,\infty\). Modulo cubes the classes \(t(1-t)\) are respectively
\[
 x(x-1),\qquad 6x^2(x-1)^2,\qquad 3x^2(x-1),\qquad 2x(x-1)^2.
\]
Indeed \([x-3]=[x(x-1)]\) in the cube quotient by the equation for \(W\), and signs are cubes.

For a local point off the marked fibres let \(u,v,w\) be the respective valuations of \(x,x-1,x-3\) modulo three. Then \(u+v=w\). At a pole all three valuations are equal, hence vanish modulo three. For integral \(x\) outside the primes \(2,3\), at most one valuation can be positive, giving the same conclusion. At two the only colliding pair is \(1,3\). When both corresponding valuations are positive, their minimum is one, and \(u=0\) implies \(v=w=1\) modulo three. At three the analogous pair is \(0,3\), with \(v=0\) and \(u=w=1\) in the collision. Thus all tuples are distinguished for these tests by
\[
 (u_3,v_2)\in\{0,1\}^2.
\]
All four tuples occur on \(H\). Near the lift of \(P_\infty\) both residues vanish, near the lift of \(P_0\) at three we have \(u_3=1\), and near the lift of \(P_1\) at two we have \(v_2=1\). The choices at the two primes are independent. The four displayed projections pass respectively on
\((0,0),(1,1),(1,0),(0,1)\).
Fermat for cubes excludes rational points outside the four marked fibres, proving the point assertion and the upper bound.

\emph{Torsion on the base.}
The classes \(P_0-P_\infty,P_1-P_\infty\) generate \(J_B[3](\mathbb Q)\). Indeed the eigenfunction argument in Theorem~\ref{thm:strict} applies to \(x^i(x-1)^j\), now comparing the order at \(3\) first. This gives two independent classes, and the Weil pairing bounds the rational dimension by two. The only relation modulo three among the three finite branch differences is generated by \((1,1,-1)\), by the divisor of \(W\).

There is no rational point of order nine on \(J_B\). The model \(Z^2=W^6-10W^3+1\) has good reduction at five. Its point counts over \(\mathbb F_5,\mathbb F_{25}\) are \(6,46\). For the first count use the quadratic character of \(W^6+1\) and the two points at infinity. For the second, the image of sixth powers on \(\mathbb F_{25}^\times\) is the group of order four, namely \(\mathbb F_5^\times\). Each image has six preimages. Every nonzero element of \(\mathbb F_5\) is a square in \(\mathbb F_{25}\), giving \(2+2+6(1+3\cdot2)=46\). The rational effective divisors of degree two over \(\mathbb F_5\) number \((6^2+46)/2\). Each degree-two class contains one such divisor except the canonical class, which contains six by Riemann--Roch. Translating by \(2P_\infty\) identifies the degree-two Picard variety with the Jacobian. Hence
\[
             \#J_B(\mathbb F_5)=(6^2+46)/2-5=36 .
\]
Prime-to-five torsion injects at this place \cite{MilneStrict}, and the two independent classes already use the entire three-part.

\emph{Descent of arbitrary unramified cubic characters.}
Write \(\pi:H\to B\) for the map above. We claim that every \(f\in\mathbb Q(H)^\times\) with \(3\mid\operatorname{div} f\) satisfies
\begin{equation}\label{eq:fourchar}
             [f]=[c x^i(x-1)^j],\qquad c\in\mathbb Q^\times,\quad i,j\in\mathbb Z/3 .
\end{equation}
Consider the normalized \'etale torsor \(P\to H\) defined by \(Z^3=f\). The geometric class of \(P\) is given by its divided divisor in \(J_H[3]\). It is invariant under the whole deck group of \(\pi\). Indeed, for each prime in \eqref{eq:jointtwist} the untwisted curve has good reduction, since \(T^2-10T+1\) has discriminant \(96\) and \(\ell\nmid 3n\). Comparing by \(h\mapsto h/a^{1/n}\) identifies the inertia action on three-torsion with the deck action of a subgroup of order \(n/\gcd(n,v_\ell(a))\), as in Corollary~\ref{cor:strictH}. These subgroups generate the deck group. The class is rational and is thus fixed by each.

Over the algebraic closure each deck transformation therefore lifts to a \(\mu_3\)-equivariant automorphism of \(P\). Indeed the ratio of the transformed function to \(f\) has principal divided divisor and its residual constant is a cube there. There is exactly one lift fixing the entire geometric fibre over the lift of \(P_\infty\): the possible lifts differ by a constant translation in \(\mu_3\), and the point downstairs is fixed. These lifts compose and are Galois compatible by uniqueness. The quotient now gives a rational \(\mu_3\)-torsor over the complement of the four marked points of \(B\). It is also unramified at \(P_\infty\), since each point over that mark has stabilizer of order \(n\). No splitting condition at another mark has been used.

Write its generic equation as \(Z_0^3=f_0\), \(f_0\in\mathbb Q(B)^\times\), so that \([f]=[\pi^* f_0]\). All valuations of \(f_0\) are divisible by three except possibly at \(P_0,P_1,P_3\). Thus
\[
 \operatorname{div}(f_0)=3D+\sum_{b=0,1,3} m_b(P_b-P_\infty),
 \qquad D\in\operatorname{Div}^0(B)(\mathbb Q).
\]
Here \(m_b\) can be taken to be the orders at \(P_b\), as their sum is divisible by three. The class \(3[D]\) is killed by three. Absence of rational nine-torsion forces \(3[D]=0\), so \((m_0,m_1,m_3)\) is a multiple of \((1,1,-1)\) modulo three. Its coordinate sum is zero modulo three, whereas \(1+1-1=1\). All three orders are therefore divisible by three. Applying the base three-torsion calculation to \(\operatorname{div}(f_0)/3\) proves \eqref{eq:fourchar}.

\emph{Excluding every projection that can cover two choices.}
For a projection satisfying the geometric conditions, apply \eqref{eq:fourchar} to \(f=t(1-t)\). If both \(i,j\) are nonzero, the valuation of \(c\) at three determines at most one value of \(u_3\), and that at two determines at most one value of \(v_2\). If at least one index is zero, any class that passes somewhere is, up to inversion, one of
\[
                  1,\quad x,\quad 9x,\quad x-1,\quad 4(x-1).
\]
Indeed every prime outside \(2,3\) contributes zero to the valuations of both coordinate functions modulo three. When \(j=0\) and \(i=1\), the constant has only a possible three-part of exponent \(0\) or \(-1\) modulo three. The other case gives only a two-part with the same possible exponents. Inversion does not change the field obtained by extracting a cube root.

For each nonconstant entry \(b\) of this list let \(Y_b/B\) be obtained by adjoining a cube root of \(b\). This is geometrically connected by independence of the branch differences. It is \'etale of degree three, hence has genus four. There is an isogeny over \(\mathbb Q\)
\[
                 J_{Y_b}\longrightarrow J_B\times J_{B_b},
                 \qquad B_b:\ z^3=F(x)b .
\]
Indeed \(B_b\) has four totally ramified branch points, including infinity since \(\deg(Fb)=5\). It has genus two. The two quotient differential spaces intersect trivially, since their distinct order-three subgroups generate the full geometric group \(\mu_3^2\) over the line, as in Theorem~\ref{thm:strict}. The dimensions add to four.

At \(97\) all these curves and \(E_*\) have good reduction. The branch sections stay disjoint and the coefficients are units. Here are the counts and traces:
\[
\begin{array}{c|rrrrrr}
 &E_*&B&B_x&B_{9x}& B_{x-1}&B_{4(x-1)}\\ \hline
 \#(\mathbb F_{97})&117&88&97&97&88&88\\
 \text{trace}&-19&10&1&1&10&10
\end{array}
\]
For each right hand side \(G\), add one point at infinity, one for each distinct zero, and three for each \(u\) with \(G(u)^{32}=1\) modulo \(97\). The last counts of abscissas are respectively \(38,28,31,31,28,28\), reproduced by \texttt{four\_maps.py}. An elliptic quotient isogenous to \(E_*\) would leave two eigenvalues with sum \(29\) or \(20\), impossible since \(20>2\sqrt{97}\). Thus neither \(J_B\) nor any \(J_{Y_b}\) admits a nonzero rational homomorphism to \(E_*\).

The same vanishing holds after pullback along \(h^n=aW\). Indeed \(W\) still has simple zeros and poles on every \(Y_b\), so each pullback is connected. At primes in \eqref{eq:jointtwist} the untwisted models have good reduction: the cubic steps are \'etale after removing cubes of local parameters since their only constants have support at two and three, and the \(n\)-th roots at the marked sections are tame roots of parameters up to units. Consequently every rational homomorphism to \(E_*\) is invariant on rational three-adic Tate modules under the full deck group, by the same inertia calculation as for \(H\). The norm identity \( \pi^*\pi_*=\sum_\gamma\gamma_*\), now for the relevant pullback, shows that such a homomorphism factors up to isogeny through the base Jacobian, where it vanishes. Finally, if \(t\) existed for an entry of the list, extracting the corresponding cube root would give a nonconstant map to \(E_*\) by \(w^3=t(1-t)\), already over \(H\) in the trivial case. This contradiction shows that each competitor covers at most one of the four choices, and proves the minimum.
\end{proof}

\subsection{A three-map minimum on trigonal curves}\label{sec:threemaps}
An alternative four-map example has all four choices at the same prime. A local restriction on a further cover removes exactly one of the four possibilities.

\begin{theorem}[Three maps are necessary and sufficient]\label{thm:threemaps}
Let \(n\equiv2\pmod4\), \(3\nmid n\), \(n>0\), and let \(p\equiv1\pmod8\) be prime with \(p\nmid n\). Take the smooth projective models
\[
 B':\quad y^3=F'(x)=4x(x-1)^2(x-2),\qquad
 D':\quad y^3=F'(x),\quad s^n=p x/(x-2).
\]
Here \(F'\) denotes a new polynomial. The minimum numbers of maps for the direct cubic rule are
\[
 \begin{array}{c|ccc}
 &\text{genus}&\#\text{rational points}&\text{minimum}\\ \hline
 B'&2&4&4\\
 D'&2n&2&3 .
 \end{array}
\]
The four points on \(B'\) lie above \(0,1,2,\infty\) and the two on \(D'\) above \(0,2\).
\end{theorem}
\begin{proof}
All four marks are totally ramified and rational on \(B'\). The orders of \(x/(x-2)\) at its zero and pole on \(B'\) are \(3,-3\), prime to \(n\). This gives geometric connectedness and total ramification at precisely these two points in \(D'\to B'\). Riemann--Hurwitz gives the two genera. Solving for \(x=2s^n/(s^n-p)\) yields a degree-three function \(s\), since the degree of \(D'\) over the \(x\)-line is \(3n\).

Write \(u,v,w\) for the valuations of \(x,x-1,x-2\) modulo three. They all vanish at odd primes, as the marked sections remain distinct and the sum of the three finite multiplicities is four. At two,
\(u-v+w=1\bmod 3\).
If the valuation of \(x\) is negative, all three residues are one. If \(x\) is a unit then \(u=w=0\), \(v=2\), so \(x\equiv1\pmod4\). If \(x\) is even then \(v=0\) and the smaller of the actual valuations of \(x,x-2\) equals one. Thus the possible \((u,w)\) are
\[
             (1,1),\quad(0,0),\quad(0,1),\quad(1,0).
\]
They occur near \(\infty,1,0,2\) respectively. Since \([x-1]=[4x(x-2)]\) modulo cubes, the maps
\[
                 x/2,\qquad -x/(x-2),\qquad x,\qquad x-1
\]
have respective classes \(t(1-t)\) represented by
\(2x(x-2),\ x^2(x-2)^2,\ 4x^2(x-2),\ 4x(x-2)^2\).
Each passes on exactly the corresponding pair in the display, and the geometric divisibilities follow from total ramification of the marked fibres.

The pair \((0,0)\) disappears on \(D'\). Indeed \(x\equiv1\bmod 4\) gives \(x/(x-2)\equiv-1\bmod8\), whereas an even power of a dyadic unit is \(1\bmod8\). The two totally ramified points lift rationally. Above \(\infty\) there is a dyadic point because \(p\) is a dyadic square and the odd power \(n/2\) is bijective on dyadic units. Thus the other three pairs persist. Fermat for cubes excludes every rational point outside the four fibres. Above \(1,\infty\) one needs \(s^n=-p,p\) respectively, both impossible over \(\mathbb Q\) by valuation at \(p\).

To exclude arbitrary shortcuts, the torsion on \(B'\) is generated by the divided divisors of \(x,x-2\), by the eigenfunction argument comparing the order at \(1\) first and the same Weil pairing bound. On \(D'\) no new rational three-torsion appears. At \(p\), inertia acts through the full deck group on three-torsion by comparison with the good model \(s_0^n=x/(x-2)\). The branch sections remain disjoint and the orders \(3,-3\) are prime to \(n\). The norm identity of Theorem~\ref{thm:strict} and \(3\nmid n\) give the assertion. Since both curves have rational points, the only possible classes of characters passing anywhere are thus
\[
                      f=2^c x^i(x-2)^j,\qquad c,i,j\in\mathbb Z/3 ,
\]
modulo cubes. The condition at two is \(iu+jw+c=0\). Testing the four pairs shows that the classes passing on at least two of them are, up to inversion,
\[
   1,\quad x,\quad4x,\quad x-2,\quad4(x-2),\quad
   4x(x-2),\quad x(x-2)^2 .
\]
The list is an upper bound also for the three remaining pairs on \(D'\).

For each nonconstant \(f\) in the list, the geometrically connected cubic torsor over \(B'\) has genus four. Its Jacobian is isogenous over \(\mathbb Q\) to the product of \(J_{B'}\) with the Jacobians of the positive-genus quotients
\[
                z^3=f(F')^k,\qquad k=0,1,2 .
\]
Indeed, together with \(B'\) these are the four order-three subgroup quotients over the line. Over the algebraic closure the commuting group actions on differentials diagonalize simultaneously. A nontrivial character belongs to the invariant space of its unique order-three kernel, and the trivial character does not occur since the full quotient is the line. This proves the isogeny by pushforward. At \(97\), the traces for \(E_*\) and \(B'\) are respectively \(-19,28\). For the six remaining characters the quotient data are as follows.
\[
\begin{array}{c|c|c|c}
 f & k\ \text{with positive genus} & \text{genus per quotient}&
      \text{trace per quotient}\\ \hline
 x,\,4x,\,x-2,\,4(x-2)&1&2&1\\
 4x(x-2)&0,1&1&5\\
 x(x-2)^2&1,2&1&5
\end{array}
\]
For the calculation, reduce the exponents of each factor \(x,x-1,x-2\) modulo three. The genus is two less than the number of nonzero exponents including infinity. For a leading constant \(c_0\), an unramified infinity contributes three points if \(c_0^{32}=1\bmod97\) and zero otherwise. A ramified infinity contributes one. Counting finite points as above gives the table, also verified in \texttt{three\_maps.py}. An elliptic quotient isogenous to \(E_*\) is ruled out by the distinct elliptic traces and by \(20>2\sqrt{97}\) for the genus-two quotients. The same holds after adjoining \(s\) by the inertia and averaging argument of Theorem~\ref{thm:fourmaps}. Here the auxiliary cubic steps are \'etale over \(B'\) at \(p\), with constants supported at two, and the last orders \(3,-3\) remain prime to \(n\). Thus none of the listed characters can occur as the class of \(t(1-t)\). Every competitor covers at most one pair, proving both minima.
\end{proof}

\section{Diagonalizable covers of the three-point line}\label{sec:kum}
Here the branch orders alone rule out all ten exceptional identities.
More precisely, the only part of the full arithmetic input that will
be needed is rational Catalan for distinct primes at least five.
The relation with the abelianization of triangle groups is classical,
as in the covering construction of \cite[Section 3]{DG}. We include the descent, the computation at the
branch points and the obstruction to extracting such a quotient.

\subsection{The three local orders}
For integers \(n_i\ge2\), \(a_i,b_i\in\mathbb Z\), and
\(d_i\in\mathbb Q^\times\), consider the smooth projective normalization
of the cover of the \(t\)-line given off \(0,1,\infty\) by
\begin{equation}\label{eq:kumdiag}
             y_i^{n_i}=d_i t^{a_i}(1-t)^{b_i}\quad(1\le i\le s).
\end{equation}
Write \(G=\bigoplus_i\mathbb Z/n_i\mathbb Z\), \(N=|G|\), and let
\(\mathbf a,\mathbf b,\mathbf c\) be the columns with entries
\(a_i,b_i,-a_i-b_i\) in \(G\). Assume \(\mathbf a,\mathbf b\)
generate \(G\). Denote the curve by \(Y\). Let \(e_0,e_1,e_\infty\)
be the respective orders of these columns. A signed cover means
\(d_i=\pm1\) for every \(i\), after rational rescaling of the \(y_i\).

Over \(\mathbb C\) a fibre off the three marks is a torsor for \(G\),
using the standard roots of unity. Positive loops about zero and one
translate by \(\mathbf a,\mathbf b\), by continuation of the radicals.
This proves geometric connectedness, and indeed proves that our
generation condition is necessary. A loop around infinity translates
by \(\mathbf c\). Thus the ramification index is constant over each
mark and equals the corresponding order. Riemann--Hurwitz gives
\[
 2g(Y)-2=N\left(1-\frac1{e_0}-\frac1{e_1}-\frac1{e_\infty}\right).
\]
Call the orders hyperbolic when \(g(Y)\ge2\).
The sum of the three columns is zero, so each order divides
the least common multiple of the other two. Equivalently, the highest
power of each prime occurring in the orders occurs at least twice.
In fact an integer killing any two columns kills the third.
Conversely, the repeated maximum criterion implies each lcm
divisibility by comparing valuations. Also
\(\operatorname{lcm}(e_0,e_1,e_\infty)\) is the exponent of \(G\),
since the columns generate \(G\), so its prime divisors are
precisely those of \(N\). For the genus calculation there are
\(N/e_j\) points of ramification index \(e_j\) over each mark.
Their total contribution \(\sum_j N(1-1/e_j)\), added to
\(-2N\), gives the displayed formula.

For \(t=A/C\), \(1-t=B/C\) in lowest terms with \(C>0\), the
integers \(A,B,C\) are pairwise coprime. For a signed cover and
\(ABC\ne0\) the exact finite-place conditions are
\begin{equation}\label{eq:kumint}
 |A|=U^{e_0},\quad |B|=V^{e_1},\quad C=W^{e_\infty},
 \qquad U,V,W\in\mathbb Z_{>0}.
\end{equation}
Indeed, for a prime dividing \(A\), the valuation column is
\(v_\ell(A)\mathbf a\). Its vanishing in \(G\) means
\(e_0\mid v_\ell(A)\). The same argument uses \(\mathbf b,\mathbf c\)
at divisors of \(B,C\). Conversely these conditions give all necessary
valuation divisibilities. It remains to require positivity of each
right hand side with even \(n_i\). Unique factorization then gives
rational radicals, with two independent choices of sign for each
even exponent and one root for each odd exponent.

\subsection{Removal of every interior fibre}
Write \((\mathrm{RC})\) for the assertion that
\(x^p+y^q=1\) has no solution in \((\mathbb Q^\times)^2\)
for distinct primes \(p,q\ge5\). This is a subcase of \cite[Theorem 9.1]{OAI}. It also follows from (B) alone.
Indeed write \(x=a/b,\ y=c/d\) in lowest terms with \(b,d>0\).
The reduced denominator of \(1-a^p/b^p\) equals \(b^p\), so
\(b^p=d^q\). Each prime valuation of this integer is divisible
by both \(p\) and \(q\), hence \(b^p=d^q=h^{pq}\).
The resulting equation \(a^p+c^q=h^{pq}\) has pairwise coprime
terms since \(a,c\) are both prime to \(h\) and a common divisor
would divide \(h\). Moving negative terms gives the forbidden
positive primitive sum.

\begin{theorem}\label{thm:kumclosed}
Under \((\mathrm{RC})\), every rational point on every hyperbolic
signed cover \eqref{eq:kumdiag} is over \(0,1,\infty\).
The statement for all such covers implies \((\mathrm{RC})\).
For an individual cover the conclusion holds without this input if
\(2\) or \(3\) divides \(N\), or if the three orders have a common
divisor greater than two.
\end{theorem}
\begin{proof}
Suppose \eqref{eq:kumint} holds. Reordering the absolute values
gives a primitive sum of positive powers. A common divisor at least
three is impossible by Fermat's last theorem \cite[Theorem 0.5]{Wiles} and \cite{TW}. Say that a prime
occupies the positions whose orders are divisible by it. Every prime
dividing \(N\) occupies at least two positions, since the columns
generate and sum to zero.

\smallskip\noindent\emph{Mixed small and large primes.}
Suppose a prime \(p\ge5\) occurs and \(2\) or \(3\) occurs.
The prime \(p\) occupies exactly two positions. If the remaining
position is divisible by \(k=2\) or \(3\), absorb signs into the
two \(p\)-th powers to obtain \(u^p+v^p=w^k\) in coprime nonzero
integers. This contradicts Darmon--Merel \cite[Main Theorem, parts 2 and 3]{DM}, using the modularity theorem
\cite[Theorem A]{BCDT} for part 3. The case of all bases units is impossible by
parity. For the reduction, if the signed relation is
\(\delta_1 x^p+\delta_2 y^p+\delta_3 z^k=0\) with
\(\delta_i=\pm1\), set \(u=-\delta_3\delta_1x\),
\(v=-\delta_3\delta_2y\) and \(w=z\). Oddness of \(p\) gives the
claimed equation with the same absolute bases and coprimalities.

If the position missed by \(p\) is prime to six, its order still
exceeds one by hyperbolicity. Choose a prime \(q\ge5\) dividing it.
It occurs also in exactly one of the first two positions, since
three occurrences give the common divisor already excluded.
Every small prime present must occur in both of the first two
positions. Thus the position missed by \(q\) has such a prime
divisor, and the previous reduction applies with \(q\) in place of \(p\).

\smallskip\noindent\emph{Large primes only.}
If all prime factors are at least five, choose a prime \(p\) and
then a prime \(q\) in the position missed by \(p\). Their positions
overlap in exactly one place. After permutation the terms are a
\(p\)-th power, a \(q\)-th power and a \(pq\)-th power up to sign.
Write their relation as
\(\delta_1 x^p+\delta_2 y^q+\delta_3 z^{pq}=0\).
Division by \(-\delta_3 z^{pq}\) gives
\[
 (-\delta_1\delta_3 x/z^q)^p+(-\delta_2\delta_3 y/z^p)^q=1 .
\]
Both rational bases are nonzero, contradicting \((\mathrm{RC})\).

\smallskip\noindent\emph{Small primes only.}
Suppose only two and three can occur. If three occurs, it occupies
exactly two positions. The third order is a power of two. If it
is divisible by four, we obtain \(u^3+v^3=w^4\) after absorbing
signs, excluded by Bruin \cite{Bruin00}, also recorded in \cite[Theorem 1.1]{BBF}. Otherwise this order is two. If nine
divides an order it divides both of the first two orders and
Darmon--Merel \cite[Main Theorem, part 2]{DM} with exponent nine, applies. If four divides
one of these orders, it divides both, reducing to a square equal
to a sum or positive difference of two fourth powers. The sum is
excluded by Darmon--Merel, part 2 with exponent four, and the
difference by Fermat's descent \cite[Theorem A.1]{Conrad}. Indeed a square
\(z^2=x^4-y^4>0\) would give the right triangle with legs
\(2x^2y^2,z^2\), hypotenuse \(x^4+y^4\), and square area.
The area is \(x^2y^2z^2\) and the Pythagorean identity follows
from \((x^4+y^4)^2-(x^4-y^4)^2=4x^4y^4\).
If only two occurs, the absence of a common divisor greater than
two forces one order to be exactly two. Two such orders would
already have reciprocal sum one. The other two are therefore
divisible by four, so the fourth-power argument again applies.

\smallskip\noindent\emph{The residual signature.}
This leaves the orders \(2,6,6\) since \(2,3,6\) and \(2,3,3\)
are not hyperbolic. Dividing the square by a positive sixth power
gives \(v^2=1\pm u^6\) with \(uv\ne0\). Explicitly, write
\(z^2=x^6\pm y^6\) with the positive summand first, and take
\(v=z/x^3,\ u=y/x\). This gives the rational point
\((\pm u^2,v)\) on \(y^2=x^3+1\), with the corresponding sign.
The curve \(y^2=x^3+1\)
has finite rational abscissas \(-1,0,2\) only. For clarity,
translate \(x\) by writing \(X=x+1\). The equation becomes
\(y^2=X^3-3X^2+3X\), with isogenous curve
\(y^2=X^3+6X^2-3X\).
In the standard two-isogeny descent formula
\(2^{\operatorname{rank}+2}=|\alpha(E)|\,|\alpha(E')|\)
\cite[Chapter III]{ST}, the maps take the square class of the abscissa, the
linear coefficient at \((0,0)\), and one at infinity.
Writing \(X=dM^2/H^2\) with \(d\) a squarefree signed divisor of the linear coefficient accounts for all nonzero abscissas up to squares. In fact at negative valuation the cubic leading term forces that valuation even. At positive valuation away from the linear coefficient the linear term forces the same conclusion.
Only the classes \(\pm1,\pm3\) are possible on either curve.
The first image consists of positive classes since
\(X^2-3X+3=(X-3/2)^2+3/4>0\), and it contains \(1,3\)
from the identity and the point \((0,0)\). On the second, class \(-1\)
would imply \(L^2=-M^4+6M^2H^2+3H^4\) for coprime integers
\(M,H\), by setting \(X=-M^2/H^2\). Modulo three it forces
\(3\mid M\), giving valuation one on the right. The second image
contains \(-3\) from \((0,0)\), so it also omits \(3\):
otherwise the product of the two classes would give \(-1\).
Both image sizes are two, whence \(2^{\operatorname{rank}+2}=4\)
and the rank is zero.
Reduction at \(5\) and \(11\) bounds the torsion by six, since the
two orders are six and twelve, and prime-to-residue-characteristic
torsion injects. To see the two counts, cubing permutes both residue fields because the multiplicative groups have orders coprime to three. Each ordinate therefore determines one abscissa, and one adds the point at infinity. The prime five is excluded by the count at eleven and the prime eleven by the count at five. The points \(O,(-1,0),(0,\pm1),(2,\pm3)\)
give the full list in the original coordinates. None permits
\(x=\pm u^2\) with \(uv\ne0\).

Finally, the signed covers \(x^p=t,\ y^q=1-t\) for distinct
primes \(p,q\ge5\) have hyperbolic orders \(p,q,pq\). Their
interior rational points are exactly the solutions excluded
by \((\mathrm{RC})\), proving the converse.
\end{proof}

\subsection{Rational points on the normalization at the marks}
For each mark \(j\), let \(\tau=t,1-t,1/t\) at \(0,1,\infty\),
respectively. Write \(k_i\) for the entries of the corresponding
column, using integer representatives \(a_i,b_i,-a_i-b_i\).
The leading constants of the right sides of \eqref{eq:kumdiag}
are \(d_{i,j}=d_i,d_i,(-1)^{b_i}d_i\), respectively.

\begin{lemma}\label{lem:kumbound}
Let \(h_j=N/e_j\). The fibre over \(j\), as a reduced scheme,
is given over \(\mathbb Q\) by
\[
 z^{h_j}=\prod_i d_{i,j}^{h_j m_i/n_i},
\]
where \(\mathbf m\) generates the kernel of the character evaluation
\(\bigoplus_i\mathbb Z/n_i\mathbb Z\to\mathbb Q/\mathbb Z\),
\(\mathbf m\mapsto\sum_i m_i k_i/n_i\bmod1\).
\end{lemma}
\begin{proof}
The kernel is dual to \(G\) modulo the inertia column, a cyclic
group since the other two columns become negatives of each other.
The quotient has order \(h_j=N/e_j\). Its dual is therefore
cyclic of the same order. Choose integer representatives \(m_i\)
of a generator. Then \(n_i\mid h_jm_i\) and
\(\lambda=\sum_i m_i k_i/n_i\in\mathbb Z\) by the kernel condition.
Write \(y_i^{n_i}=d_{i,j}\tau^{k_i}u_i(\tau)\), where
\(u_i(0)=1\). Negative \(k_i\) are allowed. On every geometric
branch \(P\) above the mark,
\[
 \operatorname{ord}_P(\tau)=e_j,\qquad
 \operatorname{ord}_P(y_i)=e_j k_i/n_i.
\]
Consequently \(z=\tau^{-\lambda}\prod_i y_i^{m_i}\) has order zero
there. Its \(h_j\)-th power is
\[
 z^{h_j}=\tau^{-h_j\lambda+\sum_i k_i h_jm_i/n_i}
            \prod_i(d_{i,j}u_i(\tau))^{h_jm_i/n_i}.
\]
The exponent of \(\tau\) is zero. Evaluation gives the claimed
constant, including the sign from \(1-t=-(1-\tau)/\tau\) at infinity.

The deck group acts transitively on these branches with stabilizer
the inertia subgroup. On the values of \(z\) it acts by multiplication
by the character \(\mathbf m\). A generator of the dual of a cyclic
group of order \(h_j\) has image of size \(h_j\). Thus the values
of \(z\) are precisely the \(h_j\) distinct roots of the displayed
binomial. Evaluation induces an isomorphism of finite reduced
algebras after extending scalars to \(\overline{\mathbb Q}\).
Its kernel and cokernel over \(\mathbb Q\) vanish since their scalar
extensions vanish, proving the assertion over \(\mathbb Q\).
\end{proof}

\begin{corollary}\label{cor:kumsharp}
Under the conditions giving interior emptiness in
Theorem~\ref{thm:kumclosed}, the total number of rational points
is \(3\) if \(N\) is odd and belongs to \(\{0,2,4\}\) otherwise.
In the latter case zero occurs exactly when there are no real points.
\end{corollary}
\begin{proof}
For signed constants the reduced fibre has the same real and
rational points. It has one point for odd \(h_j\) and either zero
or two for even \(h_j\). If \(G/2G\) has dimension one, exactly
two of the three column images are nonzero there. Indeed the columns generate and their sum vanishes.
For \(H_j=\langle\mathbf a_j\rangle\), where the index denotes the
corresponding column, we have
\[
 (G/H_j)/2(G/H_j)\simeq G/(2G+H_j).
\]
Its vanishing is equivalent to odd order of \(G/H_j\). Thus the two
nonzero columns give one point each and the remaining column gives
zero or two, for a total of two or four. If the dimension is two, no
single column spans, so all three \(h_j\) are even. There are exactly two even
radical exponents and the two associated rows in the first two
columns are invertible modulo two. Thus the positivity requirements
specify a unique pair of signs of \(t,1-t\). Indeed write the signs
as \((-1)^u,(-1)^v\). For an even row the requirement is
\(a_i u+b_i v\equiv(1-d_i)/2\bmod2\), an invertible two-row system.
The pair of negative signs is impossible since \(t+(1-t)=1\).
This gives either
no real open interval or exactly one of
\((-\infty,0),(0,1),(1,\infty)\). In the second case its two
endpoints have real preimages by compactness. No other mark can
have a real preimage since a nonconstant map of smooth real curves
has nonconstant image on every real arc. This also excludes
isolated real fibres in the first case. To justify this last step,
a real local parameter at a smooth real point gives an arc on
which a local coordinate downstairs is a nonzero constant times
the parameter to the ramification index, times a continuous unit.
Thus the image contains values off the mark arbitrarily close to it.
In the interval case precisely two marks lift, each to two rational
points by Lemma~\ref{lem:kumbound}. The odd-degree case follows
directly from the lemma.
\end{proof}

\subsection{An unconditional range given by gonality}
A pencil of low prime degree places the deck group in a small automorphism group. This gives a criterion independent of the prime factorization test in the signed classification.
\begin{corollary}\label{cor:kumpencil}
For every hyperbolic signed cover that is geometrically hyperelliptic
or trigonal, the preceding classification is unconditional.
More generally, one can dispense with \((\mathrm{RC})\) if a
geometric pencil of prime degree \(k\) exists with
\(g(Y)>(k-1)^2\) and every prime dividing \(N\) exceeds \(k\).
\end{corollary}
\begin{proof}
Let \(\pi:Y_{\mathbb C}\to\mathbb P^1\) have degree \(k\), and let
\(\pi'\) be a second degree-\(k\) map. Write
\(F=\mathbb C(Y)\), \(D=\mathbb C(\pi,\pi')\). The tower formula
\[
 k=[F:D]\,[D:\mathbb C(\pi)]
   =[F:D]\,[D:\mathbb C(\pi')]
\]
shows that either \(D=F\) or \(\mathbb C(\pi)=\mathbb C(\pi')=D\).
In the latter case the two parameters differ by a fractional
linear transformation. In the former, the map \((\pi,\pi')\)
is birational onto a curve \(V\) of bidegree \((k,k)\) on
\(Q=\mathbb P^1\times\mathbb P^1\). The exact sequence of its divisor
and the formula \(\chi(\mathcal O_Q(a,b))=(a+1)(b+1)\) give
\[
 \chi(\mathcal O_V)=\chi(\mathcal O_Q)-\chi(\mathcal O_Q(-k,-k))
                    =1-(1-k)^2 .
\]
The formula for \(Q\) follows by the product formula for cohomology
and \(\chi(\mathcal O_{\mathbb P^1}(a))=a+1\). Normalization increases
the Euler characteristic by the nonnegative length of
\(\nu_*\mathcal O_{Y_{\mathbb C}}/\mathcal O_V\), where
\(\nu:Y_{\mathbb C}\to V\) is the normalization. Hence
\(g(Y)\le(k-1)^2\), contrary to the hypothesis.

For each \(g\in G\) uniqueness gives a unique \(\sigma_g\) with
\(\pi\circ g=\sigma_g\circ\pi\). Surjectivity of \(\pi\) gives
\(\sigma_{gh}=\sigma_g\sigma_h\). The kernel \(K\) fixes
\(\mathbb C(\pi)\), so \(|K|=[F:F^K]\) divides \(k\). It also divides
\(N\), which is prime to \(k\). Thus the action is faithful.
A finite abelian subgroup
of odd order in \(\operatorname{PGL}_2(\mathbb C)\) is cyclic,
as follows. A nonidentity element is represented by a nonscalar
matrix whose finite power is scalar. It has two eigenlines since
the polynomial \(X^m-c\), \(c\ne0\), has simple roots in characteristic
zero. Commutativity preserves the pair of lines, and the permutation
action is trivial since the group has odd order. In coordinates
with these lines at zero and infinity the action is by scalings.
A finite subgroup of \(\mathbb C^\times\) is cyclic, and every
nonidentity scaling fixes precisely zero and infinity. All points with
nontrivial stabilizer upstairs lie over those two fixed points.
Each such fibre of the pencil has at most \(k\) distinct points,
so every \(G\)-orbit there is a singleton. Indeed its size divides
\(N\), and every divisor of \(N\) except one is greater than \(k\).
Each mark is branched since hyperbolicity forces all \(e_j>1\).
Every point over it has nontrivial stabilizer and hence lies in
one of these two invariant pencil fibres. Its stabilizer is therefore
all of \(G\). Thus \(e_0=e_1=e_\infty=N\), and Fermat's last theorem
suffices.

For \(k=2,3\) it remains to check the genus hypothesis only when
\(N\) is prime to six and no prime divides all the orders.
Then at least two distinct primes \(\ge5\) occur, so \(N\ge35\).
All orders are at least five, whence \(2g-2\ge 2N/5\ge14\).
In particular \(g\ge8>(k-1)^2\) for \(k=2,3\), and every prime
dividing \(N\) exceeds \(k\), as required.
\end{proof}

For a concrete family, take integers \(m,n\ge2\), \(a,b\in\mathbb Z\),
\(\gcd(m,a,b)=1\), and \(\epsilon,\eta=\pm1\). The normalization of
\[
                 y^m=\epsilon x^a(1-\eta x^n)^b
\]
maps by \(t=\eta x^n\) to the line with degree \(mn\). The
order of the radicand modulo \(m\)-th powers over \(\mathbb C(x)\)
is \(m\) by the valuations at zero and the roots of \(1-\eta x^n\).
Smith reduction of the exponent matrix with rows \((n,0),(-a,m)\)
on the torus, by monomial changes of equations and coordinates,
gives \eqref{eq:kumdiag} with signed constants, omitting trivial
exponents. The three orders are
\[
 \frac{mn}{\gcd(m,a)},\qquad
 \frac m{\gcd(m,b)},\qquad
 \frac{mn}{\gcd(m,a+nb)} .
\]
These follow by taking orders at \(x=0\), at the \(n\) roots and
at \(x=\infty\). Thus for genus at least two, unconditionally if
\(2\mid mn\) or \(3\mid mn\), and under \((\mathrm{RC})\) in general,
the only possible rational \(x\) are zero, infinity and the rational
roots of \(\eta x^n=1\). At any such \(x\), take the order \(v\)
and leading coefficient \(c\) of the radicand in a rational uniformizer.
The reduced fibre is \(z^{\gcd(m,v)}=c\), by the same local argument
as in Lemma~\ref{lem:kumbound}. The counts \(0,2,3,4\) occur already on
\(y^2=-(1+x^6)\), \(y^2=x^5-1\), \(x^5+y^5=1\) and \(y^2=1-x^5\),
respectively.

\subsection{Intrinsic extraction from an arbitrary map}
Let \(C/\mathbb Q\) be smooth, projective and geometrically integral,
with \(t:C\to\mathbb P^1\) nonconstant. Additional branch values
are allowed. Write \(R_j\) for the greatest common divisor of the
ramification indices above \(j=0,1,\infty\). Form the finite group
\[
 W=\{(u,v)\in(\mathbb Q/\mathbb Z)^2:
 R_0u=R_1v=R_\infty(u+v)=0\}.
\]
In particular the orders of its two projections and negative
sum are \(\gcd(R_j,\operatorname{lcm}(R_k,R_l))\) at the three
indices, respectively. Indeed the sums of elements killed by \(R_k\)
and \(R_l\) fill the cyclic group killed by their least common multiple.

\begin{theorem}\label{thm:kumextract}
There is a maximal signed cover of the form \eqref{eq:kumdiag}
through which \(t\) factors. Its character group \(W_0\subset W\)
is the common kernel obtained in the following two steps.
First map \(W\) to \(\operatorname{Jac}(C)(\mathbb Q)_{\rm tors}\)
by the divisor class
\[
       (u,v)\longmapsto [D_{u,v}],\qquad
 D_{u,v}=u\operatorname{div}(t)+v\operatorname{div}(1-t)
\]
using rational representatives. On this kernel take
\(\operatorname{div}(h)=D_{u,v}\), \(h\in\mathbb Q(C)^\times\).
With \(n\) the order of \((u,v)\), use the second homomorphism
\[
 (u,v)\longmapsto
 \left(\frac1n v_\ell\left(
      \frac{h^n}{t^{nu}(1-t)^{nv}}\right)\bmod\mathbb Z\right)_\ell
 \in\bigoplus_\ell \mathbb Q/\mathbb Z .
\]
The three orders for the quotient are the orders of the images
of \(u,v,-u-v\) on \(W_0\).
When these are hyperbolic and the appropriate arithmetic input
of Theorem~\ref{thm:kumclosed} holds, \(C(\mathbb Q)\) is
determined by the reduced fibres above the three marks. In particular
\[
                 \#C(\mathbb Q)\le4\,\deg(t)/|W_0|.
\]
\end{theorem}
\begin{proof}
At a point of multiplicity \(m\) above \(0,1,\infty\), respectively,
the coefficients in \(D_{u,v}\) are \(mu,mv,-m(u+v)\).
Off those fibres both functions are units. At any one mark all
these coefficients are integral precisely when the denominator
of the corresponding rational number divides the gcd of the
multiplicities. This gives exactly \(W\). Changing representatives adds a principal divisor.
Multiplication by \(n\) makes the divisor principal, proving torsion.
A geometrically principal rational divisor of degree zero has a
rational defining function by base change for its Riemann--Roch
space. Explicitly, \(H^0(C,\mathcal O_C(-D_{u,v}))\) becomes
one-dimensional after scalar extension and so already has dimension
one over \(\mathbb Q\). A nonzero element \(h\) satisfies
\(\operatorname{div}(h)-D_{u,v}\ge0\), which is equality by degree
zero. The displayed quotient has divisor zero, hence is constant
on the proper geometrically integral curve, with value in
\(\mathbb Q^\times\). Replacing \(h\) by a constant multiple changes the entries
by integers, and replacing representatives is compensated by multiplying
\(h\) by integral powers of \(t,1-t\). To check additivity take \(m\) a common multiple of the orders
of two characters and their sum. For each one the value
\[
 \frac1m v_\ell\!\left(\frac{h^m}{t^{mu}(1-t)^{mv}}\right)
\]
equals the original value before reduction modulo integers because
the quotient is the \(m/n\)-th power of its predecessor. With this
same \(m\), representatives can be added and functions multiplied,
so the values add. Each vector has finite support since its defining
constant is rational.

A class in the final kernel has constant equal to a sign times a
rational \(n\)-th power. After rescaling \(h\) the equation is signed.
Use a direct sum basis of cyclic factors of \(W_0\), of orders \(n_i\).
Writing its generators as \((a_i/n_i,b_i/n_i)\) gives precisely
\eqref{eq:kumdiag}. The two columns generate \(G\), since a
character vanishing on both would give a zero combination of the
basis in \((\mathbb Q/\mathbb Z)^2\). The pullback functions
define a map on a dense open of \(C\) to this connected quotient.
Its image dominates the line via \(t\), so the map is dominant.
It extends across every omitted point by properness of the smooth
model and the discrete valuation ring at that point. Its degree is
\(\deg(t)/|W_0|\) by the tower formula, since the quotient has degree
\(\prod_i n_i=|W_0|\). If \(W_0=0\), the empty product gives the
original target line. Conversely,
every radical on any signed intermediate cover gives a character
in \(W_0\). Its function is a product of the chosen functions and
integral powers of \(t,1-t\), up to a rational constant, by comparing
divisors. This proves maximality and the order formula. A rational
point maps to a rational point on the quotient. Each rational
point of that quotient has at most \(\deg(t)/|W_0|\) preimages,
proving the estimate. To recover the exact set, take the degree-one
residue fields of the three reduced fibres of \(t\).
\end{proof}

Even when \(W_0\) is small the test identifies the obstruction.
For pairwise coprime \(R_j\) already \(W=0\). For the full
hyperbolic orders \(2,3,7\), for example, abelianization cannot
give the required descent. If a nontrivial \(W\) survives, its
Jacobian classes and the prime valuations of its constants must still
be checked. Branch combinatorics alone cannot remove these two
arithmetic conditions.

\section{Twists, exact local choices and coefficient obstructions}
\label{sec:obs}

We now allow arbitrary \(d_i\in\mathbb Q^\times\) in
\eqref{eq:kumdiag}. Keep the notation \(G,\mathbf a,\mathbf b,
\mathbf c\) of Section~\ref{sec:kum} and write
\(\mathbf a_0=\mathbf a,\ \mathbf a_1=\mathbf b,\
\mathbf a_\infty=\mathbf c\), of respective orders \(e_j\).
Hereafter \(j\) runs through \(0,1,\infty\).
An interior point means a point above \(t\notin\{0,1,\infty\}\).
The boundary is still given by Lemma~\ref{lem:kumbound}.
For a rational interior parameter write
\[
       t=U_0/U_\infty,\qquad 1-t=U_1/U_\infty,\qquad
       U_0+U_1=U_\infty>0
\]
with pairwise coprime nonzero signed integers \(U_j\).
For every prime \(q\) put
\[
 \mathbf D_q=(v_q(d_i)\bmod n_i)_i,\qquad
 \Sigma=\{q:\mathbf D_q\ne0\},\qquad
 H=\langle\mathbf D_q:q\in\Sigma\rangle\subseteq G .
\]
The set \(\Sigma\) is finite and may be strictly smaller than the
support of the constants. The essential observation is that a prime
divides at most one \(U_j\). For \(q\mid U_j\), writing \(k=v_q(U_j)\),
the condition on all the valuations of the radicals is precisely
\begin{equation}\label{eq:obslocal}
                   \mathbf D_q+k\mathbf a_j=0\quad\text{in }G.
\end{equation}
For a prime dividing none of the terms, the condition is
\(\mathbf D_q=0\). These conditions are valid also at primes
dividing the order of \(G\), by direct valuation of the equations.

\subsection{The largest quotient removing the finite valuations}
Projecting away the twist loses information but sometimes retains enough divisibility to settle the interior immediately.

\begin{theorem}\label{thm:obsquot}
Let \(e'_j\) be the orders of the columns in \(G/H\).
If \(\sum_j 1/e'_j<1\), there is no rational interior point
under \((\mathrm{RC})\). The same holds unconditionally if in
addition \(2\) or \(3\) divides \(|G/H|\), or the \(e'_j\)
have a common divisor greater than two.
\end{theorem}

\begin{proof}
Every group quotient killing all the valuation columns factors
through \(G/H\). Projecting \eqref{eq:obslocal} into this quotient
gives \(e'_j\mid v_q(U_j)\) at every divisor of \(U_j\).
Consequently \(|U_j|\) is an \(e'_j\)-th power. Decompose \(G/H\)
into cyclic factors of order greater than one and use integral
representatives of the projected columns in those coordinates.
They generate the quotient. The three power conditions imply all
valuation congruences for the resulting equations with constants
of absolute value one. Choose their signs to make every even
radicand positive at the proposed \(t\). This yields a rational
point on a hyperbolic signed cover, contrary to
Theorem~\ref{thm:kumclosed}.
\end{proof}

\subsection{Keeping the prime assignments separately}

Each \(q\in\Sigma\) must divide one \(U_j\). Call \(j\) admissible
at \(q\) if \(-\mathbf D_q\in\langle\mathbf a_j\rangle\).
If no \(j\) is admissible at some \(q\), there is no interior point.
Otherwise an assignment \(\rho\) chooses one admissible index
\(\rho(q)\) at each \(q\). For that index let \(k_q\) be the unique
integer in \(1,\ldots,e_{\rho(q)}-1\) satisfying
\eqref{eq:obslocal} modulo \(e_{\rho(q)}\). Define
\[
 K_j=\prod_{\rho(q)=j}q^{k_q},\qquad
 r_j=\gcd\bigl(e_j,\{k_q:\rho(q)=j\}\bigr),
\]
with empty values \(1,e_j\), respectively. Recall the target set \(\mathcal T\) of Section~\ref{sec:contact}.

\begin{theorem}\label{thm:obsassign}
The rational interior parameters for an assignment \(\rho\) are
given exactly by
\begin{equation}\label{eq:obsprimitive}
  \epsilon_0K_0 z_0^{e_0}+\epsilon_1K_1 z_1^{e_1}
                 =K_\infty z_\infty^{e_\infty},
 \qquad \epsilon_0,\epsilon_1\in\{1,-1\},\quad
 z_j\in\mathbb Z_{>0},
\end{equation}
with the three terms pairwise coprime, \(t\) the first term
divided by the right side, and
\(d_i t^{a_i}(1-t)^{b_i}>0\) for every even \(n_i\).
In particular the following tests are sufficient.
\begin{enumerate}
\item If \(\min_j r_j\ge3\), Beal's assertion excludes the
assignment.
\item If \(\sum_j1/r_j<1\), Hotta's classification confines \(t\)
to \(\mathcal T\). For every \(j\) with \(e_j\ge10\)
one necessarily has \(z_j=1\).
\end{enumerate}
If every assignment satisfies at least one test, at most sixty
parameters in total need to be checked, independently of the
number of primes in \(\Sigma\). If all \(e_j\ge10\), at most one
parameter survives per such assignment.
\end{theorem}

\begin{proof}
For \(q\notin\Sigma\) a positive valuation at \(j\) must be a
multiple of \(e_j\). For \(q\in\Sigma\) its valuation at the
assigned position must be \(k_q\) plus a nonnegative multiple of
\(e_j\). This proves \eqref{eq:obsprimitive}, and reversing the
argument proves every valuation condition. The sign requirements
are exactly what remains for rational radicals by unique
factorization in \(\mathbb Q^\times\).

The absolute values of the terms are \(r_j\)-th powers. After
changing sides as necessary we have a primitive sum of positive
powers. In the first case this contradicts Beal's assertion.
In the second, (H) restricts the values to the ten rows. The three signed entries summing to zero agree
up to order and simultaneous sign with \((A,B,-C)\). This gives
the indicated six ratios per row. The largest individual prime
valuation among the thirty entries is nine, as one verifies by
factoring their displayed bases. The factorizations needed for composite
bases greater than \(100\) are
\[
\begin{array}{rl@{\quad}rl}
122&=2\cdot61 & 76271&=13\cdot5867\\
21063928&=2^3\cdot79\cdot33329 & 1414&=2\cdot7\cdot101\\
2213459&=479\cdot4621 & 9262&=2\cdot11\cdot421\\
15312283&=7\cdot53\cdot149\cdot277 & 96222&=2\cdot3\cdot7\cdot29\cdot79\\
30042907&=109\cdot275623 &1549034&=2\cdot61\cdot12697\\
15613&=13\cdot1201 &&
\end{array}
\]
Trial division through the square root of each factor suffices.
The two smaller composite bases \(33,65\) are both squarefree.
The only repeated prime factor within any one base occurs in \(21063928\), whose
square has valuation six at two, while \(2^9\) attains nine.
Thus \(e_j\ge10\) forbids any
prime divisor of \(z_j\). With all three absolute values fixed,
the largest must be the sum of the other two, fixing the signs
uniquely since \(U_\infty>0\).
\end{proof}

The test can be evaluated with group orders alone in the cyclic
case. Write \(o_q=\operatorname{ord}(\mathbf D_q)\). Then
\(j\) is admissible if and only if \(o_q\mid e_j\), since a
cyclic group has a unique subgroup of each possible order.
For an admissible \(j\), in any finite abelian group,
\(o_q=e_j/\gcd(e_j,k_q)\), whence
\[
 r_j=\frac{e_j}{\operatorname{lcm}_{\rho(q)=j}o_q}.
\]
An empty lcm is one. In cyclic \(G\) we likewise have
\(h=|H|=\operatorname{lcm}_{q\in\Sigma}o_q\) and
\(e'_j=e_j/\gcd(e_j,h)\) by intersecting the two cyclic subgroups.
In general \(e'_j\mid r_j\), because the projection kills the
multiples \(k_q\mathbf a_j\) assigned to that index. This explains
why the assignment test can succeed after the quotient loses
hyperbolicity.

The divisibilities \(r_j\mid v_q(U_j)\) have an integral
interpretation. The section of \(\mathbb P^1_{\mathbb Z}\)
defined by \([U_0:U_\infty]\) meets \(0,1,\infty\) in the
effective divisors of \(U_0,U_1,U_\infty\), respectively.
It lifts to the simultaneous root stack with these three weights
exactly when each divisor is a multiple of its weight. Indeed, a
root of a line bundle with its section gives that divisibility,
and conversely the divided effective divisor gives the line bundle
with canonical section that is the required root. See the
Stacks Project \cite{Stacks} for the root construction. This is the Darmon
divisibility condition. It forgets the residues \(k_q\) and sign
conditions, which must still be imposed for the original cover.

\subsection{Denominators and the limits of a single projection}
For a diagonal equation \(A x^n+B y^m=C\) with nonzero constants we use the projection \(t=A x^n/C\), hence \(d_1=C/A,\ d_2=C/B\) and columns \((1,0),(0,1),(-1,-1)\).
Two obstructions distinguish general twists from signed
ones. In \(2x^5+511y^3=1\), the prime two can be assigned to
zero with residue one or to infinity with residue nine modulo
fifteen. The point \((1/4,1/8)\) gives \(t=1/512\) and realizes
the latter choice. Ignoring a possible denominator assignment can
therefore miss actual points. More fundamentally, for every
\(N\ge4\) the hyperbolic curve
\[
                         2x^N+3y^N=5
\]
has the interior point \((1,1)\). Its primitive triple \((2,3,5)\)
has no nontrivial power in any position. The columns at two and
three generate \(G\), and the unique assignment gives
\((r_0,r_1,r_\infty)=(1,1,1)\). More generally any positive
primitive sum \(A+B=C\) can be realized at \((1,1)\) in
\(Ax^N+By^N=C\), with \(N\) arbitrarily large.
Thus geometric hyperbolicity alone cannot force all interior
parameters of arbitrary twists into the Fermat--Catalan list.
The residual problems in \eqref{eq:obsprimitive} are equations
with coefficients, and their classification requires further
arithmetic input.

\subsection{Detecting orders equal to three}
The gcd of the valuations can be one even when all divisors occur to high order. Call an integer \(3\)-full if every positive prime valuation is at least three. We denote by (F) the assertion of \cite[Corollary 7.3]{OAI} that, in any primitive sum of three \(3\)-full integers, at least two terms each have a prime divisor at least five of order exactly three.

\begin{proposition}\label{prop:full}
Assume (F). For a fixed assignment suppose \(e_j\ge3\) for each \(j\), and \(k_q\ge3\) for all \(q\in\Sigma\). An interior point requires at least two distinct indices \(j\) satisfying
\[
 e_j=3 \quad\text{or}\quad
 \text{there exists } q\ge5 \text{ in }\Sigma
       \text{ with }\rho(q)=j,\ k_q=3.
\]
In particular, if \(\Sigma\subseteq\{2,3\}\), the assignment is impossible on every cyclic cover of genus at least two.
\end{proposition}
\begin{proof}
Outside \(\Sigma\) the positive valuations of the \(j\)-th term in \eqref{eq:obsprimitive} are positive multiples of \(e_j\). At primes assigned to \(j\) they belong to \(k_q+e_j\mathbb Z_{\ge0}\), and the remaining primes do not divide the term. Thus all three terms are \(3\)-full. The two orders supplied by (F) can only occur at the stated indices. For a cyclic cover two columns of order three generate a subgroup of order three. Since any two columns generate \(G\), this would give \(N=3\). Three orders equal to three give genus one, a contradiction.
\end{proof}

For example, in \(y^{13}=2^6 3^6 t(1-t)\) the three possible residues at either prime are \(7,7,3\). All choices are excluded by the proposition. The quotient \(G/H\) is trivial, every assignment loses at least one effective order, and the three boundary fibres each consist of one rational point. The obstruction also applies to \(y^{13}=2^6 3^6 5^6 t(1-t)\) with two primes sent to the two finite marks and the third sent to infinity, provided the prime at infinity is two or three. This time every gcd equals one.

\section{Seven families with coefficients}\label{sec:seven}
Here a classification with coefficients can be used even when a prime occurs to the first power. We describe the arithmetic input in full to separate the transfer from the proofs of the seven lists. Write
\(\mu_d(\mathbb Q)=\{x\in\mathbb Q:x^d=1\}\), and use
\(\mu_n\times\mu_m\) below for the product of these rational sets.

\subsection{The primitive input and the point sets}
In each row of the table, the primitive equation is
\[
                    A\,u^p+B\,v^q=C\,w^r,\qquad
              uvw\ne0,\quad w>0,\quad\gcd(u,v,w)=1 .
\]
The third data column gives \((u,v,w)\). Its completeness is hypothesis (J) for that row. The ordered signs in the last four rows arise from taking the fourth power or the third power on the right.
\begin{center}\small
\begin{tabular}{@{}clllll@{}}
\toprule
Row & \((A,B,C)\) & \((p,q,r)\) & Triples under (J) & Interior & Boundary\\\midrule
a & \(1,1,2\) & \(5,4,2\) & \(1,\pm1,1\) & \(\mu_n\times\mu_m\) & \(I_\delta\)\\
b & \(1,1,3\) & \(5,4,2\) & \(11,\pm29,538\) & \(\varnothing\) & \(I_\delta\)\\
c & \(1,1,-3\) & \(5,4,2\) & none & \(\varnothing\) & \(I_\delta\)\\
d & \(2,-1,1\) & \(4,4,3\) & \(\pm1,\pm1,1\) & \(\mu_n\times\mu_m\) & \(\varnothing\)\\
e & \(3,-2,1\) & \(3,3,4\) & \(1,1,1\) & \(\mu_n\times\mu_m\) & \(\varnothing\)\\
f & \(4,1,1\) & \(3,3,4\) & none & \(\varnothing\) & \(\{0\}\times\mu_m\)\\
g & \(3,1,1\) & \(3,3,4\) & \(6202,-4199,895\) & \(\varnothing\) & \(\{0\}\times\mu_m\)\\
\bottomrule
\end{tabular}
\end{center}
These are precisely the nonzero cases of Jaswal \cite[Theorem 1.1(a)--(g)]{Jaswal}, after restricting to \(w>0\). In his notation \((x,y,z)\) is \((u,v,w)\) in rows a--c, \((u,v,-w)\) in row d, \((w,-u,v)\) in row e and \((w,-u,-v)\) in rows f--g. In particular
\(3\cdot6202^3-4199^3=895^4\).
The signs in row d vary independently.

\begin{theorem}\label{thm:seven}
Choose any row, assume its input (J), and take \(p\mid n,\ q\mid m,\ r\mid L=\operatorname{lcm}(n,m)\) with positive \(n,m\). For the smooth projective model of
\[
                              A X^n+B Y^m=C
\]
the last two columns give the entire rational locus, where \(I_\delta\) consists of one point at infinity for odd \(\delta=\gcd(n,m)\) and is empty otherwise. The genus is \(1+(nm-n-m-\delta)/2\).
\end{theorem}

\begin{proof}
The projection \(t=AX^n/C\) gives \eqref{eq:kumdiag} with constants \(C/A,C/B\), group \(\mathbb Z/n\oplus\mathbb Z/m\) and columns \((1,0),(0,1),(-1,-1)\). Thus the cover is geometrically connected, with orders \(n,m,L\). Riemann--Hurwitz gives the stated genus since \(nm/L=\delta\).

First consider the primes of \(C\) in rows a--c. Their twist is \((1,1)\). It cannot be cancelled on either coordinate axis. It is cancelled at infinity exactly by contact \(1\bmod L\). In rows d--g a prime of \(A\) has twist \((-k,0)\) with \(1\le k<\delta\), because \(\delta\) is divisible by four in row d and by three in rows e--g. It must be cancelled at zero. Indeed at one its first coordinate survives, while at infinity cancellation would require a number congruent to \(-k\bmod n\) and to zero modulo \(m\), impossible since \(\delta\nmid k\). The prime of \(B\) in row e has twist \((0,-1)\), and the corresponding congruences would be zero modulo \(n\) and \(-1\) modulo \(m\), forcing the mark one. The coefficient signs have no finite valuation. Hence in every row the assignment is unique and the residual coefficients are \((|A|,|B|,|C|)\).

By \eqref{eq:obsprimitive} the absolute primitive entries are therefore \(|A|d_0^n,|B|d_1^m,|C|d_\infty^L\) for positive integers \(d_0,d_1,d_\infty\). Comparison with \(t\) and \(1-t\) gives
\[
     |X|=d_0/d_\infty^{L/n},\qquad
     |Y|=d_1/d_\infty^{L/m}.
\]
On multiplying the original equation by \(d_\infty^L\), set
\[
 u=\operatorname{sgn}(X)^{n/p}d_0^{n/p},\qquad
 v=\operatorname{sgn}(Y)^{m/q}d_1^{m/q},\qquad
 w=d_\infty^{L/r}.
\]
These integers are primitive by pairwise coprimality of the absolute entries. Thus (J) applies. In row b we have \(20\mid L\), whereas \(v_2(538)=1\). In row g we have \(12\mid L\), whereas \(v_5(895)=1\). The respective required orders \(L/2\) and \(L/4\) exclude these triples. Rows c and f have no nonzero triples. Rows a, d and e force \(|X|=|Y|=1\), and substitution into the three original equations gives precisely \(X^n=Y^m=1\).

Finally \(X=0\) or \(Y=0\) requires an \(m\)-th root of \(C/B\) or an \(n\)-th root of \(C/A\). In rows a--c both fail by the valuation one at \(2\) or \(3\). In row d the first fails because \(m\) is even and the second by the valuation at two. In row e both fail by their denominators. In rows f and g the first gives \(\mu_m\) and the second fails because \(n\ge3\). At infinity the function \(Y^{m/\delta}/X^{n/\delta}\) gives the reduced fibre \(W^\delta=-A/B\) by Lemma~\ref{lem:kumbound}. This gives \(I_\delta\) in rows a--c. In each other row some prime has nonzero valuation of absolute value less than \(\delta\), excluding every rational root.
\end{proof}

For example, \(3X^{3s}-2Y^{12t}=1\) has precisely two rational points if \(s\) is odd and four if \(s\) is even, for every \(s,t\ge1\) under (J) in row e. The two primes have contact one, so the order-three obstruction cannot give this conclusion. Taking both exponents in row b divisible by twenty gives examples with no rational points at all, under a different part of (J).

\section{Simultaneous contacts and integral translates}\label{sec:farey}
For three marked points the Darmon condition requires divisibility of intersection multiplicities. The weaker Campana condition only gives a lower bound on each positive multiplicity. Here a determinant will control divisibility even at primes dividing the exponents.
\subsection{An obstruction from two adjacent triples}
Recall the target set \(\mathcal T\) in Section~\ref{sec:contact}.
The following finite computation is independent
of the completeness of the table.
\begin{equation}\label{eq:fareyempty}
             |\mathcal T|=60,\qquad
             \mathcal T\cap(1+\mathcal T)=\varnothing .
\end{equation}
Indeed for each triple \(a+b=c\) the six fractions are
\(-a/b,-b/a,a/c,b/c,c/a,c/b\), all reduced. Group them by
positive denominator. A pair at distance one has numerators
differing by that denominator. Each denominator occurs exactly
twice, since the thirty entries of the ten triples are distinct.
At denominator \(c\) the difference is \(|a-b|<c\).
At denominator \(a\) it is \(c+b>a\), and at denominator \(b\)
it is \(c+a>b\). This also proves distinctness.

For a primitive integral linear form \(L\) on \(\mathbb P^1\),
say it has weight \(e\) at a primitive integral representative if
its value is zero or its absolute value is an \(e\)-th power.
This does not depend on the sign of the representative.
One way to certify the condition is to impose
\[
                  U^e=\pm L/L'
\]
with integral linear forms satisfying \(|\det(L,L')|=1\).
Their two values are coprime at every primitive representative,
so when both are nonzero every valuation of each is divisible by
\(e\). At a zero or pole the other value is a unit up to sign.
This proves the weight assertion for both forms at every rational
point of the smooth projective cover, also after any further cover.
A determinant \(D\ne0\) only gives this argument outside the primes
of \(D\). Those primes cannot in general be ignored.

\begin{theorem}\label{thm:farey}
Assume Hotta's classification of primitive hyperbolic power triples.
Let \(L,M\) be integral linear forms with determinant \(\pm1\).
Suppose every rational point of a curve mapping to \(\mathbb P^1\)
has respective weights \(i,j,k,l\ge2\) on
\(L,M,L-M,L-2M\), with
\[
              i^{-1}+j^{-1}+k^{-1}<1,\qquad
              k^{-1}+j^{-1}+l^{-1}<1 .
\]
Then every such point lies above \(L/M=1\) or \(\infty\).
\end{theorem}
\begin{proof}
Write \(a=L,\ b=M\) at the image. They are coprime.
If all four entries are nonzero, use the relations
\(a+(-b)+(b-a)=0\) and \((a-b)-b-(a-2b)=0\), where
the signed triples are \((a,-b,b-a)\) and
\((a-b,-b,2b-a)\). After changing global signs and permuting,
each is a primitive positive power identity. Thus \(a/b\)
and \(a/b-1\) both belong to \(\mathcal T\), contradicting
\eqref{eq:fareyempty}. If \(a=0\) or \(a=2b\), the opposite end
has absolute value two, which cannot have its required weight.
\end{proof}

For instance, a chain of three such hyperbolic triples on
\(L,M,L-M,L-2M,L-3M\) forces \(M=0\), by applying the theorem
also to \(L-M,M\). The two-triple result needs no upper bound
on the degree or genus of the source. An unrelated twist of a
single radical can change the weight test at its prime divisors.

\subsection{Arbitrary integral translates and a sharp bound}
There is a uniform restriction even for widely separated shifts. We continue to use the same forms \(L,M\) with determinant \(\pm1\).

\begin{theorem}\label{thm:shift}
Assume (H). Let \(D\) be a finite set of distinct integers. Suppose that for each \(s\in D\) the forms
\[
                         L-sM,\quad M,\quad L-(s+1)M
\]
have hyperbolic weights at the image of every rational point. The weights may depend on \(s\). If \(|D|\ge2\), every finite value \(t=L/M\) at a rational point is an integer satisfying \(D\subseteq t-\{-8,0,1,9\}\). In particular, five shifts force the fibre \(M=0\). The number five cannot be reduced for arbitrary sets of shifts.
\end{theorem}
\begin{proof}
Put \(E=\mathcal T\cup\{0,1\}\). As above, primitivity gives \(t-s\in E\) for each \(s\), including the possibility that a form vanishes. In the six fractions for \(a+b=c\) the only common denominators occur in pairs. For denominator \(c\) the positive difference of the two numerators is less than \(c\). For denominator \(a\) it is \(a+2b\), divisible by \(a\) only if \(a\mid2\), since \(\gcd(a,b)=1\). For denominator \(b\) it is \(b+2a\), so \(b\mid2\) is necessary. None of the thirty entries equals two. The entry one belongs only to \(1+8=9\). Hence the only distinct fractions of \(\mathcal T\) at integral distance are \(-8,9\). Adding zero and one leaves every nonintegral element alone in its class modulo \(\mathbb Z\). Thus two distinct shifts force \(t\) integral and each \(t-s\) belongs to \(E\cap\mathbb Z=\{-8,0,1,9\}\).

For sharpness use \(t=L/M\) in standard coordinates and \(D=\{-9,-1,0,8\}\). Take the simultaneous normalization of the seven radicals
\[
 w_i^{d_i}=\eta_i(t-i),\qquad
 \begin{array}{c|rrrrrrr}
 i & -9&-8&-1&0&1&8&9\\ \hline
 d_i&2&3&7&2&7&3&2
 \end{array}
\]
with \(\eta_i=\operatorname{sgn}(-i)\) for \(i\ne0\), and \(\eta_0=1\). A small loop about \(i\) translates the \(i\)-th factor by a generator and fixes all others. The cover is therefore geometrically connected. The determinant argument gives weight \(d_i\) at \(L-iM\) and weight seven at \(M\). The end triples have orders \(2,7,3\) or the reverse, and the middle triples have orders \(7,7,2\) or the reverse. All are hyperbolic. At \(t=0\) the equations for \(i\ne0\) have rational nonzero roots, since their right sides are \(1,8,9\) with the indicated exponents. These equations are étale there and \(w_0^2=t\) gives a rational parameter on the remaining factor. This gives a smooth rational point on the normalization with \(M\ne0\), as required.
\end{proof}
This example relies on the relative positions of the shifts. For consecutive shifts the stronger conclusion for three shifts already follows from Theorem~\ref{thm:farey}.

\section{Spectral and modular tests and hyperelliptic descent}
The following criterion does not require a common factor of the
three indices. Write \(\mathcal W\) for the rational parameters
obtained from the primitive sums
\[
1+1=2,\quad 1+2=3,\quad 1+3=4,\quad 1+8=9
\]
by permuting \((A,B,-C)\) and taking minus the first coordinate
divided by the third.
The first orbit has size three and each other orbit has size six.

We isolate the analytic assumption to record the constants exactly.
We use the form of the single-interval, order-two spectral comparison in
\cite[\S2, (2.1) and \S8]{Hotta} with \(T=8/3\), assuming in addition the specialized scalar
bound \(K_+(T)/2< -0.421\). We recall precisely the local consequences
needed here, following the octic calculation in \cite[\S5]{Geom}.
Take a number field \(L\) Galois over \(\mathbb Q\) containing the
coordinates of the point being measured. For each finite place \(v\)
over \(\ell\), write \(v(\ell)=1\) and
\(n_v=[L_v:\mathbb Q_\ell]/[L:\mathbb Q]\).
The height \(h_2\) uses the Euclidean norm at infinity and the maximum
norm at all finite places. More precisely, for coordinates \(X,Y\)
and the analogous local degree weights \(n_v\) at infinity,
\[
 h_2([X:Y])=
 \sum_{v\mid\infty}n_v\log\sqrt{|X|_v^2+|Y|_v^2}
 +\sum_{v\nmid\infty}n_v\log\max(|X|_v,|Y|_v),
 \quad |X|_v=\ell^{-v(X)}\quad(v\mid\ell).
\]
The product formula makes this independent of scaling. For a
nonrational \(P\in\mathbb P^1(L)\),
our hypothesis is the bound
\begin{equation}\label{eq:uniformspec}
  \sum_{v\ {\rm finite}} n_v G_v\log\ell \le h_2(P)-0.421 .
\end{equation}
In an integral chart \(P=[\alpha+t\beta]\) where
\(\alpha,\beta\) form a basis of \(\mathbb Z^2\) and \(v(t)\ge0\),
write \(S=h_2([\alpha])\).
For parameters \(0\le c\le v(t)\), \(d\le\min(c,v(\partial t))\)
and \(w\ge0\), all zero almost everywhere, the gains are
\[
 G_v=\frac{1}{2(1-1/T)}
 \left(\int_1^T\min\{xw,d,2c-xw\}\frac{dx}{x^2}-Sw\right).
\]
Here \(\partial\) is the first-order coefficient of
\cite[\S2.1]{Hotta}. We include its local estimates in the hypothesis.
An unramified integral coordinate has integral derivative.
A displacement of valuation \(s\) from an unramified integral
coordinate in a tame local extension has derivative of valuation
at least \(\min(0,s-1)\), with bound \(s-1\) for displacement
from zero. In a local field of ramification index \(e\) an integral
coordinate has derivative of valuation at least \(-1+1/e-v_\ell(e)\).
These estimates apply in the field generated by the coordinate
before any common normal closure.

The zero heights of the coordinate axes require care when comparing
this assumption with \cite[(2.1)]{Hotta}, where the positively weighted
targets have positive heights. We explicitly include the axes in our
hypothesis. Alternatively suppose the comparison is available for
the following determinant-one deformations of the archimedean norm
with the same scalar bound:
\[
 \|v\|_u=\left\|
 \begin{pmatrix}\cosh u&\sinh u\\ \sinh u&\cosh u\end{pmatrix}v
 \right\|_2,\qquad 0<u<\tfrac12\log 2 .
\]
The primitive axis vectors now have length \(\sqrt{\cosh(2u)}>1\),
and the two primitive diagonal vectors have lengths
\(\sqrt2\,e^{\pm u}>1\). These are all the positively weighted
targets below. Holding the local choices fixed, only a finite sum of
charges and the archimedean part of the height vary. They are continuous
at \(u=0\), giving the required inequality by passage to the limit.
The scalar bound at \(8/3\) remains an explicit input in either version.

\begin{theorem}\label{thm:octiccensus}
Assume \eqref{eq:uniformspec} with the stated local estimates.
Let \(A,B,C\) be pairwise coprime nonzero integers, \(A=B+C\).
Suppose that for each \(|D|\) among their absolute values the part
prime to six is an integral \(e_D\)-th power for some \(e_D\ge16\).
Then the unordered absolute values give one of the four sums above.
In particular, if each of the three ramification orders of a twisted three-point
cover is at least \(16\) and the twists are supported on \(2,3\),
testing the \(21\) elements of \(\mathcal W\) gives the entire
interior rational locus.
\end{theorem}
\begin{proof}
Set \(M=\max(|A|,|B|,|C|)\). Exactly two of the three terms are odd.
Permute the signed terms and adjust their signs to take \(A=B+C\)
with \(A\) the larger odd term in absolute value. Then
\(|A|\ge M/2\) by the triangle inequality. Among the remaining
terms choose \(B\) prime to three, possible by coprimality.

For each of the eight distinct roots of
\(4BU^8-4BU^4+A=0\), measure
\(P_U=[1-U:i(1+U)]\), where \(i^2=-1\). Nonvanishing of the
three terms excludes a multiple root. Indeed the derivative
\(16BU^3(2U^4-1)\) vanishes only at zero or \(U^4=1/2\), where
the polynomial has values \(A\) and \(C\), respectively.
If \(P_U=[r:s]\) with \(r,s\in\mathbb Q\), cross multiplication
gives \(U=(s-ir)/(s+ir)\). Thus \(U\in\mathbb Q(i)\) and
\(U\bar U=1\). Write \(U^4=x+iy\), \(x,y\in\mathbb Q\). Then
\[
 x^2+y^2=1,\qquad 0=\Im(A/B)=4y(1-2x).
\]
If \(x=1/2\), then \(y^2=3/4\), impossible over \(\mathbb Q\).
Otherwise \(U^4=\pm1\). The positive sign gives \(A=0\).
The negative sign makes \(U\) a primitive eighth root of unity,
of degree four since \((X+1)^4+1\) is Eisenstein at two.
This excludes every rational \(P_U\).

Write bars for averages over the eight roots. The sum of their
logarithmic heights with maximum norms is the logarithmic Mahler
measure of the primitive part \(f(X)=4BX^8-4BX^4+A\) of the
polynomial. In fact \(\gcd(4B,A)=1\). At every finite place the
maximum coefficient norm of \(f\) is one. Multiplicativity of that
norm, obtained by reducing normalized polynomials modulo the maximal
ideal, gives
\[
 1=|4B|_v\prod_U\max(1,|U|_v).
\]
Taking logarithms and summing with the local weights turns the
finite contribution into \(\log|4B|\) by the product formula.
At all archimedean embeddings the roots are permuted. Jensen's
formula applied to the linear factors, followed by concavity of
the logarithm and Parseval, therefore gives
\[
 \begin{aligned}
 \log|4B|+\sum_U\log\max(1,|U|)
 &=\int_0^1\log |f(e^{2\pi i x})|\,dx\\
 &\le \tfrac12\log\int_0^1 |f(e^{2\pi i x})|^2\,dx\\
 &=\tfrac12\log(32B^2+A^2)\le\log M+\tfrac12\log33 .
 \end{aligned}
\]
Logarithmic singularities at zeros on the circle are integrable.
At a finite
place the matrix defining \(P_U\) is integral and at infinity
\(\|(1-U,i(1+U))\|_2\le 2\max(1,|U|)\).
Consequently \eqref{eq:uniformspec} yields
\[
 \sum_v n_v\overline G_v\log\ell
 \le \tfrac18\log M +\log 2+\tfrac1{16}\log33-0.421
 <\tfrac18\log M+0.491 .
\]
At two every coordinate lies in \(\mathbb Q_2(i,U)\) of degree
at most \(16\). Its ramification index \(e\le16\) has
\(v_2(e)\le4\), so the derivative bound is greater than or equal
to \(-5\). We can take \(c=w=0\), \(d=-5\) in an integral chart.
The minimum is then \(-5\), and
\(\int_1^T x^{-2}\,dx=1-1/T\) gives \(G_v=-5/2\).

At odd primes the map \(U\mapsto4U^4(1-U^4)\)
has indices \(4,1,1,1,1\) at zero, \(2,2,2,2\) at one by
\(1-4U^4(1-U^4)=(1-2U^4)^2\), and \(8\) at infinity.
These describe the contacts of \(A,C,B\), respectively. The
factorizations and the derivative show that there is no further
ramification, also after odd reduction. Each index-\(e'\) point
gives \(e'\) roots at depth \(s=m/e'\) for order \(m>0\):
in a branch coordinate the local function is an \(e'\)-th power
times a unit whose root exists after unramified extension,
by Hensel lifting. All required extensions are tame.
The matrix defining \(P_U\) has determinant \(2i\), a unit at
odd primes. In an integral affine chart the difference of the
two transformed parameters is their original difference times
this determinant divided by two unit denominators. Thus the
depth from an unramified centre remains \(s\), including after
changing to \(1/U\) near infinity. Taking \(c=w=0\) and
\(d=\min(0,s-1)\) gives
\[
 G_v=-\max(0,1-s)/2.
\]
At primes outside \(2ABC\) the reduction is separable and the
coordinates are unramified, giving zero. Over \(B\) we have
\(\ell\ne3\) and \(s=m/8\ge2\), so the loss is zero. Over \(C\)
we have \(s=m/2\ge8\) unless \(\ell=3\), when \(m\ge1\) still
gives a loss at most \(1/4\).

For \(m=v_\ell(A)\ge2\) measure the four simple branches at
\(U=\pm1,\pm i\). Their rational flags are the two axes and
the lines of slopes \(1,-1\), giving two heights \(S=0\) and
two heights \(S=\log(2)/2\). Use the vanishing-coordinate charts
with \(c=m\), \(d=m-1\),
\(w=e^{-S/2}\sqrt{(m^2-1)/T}\).
For example the four flags in the order \(1,-1,i,-i\) are
\([0:1],[1:0],[1:-1],[1:1]\). Each primitive vector extends to
an integral basis, so the vanishing coordinate has valuation
exactly \(m\). Its derivative has valuation at least \(m-1\)
by the bound for displacement from zero. Thus the chosen \(c,d\)
are admissible. Write \(x_+=\max(x,0)\). The minimum in the
integrand before the factor \(x^{-2}\) can be written as
\(xw-(xw-m+1)_+-(xw-m-1)_+\). For \(a=m\pm1\)
\[
 \int_1^T(xw-a)_+\,\frac{dx}{x^2}
 \le \int_{a/w}^T (xw-a)\,\frac{dx}{x^2}
 = w\log(Tw/a)+a/T-w .
\]
This holds even if \(a/w>T\), since the reversed integral is
nonnegative. If \(a/w<1\), the extension of the integral to
\(a/w\) adds a nonnegative piece. Subtracting both upper bounds
from \(w\log T\) and deducting \(Sw\) gives the lower bound
\[
 w\log\frac{m^2-1}{Tw^2}-Sw+2w-\frac{2m}{T}
        =2w-\frac{2m}{T}
\]
for the numerator of \(G_v\), by the choice of \(w\). Division by
\(2(1-1/T)\) gives
\(G_v\ge(\sqrt T e^{-S/2}\sqrt{m^2-1}-m)/(T-1)\).
The other four roots give the zero-weight estimate. The resulting
mean is at least
\[
 \frac{\sqrt T(1+2^{-1/4})\sqrt{m^2-1}/2-m}{2(T-1)}
 -\frac{\max(0,4-m)}{16}.
\]
For \(m=1\) zero weight gives \(-3/16\). The displayed bound
divided by \(m\) increases with \(m\) and exceeds \(0.149\)
at \(m=16\). The deficit relative to \(0.149m\) is below \(0.337\)
for every \(m\ge1\). For \(m=1,2,3,4\) upper bounds for the deficit are respectively
\(0.3365,0.2420,0.1341,0.0496\), by substitution. The monotonicity
after division by \(m\) follows from the increase of
\(\sqrt{1-1/m^2}\) and the decrease of \(\max(0,4/m-1)\).
For \(m\ge4\) the derivative of the first term is at least
\((\sqrt T(1+2^{-1/4})/2-1)/(2(T-1))>0.149\).
Only three can incur the deficit among odd primes, and it divides
at most one term. The average over the eight roots at each place
has the same lower bound at every place above a given prime, and
\(\sum_{v\mid\ell}n_v=1\). Since \(A\) is odd, summing gives
\[
 \sum_{v\nmid\infty} n_v\overline G_v\log\ell
 \ge 0.149\log |A|-2.5\log2-0.337\log3 .
\]
Now \(\log|A|\ge\log M-\log2\). Comparing with the upper bound
and using \(0.149-1/8=0.024\) gives
\[
 0.024\log M\le 0.491+(2.5+0.149)\log 2+0.337\log 3
 < 0.024\cdot165\log2.
\]

It remains to check \(M\le 2^{165}\).
Let \(\mathcal P\) consist of \(1\) and every \(x^e\le 2^{165}\) with
\(x\ge5,\ (x,6)=1,\ 16\le e\le165\). Larger exponents
cannot contribute. Let \(\mathcal P_2,\mathcal P_3,\mathcal P_{23}\) denote multiplication
of its entries by arbitrary nonnegative powers of the designated
primes, subject to the same upper bound. Their sizes in order,
starting with \(\mathcal P\), are \(1538,41242,26304,667442\).
If two and three occur on the same term, or if three is absent,
test \(a,b\in \mathcal P\) and \(a+b,|a-b|\) in \(\mathcal P_{23}\).
Otherwise test \(a\in \mathcal P,\ b\in \mathcal P_3\) and \(a+b,|a-b|\) in \(\mathcal P_2\).
In both loops require \((a,b)=1\). This exhausts the possibilities
by pairwise coprimality, independently of the chosen signs.
The integer computation in \texttt{src/check\_spectral.py} returns exactly the four sums. The decimal inequalities used above can be checked by bounding radicals by rational bisection with error below \(10^{-8}\). For logarithms first extract powers of two and then, for \(1\le z\le2\), take \(u=(z-1)/(z+1)\) in
\[
0\le\log z-2\sum_{i=0}^{11}\frac{u^{2i+1}}{2i+1}
\le\frac{2u^{25}}{25(1-u^2)}.
\]
The error follows by summing a geometric majorant for the tail of the logarithm series.
The assertion for covers follows by the valuation conditions off
two and three and direct substitution at each candidate.
\end{proof}

\subsection{A modular restriction independent of the recent hypotheses}
The preceding comparison is particularly useful when the orders have
no common prime. We now give an independent test in the complementary
situation. Its gain in the census comes largely from cases in which
the two bad primes destroyed the common exponent.

\begin{proposition}\label{prop:modtest}
Let \(X+Y+Z=0\) be a primitive sum. Suppose a prime \(p\ge5\)
divides \(v_\ell(XYZ)\) at every prime \(\ell\ge5\).
Then \(1\le v_2(XYZ)\le3\). If \(p\mid v_3(XYZ)\), the absolute
values of the terms are \(1,1,2\) in some order.
\end{proposition}
\begin{proof}
Exactly one term is even, since the sum is zero and the terms are
coprime. Call that term \(Y\) and put \(k=v_2(Y)\). Change all signs
if necessary so that \(X\equiv-1\bmod4\).
Factor every term into a positive \(p\)-power-free coefficient
times a signed \(p\)-th power. The coefficients are pairwise coprime
and supported on \(2,3\), hence prime to \(p\). This verifies
conditions \((c_1),(c_2)\), (12) and (13) of \cite[\S4]{Kraus97}.
For \(E:y^2=x(x-X)(x+Y)\), Kraus's Lemma 4 gives irreducibility
of \(E[p]\). By modularity and Ribet's level lowering in the form
of \cite[Theorem 3, (3)]{BS20}, a weight-two newform must exist at
the conductor of \(E\) with each prime of multiplicative reduction
removed when the minimal discriminant valuation is divisible by \(p\).

At an odd prime dividing \(XYZ\) the model is minimal and
multiplicative, with discriminant valuation \(2v_\ell(XYZ)\),
by \cite[(15)--(16)]{Kraus97}. Thus the odd level divides three
and equals one when \(p\mid v_3(XYZ)\). By \cite[Lemma 2]{Kraus97}
the conductor exponent at two is \(5,3,3,0,1\) for
\(k=1,2,3,4,\ge5\), respectively. Indeed if the even term has
even power base, then \(k\ge p\) and the last case applies.
For \(k\ge4\) the level therefore divides six. If
\(p\mid v_3(XYZ)\) and \(k=2,3\), it divides eight. Both
possibilities are excluded. To see the vanishing, in the modular
genus formula for \(X_0(6)\) and \(X_0(8)\) the indices are both
\(12\), the cusp counts are both four and the elliptic counts
are zero. Hence each genus is \(1+12/12-4/2=0\). A form of
any divisor level would pull back to a form on one of these curves.
Finally if \(k=1\) and \(p\mid v_3(XYZ)\), the coefficients are
\(1,2,1\). The signed equation becomes \(x^p+z^p=2y^p\).
The arithmetic progression theorem of Darmon and Merel
\cite{DM} gives \(x=z=y\), and coprimality forces absolute value one.
\end{proof}

Apply the proposition when a prime \(p\ge5\) divides all three
ramification orders. Outside two and three the valuation test gives
its hypothesis, even for a nontrivial twist. For the cyclic equation
with multiplier \(2^u3^v\), put \(z=(a,b,-a-b)\). If no locally
permitted position \(j\) has \(u+kz_j\equiv0\bmod m\) for
\(k=1,2,3\), there is no interior point. In particular \(u=0\)
cannot occur, because each \(e_j\) is a multiple of \(p\). When
\(v=0\), a positive contact at three would be a multiple of
the order at its position, and zero contact is also divisible by \(p\).
It therefore suffices to test \(-1,1/2,2\) directly. For instance
\(y^5=4t(1-t)\) has \(t=1/2,\ y=1\). At both other targets
the right hand side is \(-8\), which is not a fifth power.
This curve has genus two and one rational point above each
boundary mark. Thus the three-target test gives four rational
points, including one missed by the sixty-target list alone.

\subsection{Recognizing hyperelliptic quotients}\label{sec:recognition}
The classical de Franchis theorem supplies a finiteness principle for maps to curves of genus at least two, as discussed by Howard and Sommese \cite{HS}. We need the equations of the maps and what happens on the ramification locus. We give a direct argument for these purposes. In this subsection the letters \(F,\Psi\) denote the binary forms of Theorem~\ref{main:recognition}.

\begin{lemma}\label{lem:target}
If \(f:C_F\to D\) is nonconstant over \(\mathbb Q\) and \(D\) is a smooth projective geometrically integral curve of genus \(h\ge2\), then \(D\) has a map of degree two to \(\mathbb P^1_{\mathbb Q}\). It has a model \(C_\Psi\) as above.
\end{lemma}
\begin{proof}
For each \(a\in\mathbb P^1(\mathbb Q)\) put \(D_a=f_*\pi_F^*(a)\). This is an effective rational divisor of degree two, even if the fibre consists of a quadratic pair. Fix \(a\). The preimage under \(f\) of the support of \(D_a\) is finite. Choose \(b\) outside its projection under \(\pi_F\). Thus \(D_a,D_b\) are disjoint. A function on the line with divisor \((a)-(b)\) pulls back to \(C_F\). Its field norm down to \(D\) has divisor \(D_a-D_b\), since the valuation of the norm is the sum of the valuations upstairs weighted by residue degrees. This function has pole degree two.

In characteristic zero its quadratic function field extension is \(\mathbb Q(u)(\sqrt{q(u)})\). Clear square denominators and remove square factors, retaining the rational scalar, to obtain a squarefree polynomial. Each finite root is a simple branch point and infinity is branched exactly in odd degree. Riemann--Hurwitz gives \(2h+2\) branch points. Homogenizing to degree \(2h+2\) therefore gives a squarefree binary form, including the single factor \(V\) in odd degree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:recognition}]
Use affine coordinates \(x,w\) and \(u,v\) on the charts \(Z=1,V=1\). A basis of regular differentials on \(C_F\) is
\[
 x^j\,dx/w,\qquad 0\le j\le g-1 .
\]
Indeed \(w\) is a uniformizer at a finite branch point and \(dx\) has a simple zero there. At infinity the expression becomes \(-s^{g-1-j}ds/w'\) with \(s=1/x,\ w'=s^{g+1}w\). This is regular by the same branch calculation. Independence follows from the independence of the powers of \(x\), and the genus gives the dimension. The same proof gives the basis on \(C_\Psi\).

Let \(f\) be nonconstant. Pullback is injective on differentials by separability. Taking the ratio of the pullbacks of \(u\,du/v\) and \(du/v\), which are both regular because \(h\ge2\), gives
\[
 u\circ f=\frac{P_1(x)}{P_0(x)}=\frac{A(x,1)}{B(x,1)},\qquad
 f^*(du/v)=P_0(x)\,dx/w .
\]
Cancel before homogenizing, so \(A,B\) have common degree \(d>0\) and no common geometric zero. Differentiating shows \(v\circ f=w(A/B)'/P_0\) on this chart. Thus the quotient \(\Psi(A,B)/F\) is a rational square there. For every finite irreducible factor its order is at least \(-1\) by squarefreeness of \(F\). The order is even and hence nonnegative. At infinity use the trivializations obtained by dividing by \(X^{2d(h+1)}\) and \(X^{2g+2}\), respectively. The change in square class is trivial and the same argument applies. Consequently
\[
 \frac{\Psi(A,B)}{F}=L^2
\]
with a rational homogeneous form \(L\). More explicitly, the affine square root has no finite pole and has degree at most \(d(h+1)-g-1\), so it homogenizes to this degree. Its sign is fixed by \(v\circ f\). In particular this degree is nonnegative.

Conversely the formula in the statement respects the two weight systems, and \(A,B\) never vanish together. It gives a morphism on both charts. Its composition with \(\pi_\Psi\) has degree \(2d\), whence \(\deg f=d\). Riemann--Hurwitz gives \(2g-2\ge d(2h-2)\), the other bound. The only redundancy is
\[
 (A,B,L)\sim(\lambda A,\lambda B,\lambda^{h+1}L),\qquad
 \lambda\in\mathbb Q^\times ,
\]
since the coprime representation of the quotient is unique up to scalar and the last coordinate then determines the sign.

For each integer in the displayed interval normalize the first nonzero coefficient of the ordered pair \((A,B)\) to one, setting preceding coefficients to zero. Equate coefficients in \(\Psi(A,B)=FL^2\), and introduce a variable \(z_0\) with \(z_0\operatorname{Res}(A,B)=1\). This gives finitely many affine polynomial systems. To see that they are zero-dimensional when nonempty, take a tangent vector over \(\mathbb C\) at a solution. Substitution over \(\mathbb C[\epsilon]/(\epsilon^2)\) gives a first-order variation of the morphism. On each target chart the derivative satisfies the chain rule, so these derivatives glue to a section of \(f^*T_{C_\Psi}\). Its degree \(d(2-2h)<0\) precludes a nonzero section, since the zero divisor of a nonzero regular section would be effective. Thus
\[
 \dot A B-A\dot B=0,\qquad
 \left(\frac{L}{B^{h+1}}\right)^{\!\boldsymbol{\cdot}}=0 .
\]
The first equation, coprimality and the degree bound give \((\dot A,\dot B)=c(A,B)\). Normalization forces \(c=0\), and then \(\dot L=\dot z_0=0\). Any positive-dimensional irreducible component would have a nonzero tangent space at a smooth point of its reduction, a contradiction.

One can eliminate to each coordinate, for instance by lexicographic Gr\"obner bases. Termination follows from the ascending chain condition for monomial ideals. In a nonzero finite-dimensional coordinate ring the powers of each coordinate are linearly dependent, giving a nonzero eliminant. In the empty case the ideal contains one. Factoring the eliminants over \(\mathbb Q\) and substituting all combinations of rational roots in the original equations gives precisely the rational solutions.

A rational source point must map to a point of \(C_\Psi(\mathbb Q)\). This forces one factor of \(R_E\) to vanish. Conversely for a rational root of the homogeneous product, testing \(F(x,z)\) for a square constructs exactly the rational lifts, since rescaling changes \(F\) by a square. This includes \(z=0\), multiple roots and \(L=0\), where division by \(L\) would be invalid. An empty product is one. Finally each target point has at most \(d\) preimages and each abscissa at most two ordinates.
\end{proof}

\begin{corollary}\label{cor:pulltower}
Fix \(C_\Psi\) of genus \(h\ge2\) with known \(E\). For every nonconstant rational function \(A/B\) in lowest homogeneous terms, let \(F\) be the squarefree part of \(\Psi(A,B)\), keeping its scalar modulo rational squares. The normalized pullback is geometrically integral and its genus satisfies
\[
                 g\ge 1+d(h-1).
\]
All its rational points are effectively determined from \(E\). In particular, for every integer \(m\ge1\) the smooth completion of
\[
 H_m:\qquad y^2=\frac{1-(1-5x^{2m})^5}{x^{2m}}
\]
has genus \(4m-1\) and exactly the two points \((0,\pm5)\), where the quotient denotes the polynomial after cancellation.
\end{corollary}
\begin{proof}
A square over \(\overline{\mathbb Q}(x)\) would give a nonconstant map \(\mathbb P^1\to C_\Psi\), contrary to Riemann--Hurwitz. The squarefree part has even degree because the original degree is even and square factors have even degree. Normalization gives the claimed model by equality of function fields. The morphism defined by the three forms has degree \(d\), so Riemann--Hurwitz gives the asserted inequality before any assumption on \(g\). Now apply Theorem~\ref{main:recognition}.

For the example take \(v^2=1-u^5\), with the marked-line map \(t=u^5\). This is the signed cover defined by \(u^5=t,\ v^2=1-t\). Its two columns generate \(\mathbb Z/5\oplus\mathbb Z/2\), its orders are \(5,2,10\), and its genus is two. Theorem~\ref{main:signed} excludes the interior unconditionally. At zero the ordinates are \(\pm1\), at \(u^5=1\) the sole rational choice is \(u=1\), and the odd degree gives a single rational point at infinity. Thus \(E=\{0,1,\infty\}\).

Put \(A=Z^{2m}-5X^{2m}, B=Z^{2m}\), \(\Psi(U,V)=V(V^5-U^5)\). Then
\[
 \Psi(A,B)=(X^m Z^m)^2 F(X,Z),\qquad
 F=\frac{Z^{10m}-(Z^{2m}-5X^{2m})^5}{X^{2m}}.
\]
The factor corresponding to the fifth root of unity \(1\) cancels exactly. Each other fifth root \(\zeta\) gives \(2m\) simple nonzero roots of \(5x^{2m}=1-\zeta\), disjoint for distinct \(\zeta\). The degree is \(8m\), giving genus \(4m-1\). The fibre \(u=0\) would require \(1+2m v_5(x)=0\). The fibre \(u=1\) gives \(x=0\) and \(F(0,1)=25\). The fibre at infinity has \(F(1,0)=5^5\), a nonsquare. Both latter fibres have \(L=0\) and give different square tests.
\end{proof}

The same family illustrates the search in Theorem~\ref{main:exhaust}. The composite function \(t=(1-5x^{2m})^5\) has degree \(20m\) on \(H_m\). Pullback multiplies each multiplicity, so the three gcds are divisible by \(5,2,10\), respectively. At any prime and on either chart away from the marks, \(t=u^5\) and \(1-t=v^2\). If \(t\) has negative valuation then \(1-t\) has the same valuation, necessarily a multiple of ten. Otherwise any positive coordinate valuation is a multiple of five at zero or of two at one. Thus these three divisibilities survive even at the primes in \(S\). Every genuine joint pattern passes the hyperbolic test. On this particular family, Theorem~\ref{main:signed} strengthens the test to unconditional interior exclusion.

\subsection{A shorter target list under a separate fourth-full input}\label{sec:fourth}
Write (Q4) for the conclusion of \cite[Theorem 1.1, conditional on Hypothesis 2.1]{PM4}. In a primitive positive sum \(a+b=c\), \(a\le b\), suppose
\[
           v_\ell(abc)\in\{0\}\cup[4,\infty)
                    \qquad(\ell\ge5\text{ prime}).
\]
Then the sum is one of the four defining \(\mathcal W\) in Theorem~\ref{main:twists}. This result uses a degree-twelve comparison. We invoke the conclusion separately from the degree-eight estimate of this section. Neither comparison is assumed to follow from the other.

\begin{proposition}\label{prop:fourth}
Under (Q4), for the twists of Theorem~\ref{main:twists} the equality
\[
 Y^\circ(\mathbb Q)=\bigcup_{t_0\in\mathcal W}(t^{-1}(t_0))(\mathbb Q)
\]
holds as soon as \(\min_j e_j\ge4\).
\end{proposition}
\begin{proof}
For every prime \(\ell\ge5\), \(\mathbf D_\ell=0\). If such a prime divides the primitive product, it divides just one \(U_j\). By \eqref{eq:obslocal}, its positive valuation is a multiple of the order \(e_j\), hence at least four. Moving the unique term of opposite sign to the right in \(U_0+U_1-U_\infty=0\) gives an instance of (Q4) after a possible simultaneous negation. Restoring the ordering places \(t\) in \(\mathcal W\). Each of the 21 parameters avoids the three marks. Testing its actual fibre proves the reverse inclusion.
\end{proof}

For example, \(y^5=54t(1-t)\) is a genus-two curve by the three orders \(5,5,5\). To check the interior write \(t=A/C,\ 1-t=B/C\). The two valuation tests are
\[
 1+v_2(AB)-2v_2(C)\equiv
 3+v_3(AB)-2v_3(C)\equiv0\pmod5 .
\]
In the orbit of \(1+1=2\) the second congruence fails. In the next two orbits the valuation of 3 in the product is one, so the second residue is \(4\) or \(1\). For \(1+8=9\) it forces \(9\) in the numerator pair. The first then forces \(8\) in the denominator. The two interior points are \((-1/8,-3/2)\) and \((9/8,-3/2)\). Each mark contributes one rational point by Lemma~\ref{lem:kumbound}. This illustration uses only (Q4) for the arithmetic exclusion.

\section{A common list over number fields}\label{sec:field}
We return to the issue in Remark~\ref{rem:fields}. A height bound for one plane equation generally grows with its degree. For the maps here we can perform the height search once on the marked line. The local lifting problem is then separate. The implication from \(abc\) to orbifold finiteness is due in this setting to Smeets \cite[Theorem 5.3]{Smeets5}. The more flexible weighted defect has a precedent in \cite[\S6.1]{Goel5}. Our use of the bound concerns all orders and all twists in the same calculation.

\subsection{Normalization of the external input}
Fix a number field \(K\) of degree \(d\). At a finite prime \(\mathfrak p\) put \(w_{\mathfrak p}=\log N\mathfrak p/d\) and use integral valuations. Let
\[
 \delta_K=d^{-1}\log|\operatorname{disc}(K)|,\quad
 \sigma_K(S)=\sum_{\mathfrak p\in S}w_{\mathfrak p},\qquad
 R_K(t)=\sum_{v_{\mathfrak p}(t)\ne0\ {\rm or}\ v_{\mathfrak p}(1-t)\ne0}w_{\mathfrak p}.
\]
We use the absolute logarithmic height, with finite term \(\max(0,-v_{\mathfrak p}(t))w_{\mathfrak p}\) and archimedean term \(d^{-1}\sum_\tau\log^+|\tau(t)|\) over the \(d\) embeddings. The notation \(\log^+ u\) means \(\log\max(1,u)\).

For nonnegative integral \(r\) write \(A_r=(r+2)/(r+1)\) and
\(C_{d,r}=2^{\,2^{\,((d+3)!)^{160}(r+2)^2}}\). The input \(\mathrm{ABC}_K\) is
\begin{equation}\label{eq:abcNF}
 h(t)\le A_r\big(R_K(t)+\delta_K\big)+C_{d,r}
       \qquad(t\in K\setminus\{0,1\}).
\end{equation}
This is the second conjunct in \cite[lines 16--19, 42--44, 64 and 76--79]{AAC5}. In that file a multiplicative valuation equal to one denotes a unit. Sutherland \cite{MIT5} reports checks of the proof against the separate statement file. Our transcriptions and deductions have not been formally checked.

Two alternatives can be used by taking the least of the resulting bounds. For \(K/k\) of degree \(b\), the relative form \cite{Rel5} replaces \(C_{d,r}\) by
\[
 C_{b,r}\big(\delta_k+(1+\log[k:\mathbb Q])^{\log_2 C_{b,r}}\big).
\]
The third conjunct of \cite{AAC5} instead replaces the entire additive term
\(A_r\delta_K+C_{d,r}\) by
\[
 2^{\,2^{\,2^{16}(r+2)}}\big(\delta_K+
             (1+\log d)^{2^{\,2^{13}(r+2)}}\big).
\]
Only \eqref{eq:abcNF} is needed below. In particular the coefficient of the discriminant used in the moving-field argument is \(A_r\).

\subsection{From contacts to a finite set}
At each prime in \(R_K(t)\) precisely one of \(v(t),v(1-t),-v(t)\) is positive, by the ultrametric inequality. Write \(k_{\mathfrak p}\) for this positive integer and \(j(\mathfrak p)\) for its mark in the order \(0,1,\infty\). For integers \(e_j\ge2\), put
\[
 b_e=\sum_{j\in J}1/e_j,\qquad
 L_e(t)=\sum_{\mathfrak p\ {\rm in}\ R_K(t)}
     (1-k_{\mathfrak p}/e_{j(\mathfrak p)})_+w_{\mathfrak p},
 \qquad u_+=\max(0,u).
\]
This deficit measures failure of a lower bound. It does not test divisibility.

\begin{proposition}[A list independent of the map]\label{prop:pool}
Assume \eqref{eq:abcNF}. If \(b_e<1\), then
\[
 h(t)\le83C_{d,82}+84\big(\delta_K+L_e(t)+\tfrac12\log2\big).
\]
If \(e_j\) are the orders of three elements of a finite abelian group summing to zero, the right side may be replaced by
\[
             11C_{d,10}+12\big(\delta_K+L_e(t)+\tfrac12\log2\big).
\]
For fixed \(K,S\), with \(S\) finite, one can list all \(t\) satisfying the contact lower bounds outside \(S\) for at least one hyperbolic triple. Even with varying \(K\) of degree at most \(D\), a finite computable set contains every \(t\) for which
\(\delta_K+L_e(t)\le\lambda h(t)+B\) with given nonnegative rational \(\lambda<1/42\), \(B\ge0\). For abelian triples one may take any \(\lambda<1/6\).
\end{proposition}
\begin{proof}
For each of \(0,\infty\), the sum of the contact integers times \(w_{\mathfrak p}\) is at most \(h(t)\), using \(h(1/t)=h(t)\). For \(1\) it is at most \(h(1-t)\le h(t)+\log2\). Thus
\begin{equation}\label{eq:weighted5}
 (1-A_rb_e)h(t)\le C_{d,r}+A_r(\delta_K+L_e(t)+\log(2)/e_1).
\end{equation}
Indeed \(1\le k/e+(1-k/e)_+\) at every contributing prime. In increasing order any hyperbolic triple dominates one of
\((2,3,7),(2,4,5),(3,3,4)\), so \(b_e\le41/42\). For a triple of abelian orders the last order divides the lcm of the first two. When the first two are \(2,3\), \(2,4\), or \(3,3\), this precludes strict hyperbolicity. For \(2,5\) the third must be ten, since two cannot divide five. For \(2,b\) with \(b\ge6\) the sum is at most \(5/6\), and the same holds starting with \(3,4\) or with two orders at least four. The group \(\mathbb Z/2\oplus\mathbb Z/6\) with the two coordinate generators and their negative sum realizes \(2,6,6\). The margins in \eqref{eq:weighted5} are at least \(1/83,1/11\) for \(r=82,10\) respectively.

Outside \(S\) the indicated lower bounds give \(L_e(t)\le\sigma_K(S)\). In the moving case choose \(r\) with \(A_r(41/42+\lambda)<1\), or \(A_r(5/6+\lambda)<1\) respectively, and move the height term to the left. Use \(C_{D,r}\) for every degree. For a resulting upper bound \(H\), a primitive minimal polynomial of degree \(i\le D\) has coefficients bounded by \(2^i\exp(iH)\), by the elementary symmetric functions and the Mahler measure formula for height. Enumerate primitive irreducible polynomials with a strictly larger certified integral bound, and retain their roots. For a fixed \(K\) factor over \(K\) and test contacts exactly on the permutations of the three minimal triples. This last test removes extraneous points from the relaxed height bound. The moving-field assertion is containment and needs no decision over infinitely many fields.
\end{proof}

For a finite morphism of smooth projective curves over \(K\) with target the line, suppose the \emph{least} geometric multiplicity over each mark is \(e_j\). After removing a finite set of primes the model is smooth, the maps extend, and the reduced marked sections are disjoint after an unramified splitting extension. This follows by clearing denominators, excluding the primes of ramification of the splitting field and removing the images of intersections of distinct sections. A local equation of a marked fibre along one such section is a unit times a parameter to its multiplicity. Properness extends the point and the unramified extension preserves the normalized valuation. Hence the contact is at least \(e_j\). The same list works for arbitrarily many such maps with one common exceptional set and hyperbolic minima. Factoring the reduced fibres, including those over the three marks, on each individual normalization recovers all points. The number of points per fibre can grow with the map.

The strict inequality matters. Over a field containing a primitive sixth root \(\xi\), both \(\xi\) and \(1-\xi\) are units. No finite-prime contact excludes this value, even at arbitrarily high orders. More generally an elliptic curve of positive rank at equality can have infinitely many points. A list of primitive triples over \(\mathbb Q\) cannot simply be transported to \(K\).

\section{Which degrees and twists actually occur?}\label{sec:degrees}
The height step of Theorem~\ref{main:spectrum} is complete once we know that the contact estimates apply at every prime outside a fixed set. In a Kummer system this can be checked directly. In particular primes dividing the varying orders need not be added to the set.

\subsection{Characters and the arithmetic of the fibre}
Use independent rows \(w_i=(a_i/m_i,b_i/m_i)\), each of exact order \(m_i\), and let \(W=\bigoplus_i\langle w_i\rangle\). Write
\(\ell_0(u,v)=u,\ell_1(u,v)=v,\ell_\infty(u,v)=-u-v\).
Set \(e_j=|\ell_j(W)|\), \(N=|W|\). Over an algebraic closure, the two local monodromies around zero and one have components given by the fractions in these rows. A character annihilating both gives a relation among the \(w_i\), hence is zero by independence. The monodromies generate the full product, so the normalization is geometrically connected. The third monodromy is the negative sum. Riemann--Hurwitz gives
\[
                      g=1+\frac N2(1-\textstyle\sum_j1/e_j).
\]
Take \(S\) to contain the support of the generators of \(\Gamma\). At any contact outside \(S\) the equation for row \(i\) gives \(k_{\mathfrak p}\ell_j(w_i)=0\) in \(\mathbb Q/\mathbb Z\), by taking valuations. Thus \(e_j\mid k_{\mathfrak p}\) without any restriction on the residue characteristic. Proposition~\ref{prop:pool} applies simultaneously to all systems of genus at least two.

Fix \(t\in K\setminus\{0,1\}\) and enlarge \(S\) to \(T\) by the primes of \(t\) and \(1-t\). Compute the group
\[
 M_t'=\mathcal O_{K,T}^{\times}/\Gamma
     \simeq\mathbb Z^\rho\oplus\bigoplus_i\mathbb Z/d_i .
\]
For clarity \(M_t'\) is a group, whereas \(M_t\) in Theorem~\ref{main:spectrum} is a numerical threshold. To obtain a basis before taking the quotient, take the kernel of the map from \(\mathbb Z^T\) to the ideal class group sending each coordinate to its prime class. For each basis vector choose a generator of the resulting principal fractional ideal. Adjoin ordinary units, including roots of unity. These present the full group because any two generators of an ideal differ by a unit. Standard ideal and unit algorithms \cite{Cohen} and Smith reduction give the presentation. Denote by \(A_t\) the integral matrix with free columns given by \(t,1-t\), by \(B_i\) the torsion rows on these two elements, and put \(L=\operatorname{lcm}_i d_i\), with value one for empty torsion.

\begin{lemma}[Exact lifting]\label{lem:lift5}
For a row \(z=(a,b)^{\rm tr}\) of order \(m\), a coefficient \(c\in\Gamma\) permits a lift in \(K^\times\) if and only if
\begin{equation}\label{eq:mod5}
 A_t z=0\bmod m,\qquad
 B_i z=0\bmod\gcd(m,d_i)\quad\text{for every }i.
\end{equation}
All successful coefficients form one coset of \(\Gamma\cap K^{\times m}\) in \(\Gamma\). For independent rows one takes the product of the tests. With successful coefficients fixed, the number of lifts is \(\prod_i|\mu_{m_i}(K)|\), where \(\mu_m(K)\) denotes the \(m\)-th roots of unity.
\end{lemma}
\begin{proof}
Any root has zero valuation outside \(T\), by the equation. In additive notation we need \(a[t]+b[1-t]\in mM_t'\). Multiplication by \(m\) has image the multiples of \(\gcd(m,d_i)\) in the \(i\)-th cyclic factor. This proves necessity and supplies a preimage in every summand under the displayed conditions. Lift the preimage to a \(T\)-unit \(y\). Then \(c=y^m/(t^a(1-t)^b)\in\Gamma\). Dividing any two successful equations proves the coset assertion in both directions. Each equation is separable with nonzero right side and its roots differ by roots of unity. The interior fibre is already smooth since the partial derivatives with respect to the separate radicals are nonzero. This proves the product formula. For a prescribed coefficient the same conclusion is obtained simply by factoring over \(K\).
\end{proof}

If \(K^\times/\Gamma\) is torsion free, the full set of admissible rows is the subgroup
\[
 W_t=\ker\big(A_t:(\mathbb Q/\mathbb Z)^2\longrightarrow
                                (\mathbb Q/\mathbb Z)^\rho\big).
\]
Indeed the unit quotient embeds in \(K^\times/\Gamma\) and has no torsion. If \(s_1,\ldots,s_r\) are the nonzero Smith invariants of \(A_t\), this kernel is the product of \(2-r\) copies of \(\mathbb Q/\mathbb Z\) and the cyclic groups of orders \(s_i\), in the transformed basis. Put \(E_j=|\ell_j(W_t)|\), allowing infinity with reciprocal zero. There exists a hyperbolic system at \(t\) exactly when
\begin{equation}\label{eq:Ek5}
                              \sum_j 1/E_j<1 .
\end{equation}
Necessity follows from inclusion. For sufficiency select, for each projection, a preimage of a generator if its image is finite, and of an element of sufficiently large order otherwise. The subgroup they generate is finite and still satisfies the strict inequality. Choose independent cyclic generators by finite abelian group decomposition. The lemma realizes each generator. This proof explains why taking all three image sizes suffices even when different rows realize the three maxima.

\subsection{The complete degree calculation}
Call a row of denominator \(m\) primitive when \(\gcd(a,b,m)=1\). Write
\(q_j=m/\gcd(m,\ell_j(z))\) for its three orders. Hyperbolicity is the strict test \(\sum_j1/q_j<1\). For \(m\ge7\) this is equivalent to all three \(\ell_j(z)\) being nonzero modulo \(m\). Indeed every pair of orders has lcm \(m\) by primitivity and the relation between the three projections. If all orders are at least two and the sum is at least one, the increasing triples are
\((2,2,b),(2,3,b)\) for \(3\le b\le6\) in the second case, or \((2,4,4),(3,3,3)\). The first two orders then have lcm at most six. The converse obstruction from an order one is immediate.

\begin{theorem}[Effective periods for arbitrary coefficient groups]\label{thm:period5}
Use the matrix data above, with no saturation assumption. The following bounds give a period and a strict threshold for \(\mathcal D_t\).
\begin{itemize}
\item In rank two, every degree divides \(s_2\), the larger Smith invariant.
\item In rank zero a period is \(L\), valid for \(m>\max(6,L)\).
\item In rank one choose an integral primitive kernel vector \(v\), complete it to a basis \(v,w\) of \(\mathbb Z^2\), and set \(s=\gcd(A_t w)\), taking the positive gcd of the entries. For \(m>\max(6,s\max_j|\ell_j(v)|)\) a period is
\begin{equation}\label{eq:period5}
             P=L\prod_{p\mid L}p^{v_p(s)}
                    \prod_{\substack{p\mid s\\p\nmid L}}p .
\end{equation}
\end{itemize}
In every case the initial segment and the successful residue classes are computable.
\end{theorem}
\begin{proof}
For each individual \(m\) run \eqref{eq:mod5} on the \(m^2\) pairs, checking primitivity and all three orders. In rank two the free test embeds the row divided by \(m\) in the Smith kernel of exponent \(s_2\), proving the first claim.

In rank zero put \(H=\gcd(m,L)\). The necessary condition is a primitive pair modulo \(H\) satisfying all the torsion tests. These depend only on \(H\). For \(m>H\) such a pair extends to a primitive pair modulo \(m\) with all projections nonzero. To see this, suppose first some prime \(p\mid H\) has higher exponent in \(m\) than in \(H\). If one of the forms vanishes modulo \(p^{v_p(H)}\), it is the only such form by primitivity. Choose the next digit of one coordinate of coefficient \(1\) or \(-1\) to make this form nonzero there. The other forms remain nonzero. If no such prime exists and a new odd prime divides \(m\), use \((1,1)\) there. A new factor \(4\) works the same way. The remaining case is \(m=2H\) with \(H\) odd and \(H>1\). Select a form already nonzero modulo \(H\), and choose a primitive pair modulo two on which just that form vanishes. In each case lift at all unused prime powers preserving primitivity and apply the Chinese remainder theorem. For \(H=1\), \((1,1)\) works directly for \(m\ge7\). This proves the second claim.

In rank one the free condition is equivalent to
\[
 z=u v+(m/g)z_0 w\bmod m,\qquad g=\gcd(m,s),\quad z_0\bmod g .
\]
This follows by applying the gcd identity to the entries of \(A_t w\). In a primitive solution \(\gcd(u,m/g)=1\). Consequently a form with \(\ell_j(v)\ne0\) can vanish only if \(m/g\mid\ell_j(v)\), excluded by the threshold. At most one form vanishes on \(v\). In that event \(\ell_j(w)=\pm1\) by unimodularity and the additional condition is \(z_0\ne0\bmod g\).

Here is the prime-by-prime decision without the parameter \(z_0\). At \(p^k\Vert m\), write \(z=u v+b w\) and set \(e=v_p(s), f=v_p(L)\). Require
\[
 p^{\max(0,k-e)}\mid b,\quad
 (u,b)\not\equiv(0,0)\bmod p,\quad
 B_i z=0\bmod p^{\min(k,v_p(d_i))}.
\]
When the exceptional form exists, record also whether \(b\ne0\bmod p^k\) is possible at some prime. The local tests are independent and this last flag is required at least once. For \(f=0\) all primes are soluble by \(u=1,b=0\), and a nonzero \(b\) is possible precisely for \(k,e\ge1\). For \(f>0\) and \(k\ge e+f\), the torsion conditions see only \(b=0\bmod p^f\), and \(u\) must be a unit. In this range one can choose \(b\ne0\bmod p^k\) precisely when the local conditions are soluble and \(e>0\), using \(b=p^{k-e}\). Thus it suffices to know the valuation truncated at \(e+f\) if \(f>0\), and at one for primes of \(s\) outside \(L\). This gives \eqref{eq:period5}. The exact local tests also compute the residues. The least eventual period can be found by testing the divisors of the displayed period on the finite residue set.
\end{proof}

\begin{proposition}[The period can be attained]\label{prop:sharp5}
For every \(s,L\ge1\) there is a finitely generated \(\Gamma\subset\mathbb Q^\times\) of rank-one matrix type at \(t=2/3\) for which \eqref{eq:period5} is the least eventual period. The rank-zero period \(L\) can also be attained at \(t=2/3\).
\end{proposition}
\begin{proof}
Set \(R=L/\operatorname{rad}(L)\), using \(\operatorname{rad}(1)=1\). Any prescribed images \(X,Y\) of \(t,1-t\) in a finitely generated abelian group can be realized at \(t=2/3\). Include two and three and one auxiliary prime for each generator in \(T\). Send the sign to zero, two to \(X-Y\), three to \(-Y\) and the auxiliary primes to the generators. Take \(\Gamma\) to be the kernel in the group of \(T\)-units. The quotient is the prescribed group by surjectivity.

For rank zero use two torsion rows \((R,0),(0,R)\) modulo \(L\). For rank one with \(s=1\) use the free row \((-1,1)\) and the torsion row \((R,0)\bmod L\). In both cases the eventual condition is \(\gcd(m,L)\mid R\), by primitivity and the choice \((1,1)\) when this holds. This has least period \(L\), since at every \(p^f\Vert L\) it distinguishes valuations \(f-1\) and \(f\) with the other valuations zero. For \(s>1\) take the free row \((0,s)\) and torsion row \((R,1)\bmod L\).

For \(p\mid L\) write \(e,f,k\) as in the preceding proof. If \(0<k<f\), then \(b=0\bmod p^k\) and \(a\) may be any unit. If \(k\ge f\), primitivity and \(b\equiv-Ra\bmod p^f\) force \(a\) to be a unit and \(v_p(b)=f-1\). Hence \(k<e+f\) is necessary and sufficient there. Outside \(L\) the free condition allows a nonzero \(b\) precisely at primes dividing both \(s\) and \(m\). In total the eventual test is
\[
 \begin{gathered}
 v_p(m)<v_p(s)+v_p(L)\quad(p\mid L),\\
 v_p(m)\ge\max(1,v_p(L))\quad\text{for at least one }p\mid s .
 \end{gathered}
\]
For a prime of \(L\), compare valuations \(e+f-1\) and \(e+f\), keeping all other valuations zero if \(e>0\). If \(e=0\), activate a different prime of \(s\) at its smallest allowed positive valuation instead. For a prime of \(s\) outside \(L\), compare valuations zero and one with every other valuation zero. Each comparison reverses the answer. The Chinese remainder theorem realizes each pair by arbitrarily large integers coinciding modulo \(P/p\): at the chosen prime take zero and a unit times the last relevant power, and match all other residues. Since the least period divides \(P\), it must equal \(P\).
\end{proof}

\subsection{An exact union even without saturation}
The torsion tests can prevent successful fractions from forming a subgroup. Call a row \emph{available} when it is primitive at its denominator and satisfies \eqref{eq:mod5}, allowing nonhyperbolic rows. Let \(\widetilde W_t\) be the subgroup generated by the available rows. We shall only need to know if its three projections vanish.

\begin{corollary}[All twists and all genera]\label{cor:all5}
For any \(\Gamma\), the last equivalences of Theorem~\ref{main:spectrum} hold with \(\widetilde W_t\) in place of \(W_t\). For rank at most one, lifting in a single hyperbolic system is already equivalent to lifting in cyclic systems of unbounded genus. Under \eqref{eq:abcNF} the exact union of interior values is computable also for nonsaturated \(\Gamma\).
\end{corollary}
\begin{proof}
In rank two every row lies in the finite free-part Smith kernel. The order of any independent system is at most \(s_1s_2\). Enumerate all its sublists of independent available rows, then test hyperbolicity. In rank zero, all sufficiently large primes away from \(L\) work with \((1,1)\). In rank one, take a large prime \(q\) away from \(Ls\) and every nonzero \(\ell_j(v)\). The row \(v/q\) is available. If none of those forms vanishes it already gives unbounded genus. Otherwise the exceptional projection must be nonzero on some available row \(z/m_0\) for any hyperbolic system to exist. Choose \(q\) also prime to \(m_0\). Then
\[
                          v/q+z/m_0
\]
has exact order \(qm_0\) and is available. Indeed a lift is obtained by multiplying the two roots and raising the coefficients to powers \(m_0,q\), respectively. The exceptional order is a fixed integer at least two and the other orders are divisible by \(q\). The genus tends to infinity. Conversely, triviality of any projection precludes hyperbolicity. The periodicity theorem decides infinitude in rank at most one. Combined with the common list, this decides the exact union. For saturated \(\Gamma\) the available rows already form \(W_t\), completing the proof of Theorem~\ref{main:spectrum}.
\end{proof}

\subsection{Counting directions without enumerating the rows}
One can also count, for each degree, the distinct cyclic subgroups admitting a generator that lifts. This counts directions of characters. Different coefficients or automorphisms of the marked line are not being counted.

\begin{proposition}[Local index formula]\label{prop:count5}
For \(p^k\Vert m\), let \(\Lambda_p\subseteq\mathbb Z^2\) be generated by the two rows of \(p^k I_2\), the rows of \(A_t\), and the rows
\(p^{k-\min(k,v_p(d_i))}B_i\).
Put \(\Lambda_p^+=\Lambda_p+p^{k-1}\mathbb Z^2\). Let \(b_m\) be the number of the three vectors \((1,0),(0,1),(1,-1)\) satisfying \eqref{eq:mod5}. For \(m\ge7\) the exact number of hyperbolic directions is
\[
 \prod_{p^k\Vert m}
 \frac{[\mathbb Z^2:\Lambda_p]-[\mathbb Z^2:\Lambda_p^+]}{\varphi(p^k)}
     - b_m ,
\]
where \(\varphi\) is Euler's totient.
\end{proposition}
\begin{proof}
The local solutions are the annihilator of \(\Lambda_p/p^k\mathbb Z^2\) under the perfect dot-product pairing modulo \(p^k\). Their number is the first index. The additional rows defining \(\Lambda_p^+\) impose vanishing of both coordinates modulo \(p\), so subtraction retains the primitive vectors. Each index is the gcd of the absolute two-row minors by Smith reduction. The Chinese remainder theorem multiplies the local counts. Units act freely on primitive vectors and preserve all tests. Their orbits are exactly the sets of generators of cyclic subgroups. A primitive vector with a zero form is a unit multiple of exactly one of the three listed vectors. The criterion preceding Theorem~\ref{thm:period5} proves the formula.
\end{proof}

\subsection{An intrinsic version for all geometrically abelian three-point covers}
Here we fix the ordered line over \(K\), and allow all finite morphisms from geometrically integral curves whose geometric extension is Galois abelian and unramified off \(J\). The deck transformations need not be defined over \(K\). The familiar geometric description by Fermat quotients comes from abelianizing the monodromy of the three-punctured sphere, as in \cite[\S3]{DG}. We give the descent and the arithmetic condition because a requirement on constants in an arbitrary presentation can be ambiguous.

Let \(W\) consist of the characters \((a/m,b/m)\) for which \(t^a(1-t)^b\) admits an \(m\)-th root in the geometric function field. Use reduced order \(m\). For each row there is a well-defined constant class
\(\kappa_w\in K^\times/K^{\times m}\) for an equation \(y^m=c\,t^a(1-t)^b\) over \(K\). Indeed a geometric root \(z\) transforms under any Galois automorphism of the constants by a scalar in \(\mu_m\). One may descend its line explicitly. Over a finite Galois field of definition take \(\sum_\sigma\sigma(\alpha z)\) with \(\alpha\) in that field. Some choice is nonzero by linear independence of the embeddings, since the coefficient of the identity embedding after division by \(z\) is one. The sum is rational over \(K\) and differs from \(z\) by a scalar. Two descended choices differ by a scalar in \(K^\times\), and changing representatives of the fractions multiplies the root by a rational monomial. This proves the assertion about the class.

For completeness, if the geometric group has exponent \(n\), its monodromy factors through \((\mathbb Z/n)^2\) because the two loops freely generate before abelianization. This quotient is realized by adjoining \(n\)-th roots of \(t,1-t\). The two local generators independently rotate the two radicals. Its function field has the products of the powers of these radicals, with exponents from zero to \(n-1\), as a basis. The subspace fixed by the subgroup defining our cover is spanned by the monomials trivial on that subgroup. Their characters are exactly \(W\), and independent cyclic generators give a field of geometric degree \(|W|\). The descended roots therefore generate over \(K\) too, by equality of degrees after extension of constants. This proves that every such cover is described by an independent system.

For a finite set of primes \(S\) impose the following condition on the cover:
\begin{equation}\label{eq:kappa5}
  v_{\mathfrak p}(\kappa_w)=0\bmod\operatorname{ord}(w)
             \quad(\mathfrak p\notin S,\ w\in W).
\end{equation}
This is a condition on the twist classes. It makes no claim of good reduction at residue characteristics dividing the degree. It suffices to test independent generators. In fact, write \(w=\sum_i u_iw_i\) of order \(m\). Since \(m_i\mid mu_i\), the product of the descended roots to the powers \(u_i\), after removal of a rational monomial, has \(m\)-th power with constant \(\prod_i c_i^{mu_i/m_i}\). Its valuation outside \(S\) is a multiple of \(m\) if each original valuation is a multiple of \(m_i\). In particular all systems with \(S\)-unit coefficients qualify, and \eqref{eq:kappa5} can allow additional ideal classes.

\begin{theorem}[Exact contact criterion with unrestricted ideal classes]\label{thm:intrinsic5}
Fix \(t_0\in K\setminus\{0,1\}\). For each mark let \(D_j\) be the gcd of all positive contacts of \(t_0\) at that mark outside \(S\), with empty gcd zero. Put
\[
  \mathcal V=\{(u,v)\in(\mathbb Q/\mathbb Z)^2:
              D_0u=D_1v=D_\infty(u+v)=0\},\qquad
  E'_j=|\ell_j(\mathcal V)|.
\]
Among covers satisfying \eqref{eq:kappa5}, the finite groups of characters admitting a point above \(t_0\) for some twist are precisely the finite subgroups of \(\mathcal V\). In particular
\[
 \begin{aligned}
 &\text{some cover of genus at least two occurs}
       &&\Longleftrightarrow\quad \textstyle\sum_j 1/E'_j<1,\\
 &\text{unbounded genera occur}
       &&\Longleftrightarrow\quad
       \begin{gathered}
         \text{at most one }D_j\text{ is nonzero}\\[-2pt]
         \text{and none equals one}.
       \end{gathered}
 \end{aligned}
\]
Under \eqref{eq:abcNF} this gives an effective exact union of interior values for all such covers of genus at least two, using only \(K,S\) as input.
\end{theorem}
\begin{proof}
Valuations of any lifting equation outside \(S\) force the corresponding contact times \(\ell_j(w)\) to vanish. Taking gcds proves necessity. Conversely for generators of a given finite subgroup choose \(c_i=t_0^{-a_i}(1-t_0)^{-b_i}\). The valuations are divisible by \(m_i\) outside \(S\), by the defining equations of \(\mathcal V\). The point with each radical equal to one is rational. This constructs the promised twist. The proof of \eqref{eq:Ek5} now gives the first equivalence. Two nonzero \(D_j\) bound the orders of two independent coordinates, hence the entire group is finite. A value one kills a projection. If all three gcds vanish, take \((1/q,1/q)\) for odd primes \(q\) tending to infinity. If the only nonzero gcd is \(D_0>1\) after permuting the marks, take \((1/D_0,1/q)\) for primes \(q\nmid D_0\). The three orders are \(D_0,q,D_0q\), so the genus tends to infinity. The permutation acts by an integral change of basis. This proves the second equivalence. Finally every admissible hyperbolic cover satisfies the abelian height bound of Proposition~\ref{prop:pool}, and the three projection sizes are computed by Smith reduction. Testing the finite list completes the proof.
\end{proof}

For example, over \(\mathbb Q\) with \(S\) empty, unbounded genus would require at least two of the three primitive coordinates to be units. Those two have absolute value one and the third then has absolute value two, giving a contact of order one. Over \(\mathbb Q(\sqrt{-3})\) a primitive sixth root and its complement instead give three empty contact sets. Condition \eqref{eq:kappa5} is a condition on a class of twists. For one specified curve the lifting step still requires actual powers, as in Lemma~\ref{lem:lift5}.

\section{Moving fields and simultaneous radicals}\label{sec:moving}
We prove Theorem~\ref{main:moving}. The special feature of the field generated by the radicals is that its discriminant costs only their heights. On a fixed punctured curve, the height of each radical is small compared with that of the point when its exponent is large. To exploit the strict inequality for the punctured curve, we give the auxiliary function argument, following the Belyi method of Elkies and its explicit development in \cite[Theorems 1.1 and 4.5]{CF5}.

\subsection{Removing the marked support from the radical}
Use the data of Theorem~\ref{main:moving}. Choose a finite map
\(\beta:C\to\mathbb P^1\) over \(k\), branched only over \(J\), with
\(\beta(S_C)\subset J\). One can start with any nonconstant function over \(k\) and postcompose by a Belyi map of the line sending its branch values, the images of \(S_C\) and all their absolute conjugates into \(J\). This is effective by the construction in \cite[\S6]{CF5}, or by enumeration and verification of the ramification and marking conditions. Write
\[
 b=\deg\beta,\quad D_\infty=\beta^*(\infty),\quad
 E=(\beta^{-1}J)_{\rm red}-\sum_{Q\in S_C}Q,\quad
 u=\deg E=b-(2g(C)-2+\#S_C).
\]
Indeed the excess multiplicity of the three fibres is \(2g(C)-2+2b\), by Riemann--Hurwitz. Thus \(0\le u<b\). Choose integers \(0<j<N\) with \(jb-Nu\ge g(C)\), possible by taking \(j=N-1\) and \(N\) large. By Riemann--Roch take a nonzero \(z\in k(C)\) with
\[
                \operatorname{div}(z)+jD_\infty\ge NE .
\]
All these divisors are defined over \(k\), so the linear system can be solved over \(k\).

\begin{lemma}[A radical with the marked contacts removed]\label{lem:remove5}
There is an effective constant \(c_0\), independent of \(K/k\), such that, outside finitely many computable points, \(P\in C(K)\) with \(Y_i^{m_i}=f_i(P)\), \(Y_i\in K^\times\), satisfies
\begin{equation}\label{eq:remove5}
 R_K(\beta(P))\le (j/N)h(\beta(P))+2\sum_i h(Y_i)+c_0 .
\end{equation}
\end{lemma}
\begin{proof}
Remove the fibres over \(J\) and the zeros and poles of \(z\). Exclude finitely many primes of \(k\) so that \(C\) has smooth proper reduction, the sections of the marked divisor are geometrically disjoint, and the functions and divisor inequalities extend with no vertical components. These conditions can be checked by equations on finite affine covers after a fixed splitting extension, excluding primes ramified in that extension. After any base change to \(K\), splitting the remaining sections locally uses only an unramified extension.

At a finite prime of \(K\) define
\[
 a_{\mathfrak p}=v_{\mathfrak p}(z(P))
                  +j\max(0,-v_{\mathfrak p}(\beta(P))).
\]
At good primes this is nonnegative. If the reduction belongs to \(E\), it is at least \(N\), by pulling the divisor inequality back along the section. If instead the reduction belongs to \(S_C\), some \(f_i\) has nonzero valuation there, because its local equation is a unit times a nonzero power of the local parameter and no other zero or pole collides. Then \(v_{\mathfrak p}(Y_i)\ne0\). For each \(i\) these primes have total weight at most \(2h(Y_i)\), by applying the product formula to \(Y_i\) and \(1/Y_i\).

We give details of uniformity at the discarded primes and at infinity. On the inverse image of the affine line, \(z\) is regular and integral over \(k[\beta]\) by finiteness. On the inverse image of the chart at infinity, \(z/\beta^j\) is regular and integral over \(k[1/\beta]\). Compute monic equations on the two charts. For an absolute value extending a place \(v\) of \(k\), use the chart whose coordinate has absolute value at most one. The monic root bound gives
\[
  \log |z(P)|_v\le j\log^+|\beta(P)|_v+c_v
\]
with \(c_v\ge0\) computed from the coefficients of these equations. At finite places take the logarithm of the maximum of one and the coefficient norms. At infinity use the logarithm of one plus the largest sum of the coefficient norms in a polynomial coefficient. The \(c_v\) vanish at almost all places. With local absolute values extending those of \(\mathbb Q\), summing with the usual local-degree weights gives a total independent of \(K\). At finite places this bounds the negative parts of \(a_{\mathfrak p}w_{\mathfrak p}\). At infinity it bounds the excess above \(j\log^+|\beta(P)|_v\). By the product formula on \(z(P)\), the sum of \(a_{\mathfrak p}w_{\mathfrak p}\) over the good primes is therefore at most \(jh(\beta(P))\) plus that total. The mass of the bad primes over a fixed set of places is bounded by their mass in \(k\), since their residue degrees sum to at most the relative degree locally. Dividing the good-prime bound by \(N\) and adding the support and bad-prime bounds proves \eqref{eq:remove5}.
\end{proof}

\subsection{The discriminant threshold}
Choose \(\theta\) generating \(k/\mathbb Q\). For \(K\) containing \(P\) and all radicals let \(F=k(Y_1,\ldots,Y_l)\subseteq K\), and set
\[
 \Delta_{K/F}=\delta_K-\delta_F
 =\frac{\log N_{F/\mathbb Q}(\mathfrak d_{K/F})}{[K:\mathbb Q]},
\]
where \(\mathfrak d_{K/F}\) is the relative discriminant ideal. We use \(\Delta_{K/F}\) even when \(P\) is not defined over \(F\).

\begin{proposition}[Relative discriminant bound]\label{prop:disc5}
Suppose \eqref{eq:abcNF} holds in degrees at most \(D\) and \([K:\mathbb Q]\le D\). Choose \(r\) with \(\eta=1-A_r j/N>0\). There are effective nonnegative constants \(c_1,c_2\) depending only on the fixed data, \(D,r\), for which
\[
  \left(\eta-\frac{c_1}{m_*}\right) h(\beta(P))
                 \le A_r\Delta_{K/F}+c_2,\qquad m_*=\min_i m_i ,
\]
for interior \(P\) outside the finite exceptional set of Lemma~\ref{lem:remove5}. In particular the eventual torsion conclusion still holds if
\(\Delta_{K/F}\le\lambda h(\beta(P))+B\) for fixed \(B\ge0\) and \(0\le\lambda<\eta/A_r\).
\end{proposition}
\begin{proof}
Write \(H=h(\beta(P))\). For each \(i\) choose a polynomial relation
\(G_i(\beta,f_i)=0\) over \(k\), primitive as a polynomial in the second variable over \(k[X]\). With \(a_i=\deg_X G_i\), there is an effective \(b_i\ge0\) such that
\[
                    m_i h(Y_i)\le a_i H+b_i .
\]
Indeed the vector of coefficients of \(G_i(\beta(P),Z)\) has projective height at most \(a_iH\) plus the projective height of the full coefficient vector and \(\log(a_i+1)\). This follows by evaluating at every place and taking a maximum. The coefficients never vanish simultaneously by primitivity. Divide by the highest nonzero coefficient after evaluation. The local root bound adds at most \(\log 2\) after summation, since a root is bounded by the largest ratio or one at finite places and by twice that maximum at infinity. This supplies \(b_i\).

Silverman's discriminant bound for the projective point
\((1:\theta:Y_1:\cdots:Y_l)\), whose field of definition is \(F\), gives \cite[Theorem 2]{Silv5}
\[
 \delta_F\le (2D-2)\big(h(\theta)+\sum_i h(Y_i)\big)+\log D .
\]
Here the height of the projective point is at most the sum of the indicated scalar heights. Substituting this inequality and \eqref{eq:remove5} into \eqref{eq:abcNF} yields the asserted inequality with
\[
 \begin{aligned}
 c_1&=2D A_r\sum_i a_i,\\
 c_2&=C_{D,r}+A_r\big(c_0+(2D-2)h(\theta)+\log D
                               +2D\sum_i b_i\big).
 \end{aligned}
\]
In the final assertion choose \(m_*>2c_1/(\eta-A_r\lambda)\). Then \(H\le2(c_2+A_r B)/(\eta-A_r\lambda)\). The omitted finite points have computable \(f_i(P)\) whenever \(P\notin S_C\), so their heights may be included by taking a maximum directly.

For completeness let
\[
        B_D=\sum_{i=1}^D i(2\cdot4^i+1)^{i+1},
        \qquad \epsilon_D=\log2/(B_D+1).
\]
Every nonzero algebraic number of degree at most \(D\) with height below \(\epsilon_D\) is torsion. Its first \(B_D+1\) positive powers have heights at most \(\log2\). The coefficient argument of Proposition~\ref{prop:pool} bounds the number of possible distinct values by \(B_D\). Two powers coincide. Increasing the threshold until all the upper bounds for \(h(f_i(P))/m_i\) are strictly below \(\epsilon_D\) proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:moving}]
In the generated case take \(\lambda=B=0\). In the fixed case use \(\lambda=0,B=\delta_K\), since \(\delta_F\ge0\). List roots of unity of degree at most \(D\) by \(\varphi(n)\le D\), hence \(n\le2D^2\). The latter bound follows by multiplying \(\varphi(p^a)^2/p^a=p^{a-2}(p-1)^2\), at least one except for \(2^1\). For every tuple of these roots reduce each exponent modulo its order. Factor the first equation on \(C\) and test the others on its finitely many points. Compute their fields and keep precisely the points over the specified field, or over the generated field of the required degree. This returns exactly the stated tuples.
\end{proof}

The argument uses only the functions with large exponents whenever their support already satisfies the strict inequality and the relative discriminant condition holds for the field they generate. The remaining functions can then be tested on the finite list. The strict inequality cannot be deleted: on the line with \(f(x)=x\), the choices \(Y=2,x=2^m\) give a counterexample in every degree. Bounded absolute degree alone also fails. In \(Y^m=t(1-t)\) take \(Y=2\) and \(t=(1+\sqrt{1-4\cdot2^m})/2\). These are quadratic points for all \(m\), with rational radical.

\subsection{An explicit description over quadratic fields}
Let \(X_m\) be the smooth projective model of \(V^2=1-4Y^m\), with \(m\ge5\) odd. Its genus is \((m-1)/2\), and \(t=(1+V)/2\) gives \(Y^m=t(1-t)\). The branch polynomial has \(m\) simple roots and infinity is ramified. Thus there is exactly one rational point at infinity. The substitution is an affine isomorphism.

\begin{corollary}[Quadratic points]\label{cor:quad5}
Assume \eqref{eq:abcNF} in degrees one and two. For all sufficiently large odd \(m\), effectively and uniformly, every point of degree at most two on \(X_m\) either lies over \(Y\in\mathbb P^1(\mathbb Q)\), or has
\[
      Y^2+Y+1=0,\quad 3\mid m,\quad V=\pm\sqrt{-3}.
\]
For each fixed quadratic field \(K\), for all sufficiently large odd \(m\) depending effectively on \(K\), the complete list consists of infinity, \((0,\pm1)\), and the following additional pairs \((Y,V)\):
\[
\begin{array}{c|l}
 K & \text{additional pairs}\\ \hline
 \mathbb Q(\sqrt{5})&(-1,\pm\sqrt5)\\
 \mathbb Q(\sqrt{-3})&(\zeta,\pm\sqrt{-3}),\quad\zeta\in\mu_{\gcd(m,6)}(K)\\
 \text{every other quadratic field}&\varnothing .
\end{array}
\]
\end{corollary}
\begin{proof}
For an irrational \(Y\) of a point of degree two the point is defined over \(\mathbb Q(Y)\). Apply Theorem~\ref{main:moving} to the line with \(f=t(1-t)\), which has three zeros and poles in total. For a fixed \(K\) the same theorem also handles rational \(Y\ne0\). Thus a nonzero radical in the stated cases is a root of unity of order \(1,2,3,4\) or \(6\). For \(\xi=Y^m\) of order \(3,4,6\) the norm of \(1-4\xi\) in its quadratic field is respectively \(21,17,13\), by \(17-4(\xi+\bar\xi)\). None is a rational square. If \(\xi=-1\), the field must contain \(\sqrt5\) and its only roots of unity are signs, giving \(Y=-1\). If \(\xi=1\), the field must contain \(\sqrt{-3}\), giving the indicated subgroup. All listed pairs satisfy the equation. For irrational \(Y\) and odd \(m\) only the primitive third roots remain in that subgroup.
\end{proof}

\subsection{Both parities and an explicit uniform threshold}
There is a direct bound for the preceding example. It also gives the even case, in which the boundary changes. Let \(\varphi_0=(1+\sqrt5)/2\), \(\epsilon=\tfrac12\log\varphi_0\), and choose any positive constants \(U,V_0\) such that
\[
             h(t)\le2R_K(t)+U\delta_K+V_0
                   \quad\text{for all quadratic }K.
\]
For instance \eqref{eq:abcNF} gives \(U=2,V_0=C_{2,0}\). With the third conjunct of \cite{AAC5} one can instead use
\[
        U=2^{\,2^{131072}},\qquad
        V_0=U(1+\log2)^{\,2^{16384}} .
\]
The smaller of the two thresholds obtained separately suffices when both inputs are available.

\begin{proposition}[A bound independent of the quadratic field]\label{prop:even5}
Define
\[
 H_*=2\big(V_0+(2+2U)\log 2\big),\qquad
 M_*=\max\left(16+8U,\frac{2H_*+\log2}{\epsilon}\right).
\]
If \(m>M_*\), the points of degree at most two on the smooth model of \(V^2=1-4Y^m\) with \(Y\) finite and irrational are exactly
\[
 Y\in\mu_{\gcd(m,6)}(\mathbb Q(\sqrt{-3}))\setminus\{1,-1\},
                \qquad V=\pm\sqrt{-3}.
\]
For a fixed quadratic \(K\), replace \(H_*\) in this threshold by
\(2(V_0+2\log2+U\delta_K)\). The full affine list then consists of \((0,\pm1)\), the roots with \(Y^m=1\) in the row for \(\mathbb Q(\sqrt{-3})\) of Corollary~\ref{cor:quad5}, and the row for \(\mathbb Q(\sqrt5)\) only when \(m\) is odd. For even \(m\) there are two geometric points at infinity, defined over \(\mathbb Q(i)\), with \(V/Y^{m/2}=\pm2i\).
\end{proposition}
\begin{proof}
At zero and one, the contact of \(t\) is divisible by \(m\), and at infinity by \(m/\gcd(m,2)\), by taking valuations of \(Y^m=t(1-t)\). Thus
\[
 R_K(t)\le(4h(t)+\log2)/m,\qquad m h(Y)\le2h(t)+\log2.
\]
For irrational \(Y\) one has \(K=\mathbb Q(Y)\) and
\(\delta_K\le2h(Y)+\log2\) by \cite{Silv5}. Consequently
\[
  \left(1-\frac{8+4U}{m}\right)h(t)
    \le V_0+\left(U+\frac{2+2U}{m}\right)\log2 .
\]
For \(m>16+8U\) the left coefficient exceeds one half and the right side is at most \(H_*/2\). For fixed \(K\), retaining its discriminant gives the alternative bound by the same calculation with left coefficient \(1-8/m\).

Every nonzero number of degree at most two that is not a root of unity has height at least \(\epsilon\). For rational numbers use the numerator and denominator. For a primitive irreducible quadratic with leading or constant coefficient of absolute value at least two the Mahler measure is at least two. Otherwise it is monic up to sign with constant \(\pm1\). Nonreal roots then give a root of unity by the integral trace bound. For real roots with product \(1\) the absolute trace is at least three, and with product \(-1\) it is at least one. The larger absolute value is at least \(\varphi_0\) in both cases. This proves the height assertion. Hence the threshold forces every relevant nonzero \(Y\) to be torsion. The norm calculation in Corollary~\ref{cor:quad5} applies without a parity restriction. Only the value \(-1\) of \(Y^m\) needs odd \(m\), since \(\mathbb Q(\sqrt5)\) has only the two signs. On the even chart use \(Y^{-1}\) and \(V/Y^{m/2}\). At \(Y^{-1}=0\) its equation is the separable equation \(z^2=-4\). This proves the boundary assertion.
\end{proof}

The exceptional quadratic values over an irrational abscissa are therefore periodic modulo six. Over a rational abscissa the square root of \(1-4Y^m\) always belongs to some extension of degree at most two, and those extensions vary with the abscissa. The two assertions cannot be interchanged.

\subsection{The two hyperelliptic minima over an arbitrary fixed field}
Here we let the twist vary over all of \(K^\times\). For \(\nu=6,-10\) put
\[
 B_\nu:\ Z^2=W^6+\nu W^3+1,\qquad
 H^\nu_{n,a}:\ V^2=h^{6n}+\nu a^3h^{3n}+a^6 .
\]
The two base curves have genus two. Write \(U_\nu\) for the set of finite nonzero \(W\) attained on \(B_\nu(K)\), and \(r_\nu(W)\) for the number of corresponding \(Z\). These sets are finite by Faltings \cite{Faltings}. Under \eqref{eq:abcNF} they are computable: the proof of Lemma~\ref{lem:remove5} applies with empty support and no functions since \(2g-2>0\), giving \(R_K(\beta(P))\le(j/N)h(\beta(P))+c_0\). Choose \(A_rj/N<1\), bound the height and factor the finitely many fibres including the exceptions.

\begin{proposition}[Maximum over all twists]\label{prop:max5}
For every \(n\ge1\), the number of points is
\[
 \#H^\nu_{n,a}(K)=4+|\mu_n(K)|
       \sum_{\substack{W\in U_\nu\\ aW\in K^{\times n}}}r_\nu(W).
\]
For all sufficiently large \(n\) its maximum over \(a\in K^\times\) is
\[
 4+|\mu_n(K)|\max_{W\in U_\nu}
       \sum_{\substack{W'\in U_\nu\\ W'/W\in\mu(K)^n}}r_\nu(W'),
\]
where an empty maximum is zero. This is eventually periodic of period dividing \(|\mu(K)|\). A fixed twist has the same eventual periodicity of its point set in the displayed coordinates. All thresholds are effective given the base lists.
\end{proposition}
\begin{proof}
Off zero and infinity the map is \(W=h^n/a,\ Z=V/a^3\). Its fibres give the first formula. At zero there are two points with \(V=\pm a^3\), and the leading square gives two rational points at infinity with \(V/h^{3n}=\pm1\). If \(W,W'\) both lift for the same \(a\), their ratio is an \(n\)-th power in \(K\). Once \(n\epsilon_d\) exceeds every height of a ratio, any such root is torsion by the height argument above. Conversely choosing \(a=1/W\) realizes all the indicated ratios at once. For a fixed twist apply the same argument with \(aW\) in place of the ratio. All remaining equations for roots in the finite cyclic group \(\mu(K)\) depend only on the residue of \(n\) modulo its order.
\end{proof}

\section{Code and reproducibility}\label{sec:compute}
The programs, recorded outputs and instructions for every computation
in this section are archived in the computational companion
\cite{CodeV5}, \href{https://doi.org/10.5281/zenodo.25401193}{doi:10.5281/zenodo.25401193}. In the text, file names
written with the prefixes \texttt{src/} and \texttt{data/}, together
with \texttt{reproduce\_fourth.sh} and \texttt{pullback.py}, are paths
in the extracted baseline archive \texttt{Descenso\_I\_IV\_Zenodo.zip}
contained in the companion. The other programs belong to the
version~5 layer of the companion: \texttt{replay.py},
\texttt{verify\_census\_extension.py}, \texttt{euclidean.py} and
\texttt{strict.py} are in its folder \texttt{CUDA/};
\texttt{four\_maps.py}, \texttt{three\_maps.py} and
\texttt{periodic.py} are in its folder \texttt{src/}; and the
quadratic-field programs are in \texttt{quadratic/}. The README of the
companion gives the commands for each check.

We tested a single finite box to measure the loss from coefficients
and the effect of keeping the prime assignments. In
\[
            y^m=2^u3^v t^a(1-t)^b
\]
take \(3\le m\le96\), \(0\le a,b,u,v<m\). These are labelled
models. Different rows can represent isomorphic curves. Keep
\(\gcd(m,a,b)=1\) and \(m-\sum_{z=a,b,-a-b}\gcd(m,z)\ge2\),
where the sum has three terms with multiplicities. These conditions
give exactly geometric connectedness and genus at least two.
For the three boundary fibres put \(h_j=\gcd(m,z_j)\) with
\(z_0=a,z_1=b,z_\infty=-a-b\). Count the rational roots of
\(w^{h_j}=2^u3^v\) at the first two marks and of
\(w^{h_j}=(-1)^b2^u3^v\) at infinity. This rule and the finite
interior file give the full set for each classified model.

\subsection{Independent verification}
The CUDA kernel in \texttt{src/census\_gpu.py} used an NVIDIA GeForce
RTX 3050 Laptop GPU with CuPy 14.2. The four coordinates are the
base-\(m\) digits of a thread index. A lookup table solves
\(k z_j\equiv-u\) or \(-v\bmod m\) by exhaustively tabulating
\(k=0,\ldots,m-1\). The first pass counts mutually exclusive
outcomes in the order shown. A zero valuation residue requires no
assignment. The Python verifier \texttt{src/census.py} instead
groups residues by their orders, using the lcm formula of
Section~\ref{sec:obs}. All 94 rows agree exactly.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
First pass & Models\\\midrule
Raw tuples \(\sum_{m=3}^{96}m^4\) & \(1\,673\,507\,615\)\\
Connected, genus at least two & \(1\,345\,149\,768\)\\\midrule
No compatible valuation assignment & \(4\,531\,200\)\\
Hyperbolic quotient after that test & \(15\,816\,774\)\\
Successful individual assignments beyond the quotient & \(40\,703\,970\)\\
Unresolved in this pass & \(1\,284\,097\,824\)\\\bottomrule
\end{tabular}
\end{center}
To test a target \(t\in\mathcal T\) directly, the two valuations
of \(t^a(1-t)^b\) at \(2,3\) uniquely prescribe \(u,v\) modulo
\(m\). At each other prime, check that the contact is divisible
by its corresponding order \(e_j\). Finally test positivity for
even \(m\). This is necessary and sufficient by factorization of
rational numbers. The same test on the permutations of the four
sums \(1+1=2,\ 1+2=3,\ 1+3=4,\ 1+8=9\) supplies explicit
interior witnesses on \(3\,933\,702\) different unresolved models
of the first pass. Witnesses do not establish completeness there.

\subsection{An exact local refinement}
The independent C++ calculation in \texttt{src/local.cpp} also
checks the unit conditions at the two primes. At \(p=2,3\) use the
modulus
\[
 M_p=\begin{cases}
 2& p=2,\quad m\text{ odd},\\
 2^{2+v_2(m)}&p=2,\quad m\text{ even},\\
 3^{1+v_3(m)}&p=3 .
 \end{cases}
\]
A \(p\)-adic unit is an \(m\)-th power precisely when its residue
is one modulo the subgroup of \(m\)-th powers of units modulo
\(M_p\). Indeed the \(p\)-adic logarithm identifies \(1+p^b\mathbb Z_p\)
with \(p^b\mathbb Z_p\) for \(b=1\) at three and \(b=2\) at two,
so every element congruent to one modulo \(p^{b+v_p(m)}\)
has a root. For odd \(m\) at two use simple-root lifting directly.

For contact \(k>0\), put \(s=p^k w\) with \(w\) a unit.
For \(t=s,1-s,1/s\), respectively, remove the pure power of \(p\)
from \(t^a(1-t)^b\). The three units are
\[
     w^a(1-s)^b,\qquad w^b(1-s)^a,\qquad
     (-1)^b w^{-a-b}(1-s)^b .
\]
After multiplication by the other prime's power in the coefficient,
test their classes modulo \(M_p\). Once \(p^k\equiv0\bmod M_p\)
only \(k\bmod m\) matters for the valuation test, so one further
period covers all possibilities. Test also unit \(t,1-t\).
For a zero twist residue every compatible contact has
\(e_j\mid k\), so it can be merged with the neutral assignment.
Each surviving choice is realized locally by taking that residue
of \(w\). No compatibility between distinct completions is
asserted.

For each remaining assignment first check for a common exponent
at least three. For a hyperbolic triple satisfying the pairwise
lcm condition and having an order divisible by two or three,
the proof of Theorem~\ref{thm:kumclosed} applies directly.
For any permutation \((x,y,z)\) of the three effective orders,
let \(g=\gcd(x,y)\). If \(z\) is even, an odd divisor of \(g\)
at least five, or \(4\mid g\), or \(6\mid g\), suffices by the
square cases in that proof. If \(3\mid z\), an odd divisor of
\(g\) at least three suffices by Darmon--Merel and modularity.
When \(3\mid g,\ 3\le z\le96\),
use the compiled classification \cite[Theorem 1.1]{BBF}, which includes the entire required range. The signs go into the two cubes.
We also allow any permutation of the following signatures dividing
the effective weights coordinatewise. For each such signature the
complete primitive list of nonzero absolute values, up to
permutation, is contained in the table in Section~\ref{sec:contact}.
The last column states the classification used.
\begin{center}\small
\begin{tabular}{@{}llp{.58\linewidth}@{}}
\toprule
Signature & Possible triples of values & Source\\\midrule
\(2,3,7\) & Five & \cite[Theorem 1.1]{PSS}\\
\(2,3,8\) & Three & \cite[Theorem 1]{Bruin99} and \cite[Theorem 1.3]{Bruin03}\\
\(2,3,9\) & Two & \cite[Theorem 1.1]{Bruin05}\\
\(2,3,10\) & One & \cite{Brown} and \cite[Theorem 1]{Dahmen}\\
\(2,3,15\) & One & \cite[Theorem 1.1]{SS}\\
\(2,4,5\) & Two & \cite[Theorems 1.1--1.2]{Bruin03}\\
\(2,4,6\) & None & \cite[Theorem 1]{Bruin99}\\
\bottomrule
\end{tabular}
\end{center}
The tests include both relative signs of even powers. For example
at \(2,3,8\) use \(x^2+y^8=z^3\) and \(x^2+y^3=z^8\).
At \(2,3,10\) the two respective orientations require the work
of Dahmen and Brown. Specifically, Dahmen's Theorem~1 for \(n=5\)
excludes \(x^2+y^{10}=z^3\) for nonzero coprime integers, while
Brown treats \(x^2+y^3=z^{10}\). Odd powers can absorb a sign.
For a direct check of the counts, number the ten triples down
the left half of the table in Section~\ref{sec:contact} and then
down the right half. The sets of row indices, in the order of the
seven signatures above, are
\[
 \{1,4,6,7,8\},\quad\{1,9,10\},\quad\{1,3\},\quad
 \{1\},\quad\{1\},\quad\{2,5\},\quad\varnothing.
\]
These are transcriptions of the cited classifications and use
neither completeness of the ten-row table nor the spectral input.
Each of these tests is classical. For remaining hyperbolic
assignments or orders all at least three the computation uses
(H) or (B). The resulting disjoint counts are
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Refined pass & Models\\\midrule
No compatible interior point locally at two or three & \(5\,992\,656\)\\
All surviving choices handled by classical results & \(68\,302\,306\)\\
Additional models covered with the recent inputs & \(12\,330\,684\)\\
Unresolved by this procedure & \(1\,258\,524\,122\)\\\bottomrule
\end{tabular}
\end{center}
Thus \(74\,294\,962\) models have a classical determination.
With the other inputs the total is \(86\,625\,646\), an increase
of \(25\,573\,702\) over the first pass. Of these classified
models exactly \(26\,364\) have interior rational points, with
\(26\,576\) model--abscissa pairs. The classical subset contains
\(22\,432\) such models and \(22\,632\) pairs. The file
\texttt{data/classified\_points.csv} gives the abscissas and
number of rational ordinates. The ordinate itself is the rational
\(m\)-th root with either sign when \(m\) is even.
The local computation was checked against every explicit witness
above and the first pass was recomputed before filtering. The
increment here consists entirely of models with empty interior.
The package gives the commands and the exact data schema.

\subsection{The two additional tests}
The program \texttt{src/extension.cpp} repeats the local calculation and keeps the assignments for which the earlier tests failed. First, on each such assignment we test Proposition~\ref{prop:full}. We require all three orders at least three. At a nonneutral prime we compute the least positive solution of \eqref{eq:obslocal} and require it to be at least three. A neutral prime has no restriction since its positive contacts are multiples of the orders. A model is added only if all previously failed assignments are now impossible. Other assignments on this model may still yield points in \(\mathcal T\).

Finally, for any remaining model with all three orders at least sixteen we apply Theorem~\ref{thm:octiccensus} directly. The same exact power test now uses \(\mathcal W\). In this range an element of \(\mathcal T\) outside \(\mathcal W\) cannot give a point because some prime at least five in its primitive triple has positive valuation below sixteen. Thus the witness file already contains every required parameter. Applying the tests in this order gives the following disjoint classes.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
First applicable determination & Models & With interior & Model--abscissa pairs\\ \midrule
Classical & \(74\,294\,962\) & \(22\,432\) & \(22\,632\)\\
Additional with (B) or (H) & \(12\,330\,684\) & \(3\,932\) & \(3\,944\)\\
Additional with (F) & \(1\,067\,866\,882\) & \(11\,200\) & \(12\,064\)\\
Additional with spectral input & \(134\,729\,440\) & \(2\,978\,054\) & \(3\,064\,566\)\\\midrule
Total determined & \(1\,289\,221\,968\) & \(3\,015\,618\) & \(3\,103\,206\)\\
Remaining & \(55\,927\,800\) & --- & ---\\ \bottomrule
\end{tabular}
\end{center}
The row for (F) may use earlier tests on other assignments of the same model. These counts measure the contribution in this order, without claiming that the assumptions are all necessary. Hypothesis (J) is independent of the computation and is never invoked here. The extension uses exact integer arithmetic on the CPU. The file \texttt{data/extension.csv} records the counts by exponent and the reproduction script generates the extended list of points from the two target sets. The computation does not verify the external inputs.

\subsection{Partition after the modular test}
To isolate the contribution of level lowering, we retain the preceding
counts as a comparison. The modular pass in \texttt{src/modular.cpp}
gives precedence to Proposition~\ref{prop:modtest} whenever it alone
decides the interior by either of the two tests following its proof.
The boundary computation is unchanged. From the previous second,
third and fourth rows, respectively, \(8\,553\,664\),
\(857\,788\,596\) and \(56\,782\,354\) models move to the
unconditional row. A further \(8\,917\,676\) previously unresolved
models enter this row. Each model occurs just once in the following
partition.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Final determination & Models & With interior & Model--abscissa pairs\\\midrule
Classical, including level lowering & \(1\,006\,337\,252\) & \(494\,526\) & \(501\,576\)\\
Additional with (B) or (H) & \(3\,777\,020\) & \(3\,932\) & \(3\,944\)\\
Additional with (F) & \(210\,078\,286\) & \(11\,200\) & \(12\,064\)\\
Additional with spectral input & \(77\,947\,086\) & \(2\,578\,044\) & \(2\,657\,946\)\\\midrule
Total determined & \(1\,298\,139\,644\) & \(3\,087\,702\) & \(3\,175\,530\)\\
Remaining & \(47\,010\,124\) & --- & ---\\\bottomrule
\end{tabular}
\end{center}
The second and third rows can use several arithmetic inputs on
different local choices. The last row of determinations can use
the spectral result directly on the entire model.
The commands in the archive reproduce all three tables in sequence.
In particular, \texttt{src/check\_modular.py} compares all 94 rows of
\texttt{data/modular.csv} with the previous partition and checks
the sign and power conditions on every recorded abscissa.
The calculation bounds neither the number of distinct isomorphism
classes nor the number of rational points on the remaining models.

\subsection{Fourth-full refinement and independent lifts}
Proposition~\ref{prop:fourth} applies to the remaining models with all orders at least four. The new test is given last priority. We report the union with the preceding stages, keeping the previous four categories unchanged.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Stage & Models & With interior & Model--abscissa pairs\\\midrule
Through the modular pass & \(1\,298\,139\,644\) & \(3\,087\,702\) & \(3\,175\,530\)\\
New with (Q4) & \(23\,946\,108\) & \(723\,404\) & \(728\,480\)\\\midrule
Determined & \(1\,322\,085\,752\) & \(3\,811\,106\) & \(3\,904\,010\)\\
Residual & \(23\,064\,016\) & --- & ---\\\bottomrule
\end{tabular}
\end{center}
Run \texttt{bash reproduce\_fourth.sh} after the preceding stages. The C++ pass considers all labelled equations. The independent Python check uses each \(t\in\mathcal W\) and recovers the unique coefficient residues that could lift it, from
\[
 (u,v)_q\equiv -a v_q(t)-b v_q(1-t)\pmod m,\qquad q=2,3,
\]
where \((u,v)_2=u\), \((u,v)_3=v\). For other primes the two valuations vanish. A negative right side of the defining equation is impossible for even \(m\). Otherwise a lift exists, and its multiplicity is two for even \(m\) and one for odd \(m\). This regenerates the list for orders at least four from the 21 targets. The verifier checks all 94 totals, the retained stages and all recorded pairs, giving \(5\,065\,252\) interior points counted with model labels. The census is of cyclic covers. It is not a count of hyperelliptic isomorphism classes.

Independently, \texttt{python3 pullback.py} checks the polynomial identity, squarefreeness, rational factors, and both charts in Corollary~\ref{cor:pulltower} for \(1\le m\le16\). The program takes the map as input. The elimination algorithm in Theorem~\ref{main:recognition} is proved above and is not required for these checks.

\subsection{The equality test in a larger box}
We extended only the initial pass to \(3\le m\le144\). A repeated CUDA computation and the grouped integer count agreed for each of the 142 degrees. On the CPU we then tested equality on the residual assignments. For a cyclic group the orders \(d,h\) of the two twists determine the admissible positions by divisibility. When assigned to distinct positions divide the respective orders by \(d,h\). At a shared position divide its order by \(\operatorname{lcm}(d,h)\). These are exactly the \(r_j\) of Theorem~\ref{thm:obsassign}. For resulting orders \(x,y,z\), compare \(xy+xz+yz\) with \(xyz\) using integers. A model is added only when every earlier failure gives equality. Each equality branch is decided by Lemma~\ref{lem:equalarith}. Other branches on that model may still require (H) or (B).
\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
First pass through degree 144 & Labelled models\\\midrule
Raw tuples & \(12\,599\,458\,999\)\\
Connected, genus at least two & \(10\,251\,690\,276\)\\\midrule
Incompatible assignments & \(41\,060\,352\)\\
Hyperbolic quotient & \(116\,285\,898\)\\
Further successful assignments & \(320\,294\,562\)\\
Unresolved before equality & \(9\,774\,049\,464\)\\\midrule
Additional determinations by equality & \(6\,074\,184\)\\
Unresolved after equality & \(9\,767\,975\,280\)\\\bottomrule
\end{tabular}
\end{center}
Of the new determinations \(1\,207\,944\) have \(m\le96\). These are gains relative to the initial pass alone and cannot be added to the earlier multistage totals. The supplementary programs \texttt{replay.py} and \texttt{verify\_census\_extension.py} provide the two counts. The latter works with the orders of the coefficients and groups the ordered pairs of branch exponents by the sorted inertia triple. Permutation leaves the collection of possible assignments and the tests unchanged. Each order is weighted by its multiplicity among residues modulo \(m\).

The supplementary script \texttt{euclidean.py} uses exact polynomial arithmetic to check the family of Section~\ref{sec:flatex}, the character congruences at all three marks, and the small elliptic counts of Lemma~\ref{lem:equalarith}. The script \texttt{strict.py} checks the finite-field counts of Section~\ref{sec:strict}. The general endomorphism and projection decisions are termination proofs. No implementation of the complete search is claimed.

\subsection{Cubic minima, periods and a quadratic-field experiment}
The programs \texttt{four\_maps.py} and \texttt{three\_maps.py} compute the finite-field traces and the finite pattern checks of Theorems~\ref{thm:fourmaps} and~\ref{thm:threemaps}. Their rational searches are supplementary checks. The proof excluding arbitrary degrees is geometric. For the degree calculation, \texttt{periodic.py} tests twelve matrix presentations for \(2\le m\le180\), comparing \(23\,522\,748\) residue pairs with the index formula and the periodic test beyond the stated thresholds. An additional \(132\) presentations verify the predicted least periods on \(6\,006\) residue classes.

The quadratic experiment concerns \(Y\) integral of exact degree two, with both coordinates of a point in \(\mathbb Q(Y)\). For odd \(5\le m\le101\) and minimal polynomial \(X^2-TX+B\), \(|T|,|B|\le4096\), the only successes are
\[
             T=-1,\qquad B=1,\qquad 3\mid m .
\]
This assertion is confined to the indicated box. The discriminant \(T^2-4B\) must be a nonsquare, and \(1-4Y^m\) must be a square in \(\mathbb Q(Y)\). Its norm must therefore be a square modulo every odd prime up to \(139\), including primes dividing the discriminant. The GPU computes powers in the quadratic quotient modulo each prime. Independently, the CPU uses
\[
 u_0=2,\quad u_1=T,\quad u_i=T u_{i-1}-B u_{i-2},\qquad
 \operatorname{Nm}(1-4Y^m)=1-4u_m+16B^m .
\]
Both implementations agree on the hash of the \(2\,054\) surviving rows among the \(49\cdot8193^2=3\,289\,137\,201\) initial triples. The CPU implementation uses a square-root estimate only for small integer discriminants, with the candidate roots checked by squaring. The CUDA kernel uses binary search.

For the final test write \(1-4Y^m=A+C\sqrt{\Delta}\) with \(\Delta=T^2-4B\). For \(C=0\) test whether \(A\) or \(A/\Delta\) is a rational square. Otherwise the norm must be \(r^2\), \(r\ge0\). A square root \(u+v\sqrt{\Delta}\) must have \(u^2=(A\pm r)/2\) and \(v=C/(2u)\), by comparing its square and norm. Try both signs with rational arithmetic and check the square. Exactly sixteen rows survive, counted by exponent and minimal polynomial, so conjugate roots are not counted separately. The scripts \texttt{quadratic\_gpu.py}, \texttt{quadratic\_cpu.cpp} and \texttt{finish\_quadratic.py} implement these steps. The GPU was an NVIDIA GeForce RTX 3050 Laptop with 6 GB. The proof of Corollary~\ref{cor:quad5} uses no extrapolation from this experiment.

\section{Limitations and open problems}
The finite criterion does not solve arbitrary coefficient equations. A failed pattern records the data lost when passing from a ramified map to a power triple. It can sometimes be eliminated by another map or by solving a specific equation, as in the seven families above. Theorem~\ref{main:complete} decides direct coverage including equality, with no upper bound imposed on projection degrees. It does not classify arbitrary auxiliary estimates for gaps or all possible coefficient descents. Implementing a practical algorithm for the full equivariant search and proving uniform complexity bounds remain separate problems. The minimality in Theorem~\ref{thm:strict} concerns the cubic test only.

For signed covers we isolate the restricted arithmetic statement for pairs of distinct large primes, supplied conditionally by \cite[Theorem~9.1]{OAI}. The examples of low gonality and the classification in degrees divisible by two or three do not require that input. The order-three and coefficient tests concern different hypotheses and the computed box alone gives no justification for extrapolation to other coefficients.

The height procedures in Sections~\ref{sec:field}--\ref{sec:moving} have explicit but very large constants. They do not yield a usable short list in every field. It remains open here whether the minimal number of cubic projections is unbounded, or whether three can be forced in a hyperelliptic family of unbounded genus. We have no criterion for all conceivable forms of arithmetic descent. The exact union in Corollary~\ref{cor:all5} concerns independent Kummer systems with coefficients in one finitely generated group.

\section{Provenance statement}
The mathematical framework and earlier manuscripts were supplied in the author's research project. ChatGPT and Codex assisted with the derivations, literature searches, construction of examples, program checks and preparation of the manuscript. The final tests use integer and rational arithmetic. The quadratic norm sieve was executed independently on CPU and GPU. Anthropic Claude added the citation of the archived code and the explanatory comments in its programs. No formal verification of the results or independent human validation of the recent external proofs is asserted.

\end{document}